\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[left=29mm,right=29mm,top=28mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{booktabs,etoolbox,xcolor,fancyhdr,tikz,needspace,placeins}
\usepackage[font=small,labelfont=bf,labelsep=period,width=.96\linewidth]{caption}
\usepackage[shortlabels]{enumitem}
\definecolor{ink}{HTML}{123754}
\definecolor{teal}{HTML}{046962}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Existence and Multiplicity Thresholds for Lattice Mimics of the Sine Process},pdfauthor={Cheolmin Kim},
 pdfsubject={Point processes and harmonic analysis. v1.2.0},
 pdfkeywords={sine process, sampling, determinantal point processes, multiple points},
 pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1,bookmarksdepth=2}
\newcommand{\stephead}[1]{\par\addvspace{.65\baselineskip}\Needspace{3.6\baselineskip}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\adj}{\operatorname{adj}}
\newtheorem{main}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{observation}{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\cF}{\mathcal F}\newcommand{\cG}{\mathcal G}
\newcommand{\cS}{\mathcal S}\newcommand{\cL}{\mathcal L}

\newcommand{\e}{\mathrm e}
\newcommand{\pa}{P_a}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\setlist{topsep=5pt,itemsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]\emergencystretch=1.6em
\newcommand{\guide}[2]{\par\addvspace{2.5pt}\noindent\hyperref[#1]{\makebox[2.65em][l]{\bfseries\ref*{#1}}#2}\nobreak\leaders\hbox to .58em{\hss\textcolor{ink!40}{.}\hss}\hfill\nobreak\makebox[3.55em][r]{\textit{p.}\,\pageref{#1}}\par}
\newcommand{\runtitle}[1]{\markboth{#1}{}}
\newcommand{\division}[1]{\par\addvspace{.6\baselineskip}\noindent{\small\textcolor{teal}{\textsc{#1}}\par}\smallskip}
\newcommand{\partstart}[1]{\clearpage\setcounter{page}{1}\renewcommand{\thepage}{#1\arabic{page}}}
\makeatletter
\def\fps@figure{!htbp}
\makeatother

\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftbt}{23A3}
\pdfglyphtounicode{bracketleftex}{23A2}
\pdfglyphtounicode{bracketlefttp}{23A1}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightbt}{23A6}
\pdfglyphtounicode{bracketrightex}{23A5}
\pdfglyphtounicode{bracketrighttp}{23A4}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{mapsto}{007C}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{vextendsingle}{007C}
\begin{document}
\pdfbookmark[0]{Main paper}{mainstart}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Existence and Multiplicity Thresholds\\[5pt]
 for Lattice Mimics of the Sine Process\par}
\vspace{13pt}
{\large Cheolmin Kim\par}
{\small Independent Researcher, Republic of Korea\par}
\vspace{5pt}
{\small 22 December 2026 \enspace$\cdot$\enspace v1.2.0\par}
\end{center}

\begin{abstract}
A lattice of spacing \(a\) can reproduce the factorial correlations
of the sine process at every order on the open frequency box of
radius \(B\) exactly when \(a(1+B)\le1\). The necessity holds even
when the offset depends on the counts. It follows from a sharp
bound on the length of an interval prescribed in advance and
empty almost surely.

For a specified grid in this region a second threshold decides whether two points can
share a site. Under the sampled sine law, let \(h(a)\) be the
probability that the run of vacancies starting at a fixed site has
odd length, counting a run of length zero at an occupied site.
For \(aB<h(a)\) we construct an ergodic count law with positive
density of double points. For \(aB\ge h(a)\) the sampled law is
unique on a specified grid, with no stationarity or boundedness
assumption on the counts. The same count classification holds for a
stationary process on a common grid or for an independent offset.
In these classes even the supremal expected number of ordered
coincidences per site tends to zero on approach from below.

The parity of the gaps determines the number of zeros a separating
test needs. At equality a favorable window can be found with
probability bounded away from zero. We show why that much probability suffices
to determine the whole law. Without stationarity a dependent offset
can destroy uniqueness even for simple processes. Whether multiple
points are possible in that setting for \(h(a)\le aB<1/2\) remains open.
\end{abstract}

\begingroup\small
\bigskip\division{The argument}
\guide{sec:intro}{Two thresholds on the same lattice}
\guide{sec:prelim}{How long can a gap be prescribed?}
\guide{sec:scalar}{What an odd gap saves}
\guide{sec:low}{Producing double points without changing the tests}
\guide{sec:common}{Why a positive fraction determines the law}
\guide{sec:windows}{Finding a window with enough odd gaps}
\guide{sec:mask}{Turning an excess of gaps into logarithmic gain}
\guide{sec:raysproduct}{Building the separating function on the line}
\guide{sec:limits}{Stability and the limits of uniqueness}
\smallskip
\noindent Proofs of supporting estimates and alternative arguments appear in
the \hyperlink{suppstart.0}{supplement}. Its sections carry the prefix S.\par\endgroup
\clearpage

\section{Two thresholds on the same lattice}\label{sec:intro}
Fix the grid \(\frac13\Z\). If we inspect every factorial correlation
of the sine process at frequencies of modulus less than \(1\) in
each coordinate, two
points can still occupy the same site. Raising the frequency limit
to \(5/4\) determines the entire count law. Both limits lie below
the Nyquist frequency \(3/2\). What changes between them?

There are two questions. First, can a grid of the given spacing
reproduce all the tests at all? Second, if it can, how much freedom
remains in the multiplicities? Lagarias and Rodgers
\cite[Theorem 1.8 and \S5]{LR21} established the sampling construction
and excluded two regions. We settle the remaining existence range
and identify the separate boundary for double points.

\subsection{The test class and the grid}
Write \(\widehat F(\xi)=\int F(x)\e^{-2\pi\ii x\cdot\xi}\dd x\),
\(\sinc x=\sin(\pi x)/(\pi x)\), with value \(1\) at zero, and
\[
 D_r(x)=\det[\sinc(x_i-x_j)]_{i,j=1}^r,\qquad
 L_r(F)=\int_{\R^r}F(x)D_r(x)\dd x .
\]
The functions \(D_r\) are the correlation densities of the unit
intensity sine process. For a locally finite counting measure \(X\), \(X^{[r]}\) sums over
ordered \(r\)-tuples of distinct occurrence labels. A point of
multiplicity \(n\) supplies \(n\) such labels. If a site occurs \(k\) times in a tuple, its
weight is the falling factorial \((n)_k=n(n-1)\cdots(n-k+1)\).
In particular two points at one site contribute two ordered
pairs on the diagonal of the second factorial measure.
For \(B>0\) the mimicry condition is
\begin{equation*}\tag{P}\label{P}
 \E X^{[r]}(F)=L_r(F)\qquad
 \bigl(r\ge1,\ F\in\cS(\R^r),\ \supp\widehat F\Subset(-B,B)^r\bigr).
\end{equation*}
Here \(\Subset\) means compact containment. We use ordinary expectations.
Nonnegative tensor tests in \eqref{P} imply uniform local moments and
\(\E X^{[r]}(|F|)<\infty\) for all Schwartz \(F\) (Section~\ref{sec:prelim}.1).

A common grid of spacing \(a>0\) means a representation
\begin{equation}\label{eq:model}
 X=\sum_{j\in\Z}N_j\delta_{a(j+\Theta)},\qquad
 N_j\in\Z_{\ge0},\quad 0\le\Theta<1 .
\end{equation}
A \emph{specified grid} fixes \(\Theta\). A \emph{stationary} law is
invariant under all real translations of \(X\). We also consider an
\emph{independent offset}, meaning independence of this fundamental-cell
representative from the entire indexed field. Reindexing by a random integer can change this property.
We call a process satisfying \eqref{P} a \emph{mimic} and write
\(\alpha=aB\) for the bandwidth in lattice units.

\subsection{The two thresholds}
How long can an interval be if it is empty almost surely?
Its location must be fixed before the process is observed.

\begin{main}[Existence and a prescribed hole]\label{th:A}
For any process satisfying \eqref{P}, an open interval prescribed in
advance and empty almost surely has length at most \(1/(1+B)\).
This bound is sharp. A process \eqref{eq:model} satisfying \eqref{P}
exists if and only if
\[
                         a(1+B)\le1 .
\]
Necessity holds with arbitrary dependence between the offset and
the counts. Sufficiency holds for every specified grid.
\end{main}
To state the second threshold we need the process supplied by
sampling. For \(0<a<1\) let \(\pa\) be the binary determinantal process on \(\Z\)
with kernel \(K_a(i,j)=a\sinc(a(i-j))\). Thus, for every
finite set \(I\subset\Z\), the probability that all its sites are
occupied is \(\det K_a[I,I]\). Define
\begin{equation}\label{eq:rate}
 \rho(a)=\sum_{\substack{d\ge1\\ d\ {\rm odd}}}
 \pa(N_0=N_d=1,\ N_i=0\ (0<i<d)),\qquad
 h(a)=\frac{1-\rho(a)}2 .
\end{equation}
Here \(d\) measures a gap in lattice steps and \(\rho(a)\)
counts odd gaps per site. Given occupation at the origin, the probability
that the next point lies an odd number of steps away is
\(\rho(a)/a\). The distinction between the two normalizations is
important in the threshold below. The threshold itself has a direct
interpretation. Starting at a fixed site, count vacancies to the right,
including the starting site if vacant, until the first occupied site.
Then \(h(a)\) is the probability that this count is odd.

\begin{main}[Positive multiplicity]\label{th:B}
Suppose \(0<a<1\), \(B>0\) and \(\alpha<h(a)\). Then
\(a(1+B)<1\), and on every specified grid
both \(\pa\) and a shift-ergodic count law with \(0\le N_j\le2\)
and \(\E(N_0)_2>0\) satisfy \eqref{P}. An independent uniform offset
in the latter example gives a stationary ergodic process of intensity
one with mean ordered coincidence count \(\E(N_0)_2/a\) per unit length.
Any independent offset distribution preserves \eqref{P}.
\end{main}

\begin{main}[Uniqueness, including equality]\label{th:C}
Suppose \(a(1+B)\le1\) and \(\alpha\ge h(a)\).
\begin{enumerate}[(i)]
\item On a specified grid, the count law of every mimic is \(\pa\).
\item For a stationary common-grid mimic the counts have law \(\pa\)
and the offset is independent and uniform.
\item With an independent offset, the counts again have law \(\pa\).
Every choice of the offset distribution is possible. Requiring
\(\E X(\dd x)=\dd x\) selects the uniform distribution.
\end{enumerate}
\end{main}
Part (i) assumes neither stationarity nor an upper bound on the counts.
It excludes even a single multiple site of positive probability.
There is also a stability conclusion. When the parameters tend to
the uniqueness region and the number of matched orders tends to
infinity, the count law on each fixed finite block converges to the
sampled law, uniformly over translates of the block
(Corollary~\ref{cor:stability}). This holds in all three cases above.
Section~\ref{sec:limits} explains why a uniform offset alone cannot
ensure uniqueness.

Figure~\ref{fig:regions} summarizes the two thresholds. At fixed
\(B>0\), define the critical spacing and the largest possible spacing by
\begin{equation}\label{eq:ac}
 2B a_c(B)+\rho(a_c(B))=1,\qquad a_{\max}(B)=\frac1{1+B}.
\end{equation}
Section~\ref{sec:scalar} proves \(0<a_c(B)<a_{\max}(B)\) and uniqueness
of the root. On the existence boundary the strict inequality
\(aB>h(a)\) holds. For \(B=1\), \(a_c(1)\) is approximately
\(0.3999384135154356\) (Supplement~\ref{sec:certificate}). For \(a=1/3\)
the critical bandwidth lies strictly between \(1.24997830\) and
\(1.24997831\), which explains the two examples above. At \(B=5/4\)
the sampled count law is therefore unique in the three classes of
Theorem~\ref{th:C}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=14.55cm,y=1.73cm,font=\footnotesize]
\begin{scope}
\clip (.15,0) rectangle (1.06,2.5);
\fill[black!5] (.15,0) rectangle (1.06,2.5);
\def\dataUpper{(0.150000,5.6666667) (0.153333,5.5217391) (0.156667,5.3829787) (0.160000,5.2500000)
(0.163333,5.1224490) (0.166667,5.0000000) (0.170000,4.8823529) (0.173333,4.7692308)
(0.176667,4.6603774) (0.180000,4.5555556) (0.183333,4.4545455) (0.186667,4.3571429)
(0.190000,4.2631579) (0.193333,4.1724138) (0.196667,4.0847458) (0.200000,4.0000000)
(0.203333,3.9180328) (0.206667,3.8387097) (0.210000,3.7619048) (0.213333,3.6875000)
(0.216667,3.6153846) (0.220000,3.5454545) (0.223333,3.4776119) (0.226667,3.4117647)
(0.230000,3.3478261) (0.233333,3.2857143) (0.236667,3.2253521) (0.240000,3.1666667)
(0.243333,3.1095890) (0.246667,3.0540541) (0.250000,3.0000000) (0.253333,2.9473684)
(0.256667,2.8961039) (0.260000,2.8461538) (0.263333,2.7974684) (0.266667,2.7500000)
(0.270000,2.7037037) (0.273333,2.6585366) (0.276667,2.6144578) (0.280000,2.5714286)
(0.283333,2.5294118) (0.286667,2.4883721) (0.290000,2.4482759) (0.293333,2.4090909)
(0.296667,2.3707865) (0.300000,2.3333333) (0.303333,2.2967033) (0.306667,2.2608696)
(0.310000,2.2258065) (0.313333,2.1914894) (0.316667,2.1578947) (0.320000,2.1250000)
(0.323333,2.0927835) (0.326667,2.0612245) (0.330000,2.0303030) (0.333333,2.0000000)
(0.336667,1.9702970) (0.340000,1.9411765) (0.343333,1.9126214) (0.346667,1.8846154)
(0.350000,1.8571429) (0.353333,1.8301887) (0.356667,1.8037383) (0.360000,1.7777778)
(0.363333,1.7522936) (0.366667,1.7272727) (0.370000,1.7027027) (0.373333,1.6785714)
(0.376667,1.6548673) (0.380000,1.6315789) (0.383333,1.6086957) (0.386667,1.5862069)
(0.390000,1.5641026) (0.393333,1.5423729) (0.396667,1.5210084) (0.400000,1.5000000)
(0.403333,1.4793388) (0.406667,1.4590164) (0.410000,1.4390244) (0.413333,1.4193548)
(0.416667,1.4000000) (0.420000,1.3809524) (0.423333,1.3622047) (0.426667,1.3437500)
(0.430000,1.3255814) (0.433333,1.3076923) (0.436667,1.2900763) (0.440000,1.2727273)
(0.443333,1.2556391) (0.446667,1.2388060) (0.450000,1.2222222) (0.453333,1.2058824)
(0.456667,1.1897810) (0.460000,1.1739130) (0.463333,1.1582734) (0.466667,1.1428571)
(0.470000,1.1276596) (0.473333,1.1126761) (0.476667,1.0979021) (0.480000,1.0833333)
(0.483333,1.0689655) (0.486667,1.0547945) (0.490000,1.0408163) (0.493333,1.0270270)
(0.496667,1.0134228) (0.500000,1.0000000) (0.503333,0.9867550) (0.506667,0.9736842)
(0.510000,0.9607843) (0.513333,0.9480519) (0.516667,0.9354839) (0.520000,0.9230769)
(0.523333,0.9108280) (0.526667,0.8987342) (0.530000,0.8867925) (0.533333,0.8750000)
(0.536667,0.8633540) (0.540000,0.8518519) (0.543333,0.8404908) (0.546667,0.8292683)
(0.550000,0.8181818) (0.553333,0.8072289) (0.556667,0.7964072) (0.560000,0.7857143)
(0.563333,0.7751479) (0.566667,0.7647059) (0.570000,0.7543860) (0.573333,0.7441860)
(0.576667,0.7341040) (0.580000,0.7241379) (0.583333,0.7142857) (0.586667,0.7045455)
(0.590000,0.6949153) (0.593333,0.6853933) (0.596667,0.6759777) (0.600000,0.6666667)
(0.603333,0.6574586) (0.606667,0.6483516) (0.610000,0.6393443) (0.613333,0.6304348)
(0.616667,0.6216216) (0.620000,0.6129032) (0.623333,0.6042781) (0.626667,0.5957447)
(0.630000,0.5873016) (0.633333,0.5789474) (0.636667,0.5706806) (0.640000,0.5625000)
(0.643333,0.5544041) (0.646667,0.5463918) (0.650000,0.5384615) (0.653333,0.5306122)
(0.656667,0.5228426) (0.660000,0.5151515) (0.663333,0.5075377) (0.666667,0.5000000)
(0.670000,0.4925373) (0.673333,0.4851485) (0.676667,0.4778325) (0.680000,0.4705882)
(0.683333,0.4634146) (0.686667,0.4563107) (0.690000,0.4492754) (0.693333,0.4423077)
(0.696667,0.4354067) (0.700000,0.4285714) (0.703333,0.4218009) (0.706667,0.4150943)
(0.710000,0.4084507) (0.713333,0.4018692) (0.716667,0.3953488) (0.720000,0.3888889)
(0.723333,0.3824885) (0.726667,0.3761468) (0.730000,0.3698630) (0.733333,0.3636364)
(0.736667,0.3574661) (0.740000,0.3513514) (0.743333,0.3452915) (0.746667,0.3392857)
(0.750000,0.3333333) (0.753333,0.3274336) (0.756667,0.3215859) (0.760000,0.3157895)
(0.763333,0.3100437) (0.766667,0.3043478) (0.770000,0.2987013) (0.773333,0.2931034)
(0.776667,0.2875536) (0.780000,0.2820513) (0.783333,0.2765957) (0.786667,0.2711864)
(0.790000,0.2658228) (0.793333,0.2605042) (0.796667,0.2552301) (0.800000,0.2500000)
(0.803333,0.2448133) (0.806667,0.2396694) (0.810000,0.2345679) (0.813333,0.2295082)
(0.816667,0.2244898) (0.820000,0.2195122) (0.823333,0.2145749) (0.826667,0.2096774)
(0.830000,0.2048193) (0.833333,0.2000000) (0.836667,0.1952191) (0.840000,0.1904762)
(0.843333,0.1857708) (0.846667,0.1811024) (0.850000,0.1764706) (0.853333,0.1718750)
(0.856667,0.1673152) (0.860000,0.1627907) (0.863333,0.1583012) (0.866667,0.1538462)
(0.870000,0.1494253) (0.873333,0.1450382) (0.876667,0.1406844) (0.880000,0.1363636)
(0.883333,0.1320755) (0.886667,0.1278195) (0.890000,0.1235955) (0.893333,0.1194030)
(0.896667,0.1152416) (0.900000,0.1111111) (0.903333,0.1070111) (0.906667,0.1029412)
(0.910000,0.0989011) (0.913333,0.0948905) (0.916667,0.0909091) (0.920000,0.0869565)
(0.923333,0.0830325) (0.926667,0.0791367) (0.930000,0.0752688) (0.933333,0.0714286)
(0.936667,0.0676157) (0.940000,0.0638298) (0.943333,0.0600707) (0.946667,0.0563380)
(0.950000,0.0526316) (0.953333,0.0489510) (0.956667,0.0452962) (0.960000,0.0416667)
(0.963333,0.0380623) (0.966667,0.0344828) (0.970000,0.0309278) (0.973333,0.0273973)
(0.976667,0.0238908) (0.980000,0.0204082) (0.983333,0.0169492) (0.986667,0.0135135)
(0.990000,0.0101010) (0.993333,0.0067114) (0.996667,0.0033445) (1.000000,0.0000000)}
\def\dataLower{(0.150000,3.0833333) (0.153333,3.0108695) (0.156667,2.9414893) (0.160000,2.8750000)
(0.163333,2.8112245) (0.166667,2.7500000) (0.170000,2.6911764) (0.173333,2.6346153)
(0.176667,2.5801886) (0.180000,2.5277777) (0.183333,2.4772726) (0.186667,2.4285713)
(0.190000,2.3815788) (0.193333,2.3362068) (0.196667,2.2923727) (0.200000,2.2499998)
(0.203333,2.2090162) (0.206667,2.1693546) (0.210000,2.1309521) (0.213333,2.0937497)
(0.216667,2.0576919) (0.220000,2.0227268) (0.223333,1.9888055) (0.226667,1.9558818)
(0.230000,1.9239124) (0.233333,1.8928564) (0.236667,1.8626752) (0.240000,1.8333324)
(0.243333,1.8047935) (0.246667,1.7770258) (0.250000,1.7499986) (0.253333,1.7236827)
(0.256667,1.6980502) (0.260000,1.6730750) (0.263333,1.6487320) (0.266667,1.6249975)
(0.270000,1.6018491) (0.273333,1.5792652) (0.276667,1.5572255) (0.280000,1.5357104)
(0.283333,1.5147016) (0.286667,1.4941812) (0.290000,1.4741325) (0.293333,1.4545394)
(0.296667,1.4353865) (0.300000,1.4166592) (0.303333,1.3983433) (0.306667,1.3804255)
(0.310000,1.3628929) (0.313333,1.3457332) (0.316667,1.3289346) (0.320000,1.3124858)
(0.323333,1.2963760) (0.326667,1.2805947) (0.330000,1.2651320) (0.333333,1.2499783)
(0.336667,1.2351244) (0.340000,1.2205614) (0.343333,1.2062809) (0.346667,1.1922745)
(0.350000,1.1785345) (0.353333,1.1650533) (0.356667,1.1518234) (0.360000,1.1388379)
(0.363333,1.1260900) (0.366667,1.1135730) (0.370000,1.1012806) (0.373333,1.0892068)
(0.376667,1.0773454) (0.380000,1.0656909) (0.383333,1.0542377) (0.386667,1.0429803)
(0.390000,1.0319135) (0.393333,1.0210323) (0.396667,1.0103318) (0.400000,0.9998071)
(0.403333,0.9894537) (0.406667,0.9792669) (0.410000,0.9692425) (0.413333,0.9593760)
(0.416667,0.9496634) (0.420000,0.9401005) (0.423333,0.9306833) (0.426667,0.9214080)
(0.430000,0.9122707) (0.433333,0.9032677) (0.436667,0.8943953) (0.440000,0.8856500)
(0.443333,0.8770283) (0.446667,0.8685267) (0.450000,0.8601419) (0.453333,0.8518706)
(0.456667,0.8437094) (0.460000,0.8356553) (0.463333,0.8277050) (0.466667,0.8198556)
(0.470000,0.8121039) (0.473333,0.8044472) (0.476667,0.7968823) (0.480000,0.7894065)
(0.483333,0.7820170) (0.486667,0.7747109) (0.490000,0.7674857) (0.493333,0.7603386)
(0.496667,0.7532671) (0.500000,0.7462686) (0.503333,0.7393406) (0.506667,0.7324806)
(0.510000,0.7256863) (0.513333,0.7189554) (0.516667,0.7122855) (0.520000,0.7056743)
(0.523333,0.6991198) (0.526667,0.6926198) (0.530000,0.6861722) (0.533333,0.6797750)
(0.536667,0.6734263) (0.540000,0.6671240) (0.543333,0.6608664) (0.546667,0.6546517)
(0.550000,0.6484782) (0.553333,0.6423441) (0.556667,0.6362478) (0.560000,0.6301877)
(0.563333,0.6241624) (0.566667,0.6181703) (0.570000,0.6122101) (0.573333,0.6062804)
(0.576667,0.6003800) (0.580000,0.5945075) (0.583333,0.5886618) (0.586667,0.5828417)
(0.590000,0.5770463) (0.593333,0.5712744) (0.596667,0.5655251) (0.600000,0.5597975)
(0.603333,0.5540907) (0.606667,0.5484038) (0.610000,0.5427362) (0.613333,0.5370870)
(0.616667,0.5314557) (0.620000,0.5258416) (0.623333,0.5202440) (0.626667,0.5146625)
(0.630000,0.5090966) (0.633333,0.5035458) (0.636667,0.4980097) (0.640000,0.4924879)
(0.643333,0.4869802) (0.646667,0.4814861) (0.650000,0.4760054) (0.653333,0.4705379)
(0.656667,0.4650835) (0.660000,0.4596418) (0.663333,0.4542129) (0.666667,0.4487967)
(0.670000,0.4433929) (0.673333,0.4380017) (0.676667,0.4326229) (0.680000,0.4272566)
(0.683333,0.4219028) (0.686667,0.4165616) (0.690000,0.4112331) (0.693333,0.4059173)
(0.696667,0.4006143) (0.700000,0.3953243) (0.703333,0.3900475) (0.706667,0.3847839)
(0.710000,0.3795338) (0.713333,0.3742974) (0.716667,0.3690748) (0.720000,0.3638664)
(0.723333,0.3586722) (0.726667,0.3534926) (0.730000,0.3483278) (0.733333,0.3431781)
(0.736667,0.3380437) (0.740000,0.3329248) (0.743333,0.3278218) (0.746667,0.3227350)
(0.750000,0.3176645) (0.753333,0.3126108) (0.756667,0.3075740) (0.760000,0.3025545)
(0.763333,0.2975526) (0.766667,0.2925685) (0.770000,0.2876026) (0.773333,0.2826551)
(0.776667,0.2777263) (0.780000,0.2728166) (0.783333,0.2679261) (0.786667,0.2630552)
(0.790000,0.2582042) (0.793333,0.2533733) (0.796667,0.2485628) (0.800000,0.2437729)
(0.803333,0.2390040) (0.806667,0.2342563) (0.810000,0.2295300) (0.813333,0.2248254)
(0.816667,0.2201427) (0.820000,0.2154822) (0.823333,0.2108441) (0.826667,0.2062285)
(0.830000,0.2016358) (0.833333,0.1970661) (0.836667,0.1925196) (0.840000,0.1879965)
(0.843333,0.1834970) (0.846667,0.1790213) (0.850000,0.1745695) (0.853333,0.1701418)
(0.856667,0.1657383) (0.860000,0.1613591) (0.863333,0.1570045) (0.866667,0.1526746)
(0.870000,0.1483693) (0.873333,0.1440889) (0.876667,0.1398335) (0.880000,0.1356031)
(0.883333,0.1313978) (0.886667,0.1272178) (0.890000,0.1230629) (0.893333,0.1189334)
(0.896667,0.1148292) (0.900000,0.1107504) (0.903333,0.1066970) (0.906667,0.1026690)
(0.910000,0.0986664) (0.913333,0.0946893) (0.916667,0.0907376) (0.920000,0.0868113)
(0.923333,0.0829103) (0.926667,0.0790347) (0.930000,0.0751844) (0.933333,0.0713594)
(0.936667,0.0675594) (0.940000,0.0637846) (0.943333,0.0600349) (0.946667,0.0563100)
(0.950000,0.0526100) (0.953333,0.0489347) (0.956667,0.0452841) (0.960000,0.0416579)
(0.963333,0.0380561) (0.966667,0.0344786) (0.970000,0.0309251) (0.973333,0.0273956)
(0.976667,0.0238898) (0.980000,0.0204076) (0.983333,0.0169489) (0.986667,0.0135134)
(0.990000,0.0101010) (0.993333,0.0067114) (0.996667,0.0033445) (1.000000,0.0000000)}
\path[fill=orange!19] (.15,0) -- plot coordinates {\dataUpper} -- cycle;
\path[fill=teal!14] (.15,0) -- plot coordinates {\dataLower} -- cycle;
\foreach \v in {.5,1,1.5,2}{\draw[white,line width=.35pt] (.15,\v)--(1.06,\v);}
\draw[ink,line width=.85pt] plot coordinates {\dataUpper};
\draw[teal,line width=1pt] plot coordinates {\dataLower};
\draw[brown!75!black,densely dashed] plot[domain=.19:1.07,samples=150] (\x,{.5/\x});
\draw[ink!70,densely dotted] (.333333,0)--(.333333,1.25);
\fill[ink] (.333333,1) circle(1.65pt);
\fill[ink] (.333333,1.25) +(-1.7pt,-1.7pt) rectangle +(1.7pt,1.7pt);
\fill[ink] (.8,.4) circle(1.65pt);
\draw[ink!80] (.8,.4)--(.86,.31);
\node[anchor=west,inner sep=2pt] at (.86,.31) {\((4/5,2/5)\)};
\node[teal!80!black,align=center] at (.234,.94) {Double points\\possible};
\draw[ink!80] (.317,1.92)--(.397,2.22);
\node[anchor=west,ink] at (.397,2.22) {Unique law};
\node[ink] at (.785,2.17) {No mimic};
\draw[ink!80] (.437,1.29)--(.534,1.74);
\node[anchor=west,text=ink] at (.535,1.76) {\(a(1+B)=1\)};
\draw[teal] (.476,.794)--(.42,.362);
\node[teal!80!black,anchor=north] at (.42,.362) {\(aB=h(a)\)};
\draw[brown!75!black] (.71,.705)--(.79,1.1);
\node[anchor=west,text=brown!75!black] at (.79,1.12) {\(aB=1/2\)};
\end{scope}
\draw[->] (.15,0)--(1.075,0) node[right]{\(a\)};
\draw[->] (.15,0)--(.15,2.66) node[above]{\(B\)};
\foreach \x/\v in {.2/{.2},.333333/{1/3},.5/{.5},.65/{.65},.8/{.8},1/{1}}
  \draw (\x,0)--++(0,-.055) node[below]{\(\v\)};
\foreach \y in {0,0.5,1,1.5,2,2.5}
  \draw (.15,\y)--++(-.006,0) node[left]{\(\y\)};
\end{tikzpicture}
\caption{The two thresholds on a specified grid. Both solid boundaries
belong to the uniqueness region. At \(a=1/3\) the circle allows double
points and the square at \(B=5/4\) lies just above the lower curve.
Supplement~\ref{sec:certificate} resolves this difference, too small to
see at plot scale. The dashed Nyquist curve is a reference.}
\label{fig:regions}
\end{figure}

\FloatBarrier

\subsection{A first count of the zeros}
On an even cycle of \(M\) sites, let \(S\) be a nonempty set of occupied
sites. Seek a real trigonometric polynomial that is positive on
\(S\) and zero on its complement in the grid.
Between two occupied sites three steps apart, two simple zeros clear
the intervening sites without changing the sign. Four steps apart,
the three intervening sites require a fourth zero to recover the sign.
In general a gap of \(d\) lattice steps costs at least \(d-1\)
zeros, counted with multiplicity, and that count must be even.
An odd gap thus saves one zero relative to its length.

If \(A(S)\) counts odd gaps, the total cost is therefore \(M-A(S)\).
A nonzero trigonometric polynomial of degree \(D\) has at most
\(2D\) zeros per period. This gives the lower bound \(2D\ge M-A(S)\). The construction
in Section~\ref{sec:scalar} attains it, so the least degree satisfies
\[
             \frac{2D}{M}+\frac{A(S)}M=1 .
\]
For a typical large sample the second term approaches \(\rho(a)\).
Replacing \(D/M\) by the available radius \(aB\) predicts precisely
the equation \(2aB+\rho(a)=1\). Passing from this scalar problem
to point processes requires two further arguments.

The two directions use complementary sign patterns. To put mass on
occupied sites we add a \emph{signed} change to conditional weights.
It vanishes in the observed modes, adds mass on a positive
proportion of the targets on average, and leaves the new weights
nonnegative everywhere. To rule out
multiple points we use a test that is nonnegative on the grid
and vanishes on the empty sites of a window. A second calculation detects a missing point replaced by a
repeat at an occupied site. Both arguments need estimates on the
sizes of the products, since their signs alone say little about
the mass transferred or the accuracy of a test.

At equality the average count leaves no room to localize the test.
But a pattern may have an excess of odd gaps both in the middle
and near the ends of a well-chosen window. We look for the first such window using the
same rule for every candidate law. If the rule succeeds on a
fixed positive fraction of the reference samples, mixing lets us
recover a fixed share of the reference law inside every candidate.
Removing it and repeating gives uniqueness. Only the reference law
needs to be mixing.

\subsection{Relation to earlier work}
Lagarias and Rodgers \cite[Theorem 1.8, Figure 1 and \S5]{LR21}
constructed the sampled sine mimic in the region of
Theorem~\ref{th:A} and ruled out two other ranges. The
region left open in their diagram can be written
\[
 \left\{a>\tfrac12,\ \max(0,1/a-1)<B<1/(2a)\right\}
 =\left\{0<B<1,\ 1/(1+B)<a<1/(2B)\right\}.
\]
It includes spacings \(a\ge1\). Theorem~\ref{th:A} excludes this entire
region, for instance \((a,B)=(4/5,2/5)\). The fixed-grid existence
boundary at \(B\ge1\) was already known. Their reconstruction theorem
\cite[Theorems 1.4 and 2.1]{LR21} determines lattice correlations
strictly above Nyquist. For a binary reference these determine the law. A vanishing
diagonal second factorial moment forces binary counts, after which
inclusion-exclusion determines each finite pattern. The additional range in
Theorem~\ref{th:C} is \(h(a)\le\alpha\le1/2\) in the existence
region, including the Nyquist endpoint.

At \(a=1/2\) and \(B=1\), the author's earlier work
\cite[Theorem 1, Proposition 1 and Corollary 2]{Kim}
treats stationary processes of intensity one on a random half-grid.
It obtains simplicity and the reduced pair measure from
tests through order four with \(\sum_i|\xi_i|<2\) and finite
local fourth moments. It gives a nonsimple example through order
three and proves simplicity at that order under ergodicity and
finite local third moments. Here we ask for the entire count law
over a continuum of spacings. We use all orders and a different
frequency domain. On \(\sum_i\xi_i=0\) the
unit coordinate box agrees with \(\sum_i|\xi_i|<2\) through order
three. The fourth-order frequency \((3/5,3/5,-3/5,-3/5)\) belongs only
to the box. We return to the test class of \cite[\S6]{LR20} in
Supplement~\ref{sup:half}. The results here concern point processes
and imply no assertion about actual zeta zeros.

\section{How long can a gap be prescribed?}\label{sec:prelim}
A grid enforces an empty open interval between neighboring sites.
To recover its length from the correlation identities, we first ask
what those identities say about an interval fixed in advance.
The relevant obstruction is a negative quadratic form.

\subsection{Local moments and the boundary of the box}
We say that a function has Fourier radius at most \(R\) in a given
variable if its Fourier support in that coordinate lies in \([-R,R]\).
The matrix defining \(D_r\) is the Gram matrix of unit exponentials
on \([-1/2,1/2]\), so \(0\le D_r\le1\). Choose a nonnegative Schwartz
function \(f\ge1\) on \([-1,1]\) with Fourier radius strictly below
\(B\) by squaring the modulus of a dilated bandlimited Schwartz function
nonzero at zero and rescaling. For every unit interval \(I\), testing
the tensor power of a translate gives
\begin{equation}\label{eq:mom}
 \E(X(I))_r\le\|f\|_1^r .
\end{equation}
Expanding ordinary powers in falling factorials gives uniform local
moments of each fixed order. On any product of \(r\) unit intervals
\(I_i\), possibly repeated, the expected factorial mass is at most
\(\E\prod_i X(I_i)\le\prod_i(\E X(I_i)^r)^{1/r}\). The resulting
uniform box bound makes integration continuous in Schwartz space,
by summing the suprema on integer unit boxes. The sine measure has
the same continuity since \(D_r\le1\).

If a Schwartz test has Fourier support in \([-B,B]^r\), then
\(F((1-\delta)x)\) has Fourier support in
\([-(1-\delta)B,(1-\delta)B]^r\) for \(0<\delta<1\).
These dilates converge in Schwartz space to \(F\). Thus \eqref{P}
implies the closed-box Schwartz identities and uniform local moments
used in \cite[Definition 1.3]{LR21}. The converse follows by restriction. This
argument makes no assertion about discontinuous Fourier cutoffs.

\subsection{The finite projections and their limit}
On an even cycle of \(M\) sites let \(V\) consist of the first \(L\)
orthonormal Fourier columns, \(0<L<M\), starting at mode zero. Give an
\(L\)-set \(S\) probability \(|\det V[S,:]|^2\). Indeed
\[
 \sum_{|S|=L}|\det V[S,:]|^2\prod_{j\in S}(1+t_j)
 =\det(I+V^*\operatorname{diag}(t)V)
 =\sum_I\det\big((VV^*)[I,I]\big)\prod_{i\in I}t_i .
\]
Here a principal determinant of size zero is one. The identity
follows from Cauchy--Binet. Its constant term normalizes the law,
and the coefficient of \(\prod_{i\in I}t_i\) gives the inclusion
probability for \(I\). After conjugation
by a diagonal unitary, at fixed displacement \(d\) the kernel is
\(\sin(\pi Ld/M)/(M\sin(\pi d/M))\), with diagonal \(L/M\).
As \(M\to\infty\) with \(L/M\to a\), compactness on the binary product space and
inclusion-exclusion give a unique local limit \(\pa\). The limiting
kernel is the projection onto the frequency arc \([-a/2,a/2]\)
in \(\R/\Z\). A finite compression \(K\) has \(0<K<I\), since a
nonzero trigonometric polynomial cannot vanish on either spectral arc.
For diagonal \(Z=\operatorname{diag}(z_i)\) on this block the
probability generating polynomial is
\(\det(I-K+ZK)=\det(I-K)\det(I+ZK(I-K)^{-1})\).
Expansion in principal minors shows that
the probability of exactly \(S\) on that block is
\(\det(I-K)\det[K(I-K)^{-1}]_{S,S}>0\).

Cross entries of the inclusion kernel tend to zero with separation. Block inclusion determinants
therefore factor in the limit, giving mixing first for inclusion events
and then, by inclusion-exclusion, for finite patterns. Every Borel event
can be approximated in \(\pa\)-measure by cylinder events. By shift
invariance the approximation error is uniform in the shift. Thus for
the shift \(\tau\), bounded measurable \(f\) and any Borel event \(E\),
\[
 \int f\,\one_E\circ\tau^j\dd\pa
       \longrightarrow \left(\int f\dd\pa\right)\pa(E)
       \qquad(j\to\infty),
\]
by approximation of \(f\) by simple functions.

\subsection{Sampling at the admissible spacings}
Expanding each permutation of \(D_r\) and writing each sinc as a Fourier
integral shows that the frequency radius in each coordinate is at most
one. Also \(FD_r\) is Schwartz. Poisson summation at spacing \(a\)
leaves just the zero mode when \(a(1+B)\le1\), including equality by
the interior support in \eqref{P}. The weights of \(\pa\) at a tuple
of sites are \(a^r D_r(aj)\), including zero for repeated indices.
This proves sufficiency at every fixed offset, as in \cite{LR21}.
In grid units the admissible test radius becomes \(\alpha\).

\subsection{From tensor tests to a quadratic form}
We need to detect a sign change using tests of unrestricted order.
The following argument takes place entirely in the sine process.
Write \(PW_1\) for the \(L^2(\R)\) space with Fourier support in
\([-1/2,1/2]\). The subscript denotes full width.
\begin{lemma}[Sign of a compression]\label{lem:hole}
Let \(g\) be real Schwartz.
If \(L_r(g^{\otimes r})\ge0\) for all \(r\), then
\(\int g|u|^2\ge0\) for every \(u\in PW_1\).
\end{lemma}
\begin{proof}
Suppose a unit vector gives value \(-\eta<0\). Start an orthonormal
basis with that vector. Let \(A_n\) compress multiplication by \(g\)
to the first \(n\) elements and let \(P_n\) be the corresponding
projection kernel. A lowest eigenvalue at most \(-\eta\) gives a zero of
\(\det(I+tA_n)\) in \((0,1/\eta]\). Its degree-\(r\) coefficient is
\[
 \frac1{r!}\int_{\R^r}\prod_i g(x_i)\det[P_n(x_i,x_j)]\dd x.
\]
Indeed expand the principal minors, antisymmetrize the integration
variables and sum the squared minors by Cauchy--Binet. Evaluation
vectors are unit exponentials on the frequency interval. Hence
\(P_n(x,y)\to\sinc(x-y)\) pointwise and the determinants lie in
\([0,1]\). Choose \(m\) with \(\sum_{r>m}(\|g\|_1/\eta)^r/r!<1\).
This sum bounds the absolute tail uniformly in \(n\) and in
\(0\le t\le 1/\eta\). Each of the first \(m\) coefficients
converges by dominated convergence to \(L_r(g^{\otimes r})/r!\).
If these limits are nonnegative, the partial polynomial including
the constant term is at least \(1-o(1)\) throughout the interval.
For large \(n\) the tail cannot cancel it at the zero. In fact a
negative coefficient of the limiting series must occur by order \(m\).
\end{proof}

\begin{proof}[Proof of the prescribed-hole bound in Theorem~\ref{th:A}]
Sufficiency was proved in Section~\ref{sec:prelim}. Suppose
\((-\ell/2,\ell/2)\) is empty almost surely, translating a prescribed
interval to the origin if necessary. For every real Schwartz \(g\) of radius \(<B\)
nonnegative off the interval, each tensor test
is pathwise nonnegative and hence the lemma applies.

We construct \(u\) and \(g\) with \(\int g|u|^2<0\) whenever the
interval is too long. The point is to divide a prescribed bandwidth
between the vector \(u\) and the test \(g\).

\stephead{Splitting the bandwidth}
If \(\ell>1/(1+B)\), choose
\[
 1/\ell<\Omega <1+B,\qquad
 \max(0,1-B/\Omega )<k/n<\min(1,1/\Omega )
\]
with integers \(0<k<n\). The interval for \(k/n\) is nonempty
because \(\Omega <1+B\). Set \(c=1/(2\Omega )\) and
\(v(x)=\cos(\pi \Omega x)/(x^2-c^2)\) with removable values.
The scalar function
\((x^2-c^2)|v|^2=-4\Omega ^2 f_0(2\pi \Omega x)\) uses Logan's extremizer
\(f_0(t)=\cos^2(t/2)/(1-t^2/\pi^2)\) (see the abstract of
\cite{Lo} and \cite[\S1.1, Problem A]{GIT}).
We give the calculation and the splitting needed here.
Integrating \(\cos(\pi\xi/\Omega )\e^{2\pi\ii x\xi}\) on \([-\Omega /2,\Omega /2]\)
gives a nonzero constant times \(v(x)\). The endpoint values of the
cosine vanish, so the weak derivative of this truncated transform has
no boundary atoms. By Plancherel
\(\int x^2|v|^2=\|v\|_2^2/(4\Omega ^2)\).

Put \(s_j(x)=\sin(\pi(\Omega x-j-1/2)/n)\) and
\[
 u(x)=\frac{\prod_{j=0}^{k-1}s_j(x)}{x-c},\qquad
 b(x)=\frac{\prod_{j=k}^{n-1}s_j(x)}{x+c}.
\]
The finite sine product gives \(ub=Cv\), \(C\ne0\).
The two quotients \(s_0(x)/(x-c)\) and \(s_{n-1}(x)/(x+c)\)
are respectively \((\pi\Omega/n)\sinc(\Omega(x-c)/n)\) and
\(-(\pi\Omega/n)\sinc(\Omega(x+c)/n)\). Both spectra are centered
at zero. Each remaining sine shifts by \(\pm\Omega/(2n)\),
so \(u,b\) have centered full widths at most \(k\Omega /n<1\) and
\((n-k)\Omega /n<B\). Take a bandlimited Schwartz function \(0\le\psi\le1\)
with \(\psi(0)=1\), for example a normalized squared transform of a
nonnegative smooth compactly supported function. Then
\[
 g_R(x)=(x^2-\ell^2/4)|b(x)|^2\psi(x/R)
\]
has frequency radius at most \((n-k)\Omega /n+R_\psi/R<B\) for large
\(R\), where \(R_\psi\) bounds the Fourier radius of \(\psi\).
Indeed squaring the modulus gives radius at most the full width and
polynomial multiplication preserves the support bound. Since \(b\)
has bounded derivatives of every order, \(g_R\) is real Schwartz.
It is nonnegative off the interval, while
\[
 \int g_R |u|^2\longrightarrow
 |C|^2\bigl(1/(4\Omega ^2)-\ell^2/4\bigr)\|v\|_2^2<0
\]
by integrability of \((1+x^2)|v|^2\). This contradicts the lemma.
The sampled law at spacing \(1/(1+B)\) attains the bound between
adjacent grid sites.
\end{proof}

\subsection{A gap that moves with the sample}\label{sec:phase}
The open interval between consecutive sites of a fixed grid is empty. An interval
between two sites of a randomly translated grid moves with the sample,
so we cannot test it directly in \eqref{P}. We first estimate the
effect of translating the sample back to a fixed grid. The estimate
will also allow us to pass from fixed grids to the two random-offset
cases of Theorem~\ref{th:C}.
Let \(\one=(1,\ldots,1)\) when used as a direction and set
\(F_n(x)=F(x-na\one)\). The aligned process is
\(Y=\sum_j N_j\delta_{aj}\). No restriction on \(aB\) is needed here.

\begin{lemma}[Alignment]\label{lem:align}
Fix \(r\ge1\). Suppose \(X\) has representation \eqref{eq:model} and
satisfies \eqref{P} through order \(2r\). For an admissible test
\(F\) of order \(r\), put \(Z_n=X^{[r]}(F_n)-L_r(F)\)
and \(d_n(F)=\E Y^{[r]}(F_n)-L_r(F)\). Then
\begin{align}
 \sum_{n\in\Z}|\E H Z_n|^2&\le C_F\E |H|^2\qquad(H\in L^2),\label{eq:bessel}\\
 (d_n(F))_{n\in\Z}&\in\ell^2(\Z).\label{eq:align}
\end{align}
If \(X\) is stationary or has an independent offset, \(d_n(F)=0\)
for all \(n\). In the stationary case \(\Theta\) is uniform and
independent of \(N\).
\end{lemma}

\begin{proof}
Here is the mechanism. For disjoint occurrence labels the covariance
uses the correlation identity at order \(2r\). After centering,
every surviving determinant term has two crossings between the
groups. For overlapping labels one must instead use
\eqref{eq:mom}, since a shared coordinate need no longer satisfy
the Fourier restriction. Either way
\[
             |\E Z_n\overline{Z_m}|\le C_F(1+|n-m|)^{-2}.
\]
Supplement~\ref{sup:alignment} gives the estimates. The row sums
are bounded, so duality gives \eqref{eq:bessel} on the full
probability space.

Write \(\partial_\parallel=\sum_i\partial_{x_i}\). We have
\[
 F_n(x-a\Theta\one)=F_n(x)-
 \int_0^a\one_{\{s\le a\Theta\}}
       \partial_\parallel F_n(x-s\one)\dd s .
\]
The derivative has zero reference mean by common-translation invariance.
Use \eqref{eq:bessel} with the indicated multiplier and the integral
triangle inequality in \(\ell^2\). The local moment bounds and the Schwartz envelopes, uniform
over \(0\le s\le a\), justify integration under the factorial sum and
the expectation. They also make the covariance bounds for these
translated tests uniform in \(s\). This proves \eqref{eq:align}.

For a stationary process the discrepancy is constant and hence zero
once the empty sample has been excluded.
A full grid translation shifts the counts while fixing the offset.
Using this to undo the wrap of the indices in a fractional translation
shows that the offset is independent and uniform.
For an independent offset, averaging a test multiplies its Fourier
transform by the characteristic function of the physical offset
in the sum frequency. This entire function equals one at zero.
Its finitely many zeros on the tested interval lead to a nonzero
polynomial in the shift annihilating the discrepancy. Such a polynomial
has trivial kernel on \(\ell^2(\Z)\). The details, including singular
offset laws and the exclusion of the empty sample, are in
Supplement~\ref{sup:phasecases}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:A}]
For an arbitrary common offset with \(a>1/(1+B)\), use the same test
translated to the gap \((0,a)\) of the aligned grid. The negative
quadratic form and Lemma~\ref{lem:hole} give a finite \(r\) with
\(L_r(g_R^{\otimes r})<0\), using the translated function. Every
translate of this tensor by an integer multiple of \(a\) has
nonnegative statistic on \(Y\).
By \eqref{eq:align} these expectations converge to the negative
reference value as \(|n|\to\infty\). This proves necessity.
\end{proof}

\begin{remark}
Every gap between consecutive sites recurs on the aligned grid. A single multiple site
need not recur. Equation~\eqref{eq:align} alone therefore gives no
pointwise exclusion of such a site for dependent nonstationary offsets.
\end{remark}

\section{What an odd gap saves}\label{sec:scalar}
We now know exactly when the grid exists. We next need two polynomials.
One will rule out mass at prescribed sites. The other will move mass
to those same sites while changing none of the observed coefficients.

For a finite ordered set on the line let \(A(S)\) count its odd
successive gaps, with zero for fewer than two points. On an even
cycle include the closing gap. Equivalently \(A\) counts transitions
in the list of parities. Insertion on the cycle increases it by zero
or two. On the line the increase at an endpoint can also be one.

Let \(T\) be a nonempty proper subset of the even cycle
\(\Z/M\Z\), and write \(V=T^c\). We call the sites of \(T\)
\emph{targets} because we want to transfer mass to them. Given weights
supported on \(V\), which Fourier modes prevent any such transfer?
Gale's face criterion for cyclic polytopes \cite[Theorem 3]{Ga}
has an adjacent-pair formulation in even dimension
\cite[Theorem 5.2 and Proposition 5.4]{AAFP}. Its connection
with nonnegative Fourier recovery appears in
\cite[Corollary 1.2 and \S3]{DT}. We give a direct calculation
to identify the two root lists we shall use. Section~\ref{sec:low} localizes
a perturbation from the second list. The first list prescribes the
zeros in Section~\ref{sec:mask}.
\begin{prop}[The parity criterion]\label{prop:scalar}
Let \(w\) vanish on \(T\) and be strictly positive on \(V\).
For an integer \(D\ge0\), the Fourier sums
\(\sum_{j=0}^{M-1}w_j\e^{2\pi\ii b j/M}\), \(|b|\le D\),
determine \(w\) uniquely among nonnegative vectors if and only if
\[
                         2D\ge M-A(T).
\]
If \(2D<M-A(T)\), there is a nonnegative vector with the same
Fourier sums and positive weight at every target.
\end{prop}
\begin{proof}
The two directions use different root sets, illustrated in
Figure~\ref{fig:roots}. In a target gap of length \(d\), place a root at each interior site,
doubling one if \(d\) is even. This gives an even number of roots in
each gap and \(M-A(T)\) in all. The product of
\(\sin(\pi(x-z)/M)\) over these roots \(z\) is periodic, of degree at
most \((M-A(T))/2\), vanishes on \(V\) and has the same nonzero sign
on \(T\). Orient it positively. Under the stated inequality its sum
against a matching vector must be zero. Positivity confines that
vector to \(V\). Since \(|V|\le M-A(T)\le2D\), choose any \(|V|\)
consecutive modes from \(-D,\ldots,D\). On \(V\) these give a square
Vandermonde matrix up to nonzero column factors, hence determine the
remaining entries uniquely.

Conversely place one half-integer root in each odd target gap.
Their number is even, since the gap lengths sum to the even
integer \(M\). Orient the corresponding
product \(\Sigma_Z\), indexed by the root set \(Z\), to have sign \((-1)^j\) on \(T\), using a signed constant
if necessary. The vector \((-1)^j\Sigma_Z(j)\) is positive on \(T\) and has
frequencies within \(A(T)/2\) of \(M/2\) modulo \(M\). The hypothesis \(M/2-A(T)/2>D\) puts these frequencies
outside the tested range. A small positive multiple of this vector
can therefore be added to \(w\), since \(w\) is strictly positive
on the complement of \(T\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.91cm,y=.64cm,font=\small]
\foreach \j in {0,...,12}{
  \draw[black!16] (\j,-.40)--(\j,2.23);
  \node[below,scale=.85] at (\j,-.45){\(\j\)};
}
\foreach \k in {0,1,2}{\draw[black!40] (0,\k)--(12,\k);}
\node[anchor=east] at (-.32,2){Targets};
\node[anchor=east] at (-.32,1){Zeros on \(V\)};
\node[anchor=east] at (-.32,0){Sign changes};
\foreach \j in {0,3,5,9,12}{\fill[ink] (\j,2) circle(2.6pt);}
\foreach \j in {1,2,7,8,10,11}{\fill[teal] (\j,1) circle(2pt);}
\foreach \j in {4,6}{\fill[teal] (\j,.87) circle(2pt);\fill[teal] (\j,1.13) circle(2pt);}
\foreach \j in {2.5,11.5}{\draw[ink,thick] (\j-.08,-.12)--(\j+.08,.12) (\j-.08,.12)--(\j+.08,-.12);}
\foreach \l/\r/\d in {0/3/3,3/5/2,5/9/4,9/12/3}{
\draw[ink!55] (\l,2.38)--(\l,2.56)--(\r,2.56)--(\r,2.38);
\node[ink,above] at ({(\l+\r)/2},2.55){\(\d\)};
}
\end{tikzpicture}
\caption{The two root lists for \(T=\{0,3,5,9\}\) on a cycle of
length \(12\), with site \(0\) repeated at \(12\). The gaps are
\(3,2,4,3\), so \(A(T)=2\). The middle row uses ten roots, counting
the double roots at \(4,6\). In the last row the two half-integer
roots lie immediately before the right endpoints of the odd gaps.
The recovery threshold is \(D=5\).}
\label{fig:roots}
\end{figure}

\FloatBarrier
On the line, sign changes of signed measures with spectral gaps
have a related role. Mitkovski and Poltoratski
\cite[Theorem 1.6 in the linked version]{MP} express the supremal
half-width for disjoint closed positive and negative supports in
terms of alternating uniform sequences. In our Fourier convention the
density factor there is \(1/2\). Across a gap of \(d\) edges whose
two ends must be positive, at most \(d-(d\bmod2)\) sign changes
are possible, and alternating until the last step attains that count.
This explains the same parity arithmetic. A density limit alone
does not establish the uniformity in that result. A scalar supremum
also leaves open endpoint attainment, the available mass for given
weights and joint realizability of all factorial statistics.
\begin{example}\label{ex:slack}
Let \(4\mid M\), \(T\) be the even sites and \(D=M/4\).
Then \(A(T)=0\). Give an odd site \(j_0\) mass \(1-\varepsilon\) and
spread \(\varepsilon=\e^{-M}\) positively over all other odd sites.
Testing \(1-\cos(2\pi(j-j_0)/M)\) shows that every matching \(w'\)
satisfies
\[
 w'(T)\le\frac{2\varepsilon}{1-\cos(2\pi/M)}
           \le M^2\varepsilon/4 .
\]
The degree inequality has slack of order \(M\), yet at most
\(O(M^2\e^{-M})\) mass can reach the targets.
\end{example}

\subsection{The typical cost of clearing the vacancies}
Return to the projection sample of Section~\ref{sec:prelim}.

For \(p\in(0,1]\) let \(\rho_p(a)\) denote \eqref{eq:rate} after
independent retention with probability \(p\).

\begin{lemma}[Odd-gap frequencies]\label{lem:rho}
Let \(T\) be a uniform \(t\)-subset of the preceding random \(L\)-set.
As \(M\to\infty\) with \(t/L\to p\) and \(L/M\to a\),
we have \(\E A(T)/M\to\rho_p(a)\). Moreover
\begin{align*}
 \rho(a)-2(1-p)a&\le\rho_p(a)\le\rho(a),\\
 0\le\rho(a')-\rho(a)&\le2(a'-a)\qquad(0<a\le a'<1),\\
 \max(0,2a-1)&<\rho(a)<a .
\end{align*}
\end{lemma}
\begin{proof}
A prescribed \(u\)-set has its inclusion probability multiplied by
\((t)_u/(L)_u\), giving the thinned law locally. Gaps longer than \(q\)
number at most \(M/(q+1)\) on the cycle. On the line the probability
of a void on \(q\) specified sites is \(\det(I-pK)\le(1-pa)^q\)
by Hadamard's inequality. Truncation proves the limit. Deleting the
\(L-t\) labels proves the first bounds.

To compare two ranks on the same cycle, couple the nested
Fourier projections by inclusion as in Supplement~\ref{sup:rank}.
Each insertion adds at most two transitions. Divide by \(M\)
and take the two rank densities to \(a,a'\) to obtain the second line.

For the strict bounds let \(W\) be the number of consecutive vacancies
starting at site \(1\), with \(W=0\) if site \(1\) is occupied.
Write \(V_j=\pa(W\ge j)\), so \(V_0=1\).
The void bound gives \(V_j\le(1-a)^j\), and inclusion-exclusion
at the endpoints gives the gap weight \(p_d=V_{d-1}-2V_d+V_{d+1}\).
Summing over odd \(d\) yields
\begin{equation}\label{eq:vac}
 h(a)=\sum_{j\ge1}(-1)^{j-1}V_j
     =\sum_{j\ {\rm odd}}(V_j-V_{j+1})=\pa(W\text{ is odd}).
\end{equation}
The same identity has a counting explanation. A gap of length \(d\)
contains exactly \(\lfloor d/2\rfloor\) starts of an odd vacancy run
before the next occupied site. On the cycle this gives \((M-A)/2\)
such starts, precisely the degree that appears in
Proposition~\ref{prop:scalar}. Full support gives
\(h(a)<V_1=1-a\) since \(W=2\) has positive probability.
Gaps of lengths one and two have positive probability, so
\(0<\rho(a)<a\).
\end{proof}
Consequently \(\rho\) extends continuously to zero with value zero,
and \(\rho(a)+2Ba\) is strictly increasing and exceeds one at
\(a=1/(1+B)\). Indeed at the latter spacing \(2Ba=2(1-a)\), and the strict
lower bound \(\rho(a)>2a-1\) applies. This proves the assertions
about \eqref{eq:ac}.

\subsection{The concentration estimate used on both sides}\label{sub:cover}
Below the threshold we retain a fraction of a projection sample.
At equality we look for an exceptional window in the full sample.
The following estimate applies to both. In particular it measures
the cost of the sites on which a statistic actually depends.

\begin{lemma}[Concentration under subsampling]\label{lem:thin}
Let \(T\) be a uniform \(t\)-subset of a finite projection sample
of rank \(L\), where \(0\le t\le L\). For a real function \(F\)
on the binary cube let \(c_j\) be its largest change when bit
\(j\) alone is changed. If \(u>0\) and \(V=\sum_j c_j^2>0\), then
\begin{equation}\label{eq:concentration}
 \PP\bigl(|F(T)-\E F(T)|>u\bigr)\le 2\exp\bigl(-u^2/(2V)\bigr).
\end{equation}
This also holds for local functions under \(\pa\).
For a sum of independent variables with range lengths \(d_j\),
the two-sided tail about its mean is at most
\(2\exp(-2u^2/\sum_j d_j^2)\). A zero denominator means a constant
statistic.
\end{lemma}

The proof in Supplement~\ref{sup:cover} exposes sites in decreasing
order of \(c_j\). The two conditional samples can be coupled by
one swap. Thus the range of the martingale increment at \(j\) is at
most \(2c_j\). The conditional range bound gives
\eqref{eq:concentration}.

\section{Producing double points without changing the tests}\label{sec:low}

We prove Theorem~\ref{th:B} on circles of increasing length and
then take a local limit. Split the points of a finite projection
into two groups. We keep the first group, called the targets, and
change the conditional law of the second group, called the sources.
Each group remains simple. A double point arises when a source
lands on a target.

There are two obstacles. The change must preserve \emph{all} the
joint tests for a single law. And the expected number of hits must
grow proportionally to the circumference. Example~\ref{ex:slack}
shows why finding a perturbation on every circle would still
leave the second question open.

\subsection{Finite projections and the available modes}
Choose \(0<p<1\) close enough to one that
\(\rho_p(a)+2(B+1-p)a<1\), using Lemma~\ref{lem:rho}. Choose
\(\beta\) strictly between \(\rho_p(a)\) and \(1-2(B+1-p)a\).
Reserve \(5\gamma M\) modes for localization by choosing \(\gamma>0\)
so small that
\[
 \rho_p(a)<\beta<1-2(B+1-p)a-10\gamma .
\]
Let \(L\) be the integer circumference and also the number of
labels. Choose the number \(M\) of sites, the lattice spacing \(b_L\)
and the sizes \(t,s\) of the two groups by
\[
 M=2\lceil L/(2a)\rceil,\quad b_L=L/M,\qquad
 t=\lfloor pL\rfloor,\quad s=L-t .
\]
The largest tested mode is \(H_L=\lceil BL\rceil-1\). We shall preserve
weights through degree \(D=H_L+s-1\), since two polynomials of degree
less than \(s\), one conjugated, can contribute another \(s-1\)
modes in either direction. As \(L\to\infty\), we have
\(b_L\to a\), \(L-1+H_L<M\), and eventually
\begin{equation}\label{eq:slack}
                  M/2-\beta M/2-5\gamma M>D .
\end{equation}
Indeed \(D/M\to(B+1-p)a\). By \eqref{eq:vac} and full support,
\(\alpha<h(a)<1-a\). Hence \(a(1+B)<1\), as asserted in
Theorem~\ref{th:B}, and \((L-1+H_L)/M\to a(1+B)<1\).
The choice of rounding gives an even cycle. The strict sampling
inequality holds for either rounding direction once \(L\) is large.

Use grid sites \(x_j=b_Lj\) of mass \(b_L\) on a circle of length
\(L\), and put \(z(x)=\e^{2\pi\ii x/L}\). The functions
\(z^k/\sqrt L\), \(0\le k<L\), are orthonormal for both the grid measure
and Lebesgue measure. Denote their projection kernel by
\(K_L^{\circ}\). In uniform label order the cycle law has density
\(\big|\det[z(u_j)^k/\sqrt L]_{1\le j\le L,\,0\le k<L}\big|^2/L!\)
relative to the product of the grid measures of mass \(b_L\) per site.
The integral of the squared determinant is \(L!\) by orthonormality.
For \(r\) specified rows, expand the determinant along those rows
and integrate the product with its conjugate in the other variables.
Two complementary minors have inner product zero for distinct column
sets and squared norm \((L-r)!\) for the same set. Summing the
remaining squared minors by Cauchy--Binet gives the marginal density
\[
          \frac{1}{(L)_r}\det[K_L^{\circ}(u_i,u_j)]_{i,j\le r}.
\]
Each variable has degree at most \(L-1\) in either direction.
After multiplication by a mode of absolute index at most \(H_L\) in
each variable, grid integration equals continuous integration, by
\(L-1+H_L<M\). Indeed a nonzero mode of index strictly smaller in
modulus than \(M\) has zero grid sum, and both measures have mass
\(L\).

\subsection{One quadrature rule preserves all the joint tests}
Reveal the first \(t\) labels and denote their set of indices by
\(T\). These indices form a uniform \(t\)-subset of the sampled
\(L\)-set. The remaining \(s\) labels are the sources.
In the mode space the orthogonal complement of the evaluation
vectors at the targets consists of polynomials
\[
 P_T(x)g(x),\qquad P_T(x)=\prod_{y\in T}(z(x)-z(x_y)),\qquad
 \deg_z g<s .
\]
This follows by division at the distinct target roots. Choose an
orthonormal basis \(f_i=P_Tg_i\), \(1\le i\le s\), there and complete
it by a basis of the evaluation span. In the new columns the
determinant is block triangular since \(f_i\) vanish on \(T\). The
ordered sources \(u_1,\ldots,u_s\) have conditional density
\(|\det[f_i(u_j)]_{i,j=1}^s|^2/s!\) by orthogonality. This is the finite projection
case of the reduced Palm formula of Shirai and Takahashi
\cite[Theorem 6.4 and Corollary 6.5]{ST}. For the projection onto
functions vanishing at the targets see also \cite[Proposition 2.16]{Bu}.

Write \(w_j=|P_T(x_j)|^2\) and \(\Lambda_y=|P_T'(x_y)|^2\), with
the derivative in \emph{physical} position. The perturbed weights must give the same integrals of all
trigonometric polynomials of degree at most \(D\). We therefore
seek a real vector \(\Delta\) with
\begin{equation}\label{eq:quadrature}
 w+\Delta\ge0,\qquad
 \sum_{j=0}^{M-1}\Delta_j\e^{2\pi\ii m j/M}=0\quad(|m|\le D).
\end{equation}
\Needspace{8\baselineskip}
\begin{lemma}[Conditional quadrature]\label{lem:quad}
For each target set \(T\) choose any \(\Delta\) satisfying
\eqref{eq:quadrature}. Replacing \(f_i\) in the conditional source
density by
\[
         \widetilde f_i(x_j)=\sqrt{w_j+\Delta_j}\,g_i(x_j)
\]
defines a probability law which preserves every joint Fourier
moment of the \(L\) labels with each mode in \([-H_L,H_L]\).
\end{lemma}
\begin{proof}
Off \(T\) the common phase of \(P_T\) cancels in each column
of the squared determinant. On \(T\) the new formula uses no
division. For every \(|m|\le H_L\) the matrix \(A^{(m)}\) with entries
\[
 b_L\sum_j z(x_j)^m f_i(x_j)\overline{f_k(x_j)}
\]
is unchanged, because \(g_i\overline{g_k}\) has degrees at most
\(s-1\). Mode zero gives orthonormality, hence a probability density.
Expanding both determinants gives, for \(|m_j|\le H_L\),
\[
 \E\left[\prod_{j=1}^s z(u_j)^{m_j}\ \middle|\ \text{ordered targets}\right]
 =\frac1{s!}\sum_{\sigma,\tau\in\mathfrak S_s}
   \sgn(\sigma)\sgn(\tau)
   \prod_{j=1}^s A^{(m_j)}_{\sigma(j),\tau(j)} .
\]
Every entry agrees before and after the change. A unitary basis change
mixes the modified functions by the same unitary and leaves the squared
determinants invariant. Assign zero modes to unused labels, multiply
by the target modes and integrate over the original ordered targets.
Summing over label injections gives all finite factorial identities
for one and the same law.
\end{proof}
The modified determinant still vanishes on repeated source rows,
but a source row at a target need no longer vanish.
For the general theory of positive trigonometric quadrature
see \cite[Theorem 3.1]{Pe}. Our problem has prescribed nodes and requires a
uniform lower bound for the mass transferred to \(T\).

\subsection{How much weight is needed at a target?}
The conditional probability of a hit at \(y\in T\), after the change, is
\[
       b_L\Delta_y\sum_i |g_i(x_y)|^2 .
\]
This follows from the inclusion kernel of the new projection.
Since \(f_i'(x_y)=P_T'(x_y)g_i(x_y)\), the useful target scale
for \(\Delta_y\) is \(\Lambda_y\). We compute the mean squared
slope before discarding any targets.

Fix one target label \(Y\) and
condition on \(Y=y\). For the Fourier row
\(v(x)=L^{-1/2}(1,z(x),\ldots,z(x)^{L-1})\), let \(R_T\)
project onto the orthogonal complement of the \(t\) target rows.
Then, for any fixed row \(v\in\mathbb C^L\),
\begin{equation}\label{eq:meanproject}
 \frac1s\E[\|R_Tv\|^2\mid Y=y]
  =\frac{\|v\|^2-|\langle v,v(x_y)\rangle|^2}{L-1}.
\end{equation}
In particular the mean remaining projection is scalar on
\(v(x_y)^\perp\), even though the individual target rows are
restricted to the grid.

To see this, append \(v\) to the target rows. Its Gram determinant
is the target Gram determinant times \(\|R_Tv\|^2\), also when the
targets repeat, since both determinants then vanish. Integrate out
the other \(t-1\) target rows one at a time. With \(r\) rows fixed,
integrating one more multiplies their determinant by \(L-r\).
Indeed \(\sum_j b_L v(x_j)^*v(x_j)=I\), so the integrated squared
residual is the trace \(L-r\) when the rows are independent.
Dependent rows give zero on both sides. Starting with the target
density and the factor \(1/s\) gives denominator \((L)_{t+1}\).
After integration only the two-row determinant divided by \(L(L-1)\)
remains. Dividing by the density \(1/L\) of \(Y\) proves
\eqref{eq:meanproject}.

First take \(v=v(x)\) for any real \(x\). For the conditional
orthonormal basis this gives
\begin{equation}\label{eq:offgrid}
 \frac1s\E\left[\sum_i|f_i(x)|^2\mid Y=y\right]
 =\frac{g_L(x-x_y)}{L-1},\qquad
 g_L(u)=1-\left|\frac{\sin(\pi u)}{L\sin(\pi u/L)}\right|^2 .
\end{equation}

The quotient has its continuous value at removable singularities.
No interpolation is involved, even when \(M\le 2L-2\).

Next take the physical derivative \(v=v'(x_y)\). The numerator
on the right of \eqref{eq:meanproject} is the variance of the \(L\)
angular frequencies \(2\pi k/L\) with equal weights. Thus
\[
 \begin{aligned}
 \mathcal H_y(T)&=\sum_{i=1}^s |f_i'(x_y)|^2
  =\Lambda_y\sum_i|g_i(x_y)|^2\le \|v'(x_y)\|^2\le4\pi^2,\\
 \frac{\E[\mathcal H_y(T)\mid Y=y]}s
   &=\frac{\pi^2(1-L^{-2})}{3(L-1)} .
 \end{aligned}
\]
Equivalently \(g_L''(0)=2\pi^2(1-L^{-2})/3\), by expansion at zero.

Thus the expected total squared slope is of order \(L\),
and a single target contributes at most \(4\pi^2\). It will suffice
to obtain \(\Delta_y\ge\varepsilon\Lambda_y\) except on a set with
small expected cardinality. Choose the tolerated loss
\(0<\delta<ap(1-p)/24\) first. The discrepancy constant \(A_0\)
below will depend on \(\delta\), and then the size \(\varepsilon>0\)
of the change will depend on \(A_0\). All stay fixed as \(L\) grows.

\subsection{Localizing the change without losing positivity}
For each odd gap put a mark half a step before its right endpoint.
Write \(Z\) for the set of marks, as in Lemma~\ref{lem:arcs}
of Supplement~\ref{sup:transfer}, and set
\[
 \nu=|Z|=A(T),\qquad \Sigma_Z(u)=\pm\prod_{v\in Z}\sin(\pi(u-v)/M).
\]
The number \(\nu\) is even. The product has degree at most \(\nu/2\)
and can be oriented to have sign \((-1)^j\) on \(T\) by
Proposition~\ref{prop:scalar}. For \(\nu=0\) use a signed constant.

We need bounds on both products \(P_T\) and \(\Sigma_Z\). Their logarithms
are sums on the integer and half-integer meshes, respectively.
To control either sum from a given site we count in both directions.
From each integer center \(y\) take four lists. On the integer
mesh start at \(y\) and count in each direction. On the
half-integer mesh start at \(y+1/2\) moving right and at \(y-1/2\)
moving left. Follow each list for one turn.

Call \(y\) good if \(\nu\le\beta M\) and every prefix of length
\(\ell\) of each list has discrepancy at most \(A_0(1+\ell)^{3/4}\).
On the integer mesh the discrepancy is the absolute difference
between the target count and \(\ell t/M\). On the half-integer
mesh use the root count and \(\ell\E\nu/M\).
Let \(\mathcal Y\) be the set of good centers belonging to \(T\).
\begin{lemma}[Good targets]\label{lem:goodcenter}
For any \(\delta>0\) there is an \(A_0\) independent of \(L\) such
that \(\E|T\setminus \mathcal Y|\le\delta M\) for all sufficiently large \(L\).
\end{lemma}

For the root count on any prefix only one endpoint is ambiguous.
Replacing it by the number of internal odd gaps makes it a local
statistic with bit oscillations at most two. Applying
Lemma~\ref{lem:thin} and summing the resulting
\(O(\exp(-c A_0^2\sqrt\ell))\) over prefix lengths gives the claim.
Supplement~\ref{sup:good} gives the bounds without conditioning
on occupation.

Write \(d\) for cyclic distance and
\(\Psi(r)=(1+r)^{3/4}\log(2+r)\). For \(y\in \mathcal Y\), \(r=d(j,y)\),
we use the bounds
\begin{equation}\label{eq:distort}
 |\Sigma_Z(j)/\Sigma_Z(y)|\le\e^{C\Psi(r)},\qquad
 w_j/\Lambda_y\ge c_0\e^{-C\Psi(r)}\quad(j\notin T).
\end{equation}
Only the second inequality requires \(j\notin T\).
The constants are uniform in \(L,T,y\) once \(A_0\) has been fixed.
The first bound controls a perturbation centered at \(y\).
The second measures how much the original weights can absorb.

The calculation in Supplement~\ref{sup:distort} compares the two
logarithms at \(j\) and \(y\) before summing. The constant mesh
density cancels. A shell of size \(J\ge 2r\) costs
\(O(J^{3/4}r/J)\) by partial summation, and the singular part
costs \(O(\Psi(r))\). This sublinear exponent is the reason
that localization is affordable.

\stephead{A localized perturbation}
The two distortions together can cost \(\exp(2C\Psi(r))\).
A fixed power of \(1/r\) would not compensate for this bound.
We use the remaining degree \(5\gamma M\) in \eqref{eq:slack}
to achieve decay with exponent \(4/5>3/4\).
Let \(d_k=\lfloor\gamma M/k^{5/4}\rfloor\)
and use the nonnegative trigonometric polynomial
\[
 U(u)=\prod_{k\ge1:\,d_k\ge1}
 \left|\frac1{d_k+1}\sum_{m=0}^{d_k}\e^{2\pi\ii m u/M}\right|^2 .
\]
It has value one at zero. Each squared factor has frequencies
\(m_1-m_2\) of magnitude at most \(d_k\). Thus the degree is at most
\(\sum_kd_k\le\gamma M(1+\int_1^\infty x^{-5/4}\dd x)=5\gamma M\). At integer distance \(r\ge1\) the first
\(\lfloor(\gamma r)^{4/5}\rfloor\) factors have unsquared modulus
at most \(1/2\) because the geometric sum, after division by
\(d_k+1\), has modulus at most \(1/((d_k+1)\sin(\pi r/M))\),
where \(d_k+1>\gamma M/k^{5/4}\ge M/r\ge2\) and
\(\sin(\pi r/M)\ge2r/M\). Thus \(U(u)\le4\exp(-c_\gamma r^{4/5})\) with
\(c_\gamma=(\log4)\gamma^{4/5}\). Define
\begin{equation}\label{eq:delta}
 \Delta_j=\varepsilon\sum_{y\in \mathcal Y}
 \Lambda_y(-1)^{j-y}\frac{\Sigma_Z(j)}{\Sigma_Z(y)}U(j-y).
\end{equation}
Each summand is nonnegative on \(T\), so
\(\Delta_y\ge\varepsilon\Lambda_y\) on \(\mathcal Y\). Off \(T\) each
summand before scaling, divided in modulus by \(w_j\), is at most
\(\mathcal R(r)=4c_0^{-1}\exp(2C\Psi(r)-c_\gamma r^{4/5})\).
There are at most two centers per positive distance, and
\(\Psi(r)=o(r^{4/5})\). Take
\(\varepsilon=[2(1+2\sum_{r\ge1}\mathcal R(r))]^{-1}\), independent of \(L,T\).
This leaves \(w_j+\Delta_j\ge w_j/2\) off \(T\). If \(\mathcal Y\ne\varnothing\),
modulation moves the spectrum to within \(\nu/2+5\gamma M\) of
\(M/2\) modulo \(M\), disjoint from the prescribed modes by
\eqref{eq:slack}. Otherwise \(\Delta=0\). This proves
\eqref{eq:quadrature} for every target realization.

\subsection{A positive density of hits}
Sum over the \(t\) targets. By Lemma~\ref{lem:goodcenter}, discarding
bad targets costs at most \(4\pi^2\delta M\) in expectation. Hence
\[
 \frac1L\E\sum_{y\in \mathcal Y}\mathcal H_y
 \ge\frac{ts}{2L(L-1)}g_L''(0)-\frac{4\pi^2\delta}{b_L}.
\]
With our choice of \(\delta\) the right side tends to a number
greater than \(p(1-p)\pi^2/6\). A source in the new projection
occupies target \(y\) with probability
\(b_L\Delta_y\sum_i|g_i(x_y)|^2\) by the inclusion formula.
Each hit gives two ordered contacts. For \(c_L\) the expected number
of ordered contacts divided by \(L\), this proves
\begin{equation}\label{eq:pos}
 \liminf c_L\ge
 \liminf\frac{2b_L\varepsilon}{L}\E\sum_{y\in \mathcal Y}\mathcal H_y
 \ge 2a\varepsilon p(1-p)\pi^2/6>0 .
\end{equation}
This estimate uses only the one-site hit probabilities. In
particular no independence of the different hits is needed.

\subsection{Passage to one infinite law and ergodicity}
Average over a uniform cyclic shift and lift periodically to \(\Z\).
This preserves the mode identities by invariance of the comparison
law. A subsequence converges on \(\{0,1,2\}^{\Z}\) to a shift-invariant
law \(\mu\) with \(\E_\mu N_0=a\) and
\(\E_\mu(N_0)_2=\lim b_L c_L>0\), by bounded cylinder convergence.

Place the approximants at spacing \(b_L\). For fixed \(F\) of order
\(r\) the absolute factorial sum is bounded by
\(2^r\sum_{j\in\Z^r}|F(b_Lj)|\), with uniformly vanishing tails
since \(b_L\ge a/2\) eventually. Finite sums converge by continuity
in the spacing and weak convergence. To compute the limit, first
sum over distinct circle labels and all their lifts. Periodization
gives coefficients \(L^{-r}\widehat F(m/L)\), vanishing unless
each \(|m_i|\le H_L\). The finite identities and continuous circle
kernel therefore give exactly
\[
             \int_{\R^r}F(x)\det[K_L^{\circ}(x_i,x_j)]\dd x .
\]
The other terms in the lifted statistic contain two distinct lifts
of one circle label separated by at least \(L\). They vanish by the
same tail bound. The determinants lie in \([0,1]\) and after
conjugation have entries \(\sin(\pi u)/(L\sin(\pi u/L))\)
at displacement \(u\). Dominated convergence proves \eqref{P} for
\(\mu\). The subsequence was selected on the count space before
choosing \(r,F\).

\stephead{Selection of an ergodic law}
The limit need not be ergodic. Each factorial constraint at spacing
\(a\) is continuous on laws supported on \(\{0,1,2\}^{\Z}\) by the
uniform tail estimate. The shift-invariant laws on this space
with these identities and mean \(a\) form a nonempty compact convex
set. Maximize \(\E(N_0)_2\) on it. Then successively maximize a countable
enumeration of cylinder probabilities on the preceding maximizers.
The nested compact faces meet in a singleton, since cylinder
probabilities determine a law. This extreme law has positive contact.
Conditioning a member on an invariant event of positive probability
preserves \eqref{P}, since \(\E \one_E Z_n\) for its indicator \(\one_E\)
is constant and square summable by \eqref{eq:bessel}. The site mean
is preserved by the first-order identity with a nonzero-integral test
of radius \(<B<1/a\), using \(\sum_j F(aj)=a^{-1}\int F\).
For a nontrivial invariant event both conditional laws would
therefore be admissible. Their mixture maximizes the first functional,
so both maximize it. Induction places both in every successive face,
contradicting the singleton intersection.
The maximizing law is therefore shift ergodic. By the ergodic theorem its spatial mean
of \((N_j)_2\) equals the positive expectation almost surely.

\stephead{Translation to a physical grid}
Placing the count law at a fixed offset translates the test by a
common vector. This preserves its frequency support and \(L_r(F)\).
Integrating over any independent offset law preserves \eqref{P}.
For a uniform independent offset the product law is invariant under
rotation of the offset and the corresponding shift at wrap-around. An event invariant
under real translations has almost surely constant field sections by
integer-shift ergodicity. Thus its conditional probability given
the offset is zero or one almost everywhere. This function of the
offset is invariant under rotations in \(L^1\), so averaging makes
it constant almost everywhere. Integrating
the site mean and ordered contact over a fundamental cell gives the
asserted intensities. This proves Theorem~\ref{th:B}. The lower bound
in \eqref{eq:pos} cannot be uniform as \(\alpha\uparrow h(a)\),
by Corollary~\ref{cor:stability} below. This observation is not
used to prove uniqueness.

\section{Why a positive fraction determines the law}\label{sec:common}

Return to a specified grid and remove its fixed offset. In index
units write \(P=\pa\), \(Q\) for any competitor and \(X_{\rm ind}\)
for the counting measure on \(\Z\). We compare factorial expectations on the box of radius
\(\alpha\). By sampling \(P\) is admissible. Write
\[
                      \alpha_* = h(a)=(1-\rho(a))/2 .
\]
By restriction of tests, uniqueness at \(\alpha_*\) implies uniqueness at
every larger admissible radius. It is enough to prove the endpoint. Supplement~\ref{sub:strict} gives a separate one-window
argument when \(\alpha>\alpha_*\).

Suppose for a moment that each competitor contained the same
fraction \(\gamma>0\) of \(P\). Removing it and normalizing the
remainder would give another competitor. After \(k\) repetitions
only \((1-\gamma)^k\) of the mass would be undetermined.
This observation sets our target. We need enough information to
recover a fixed fraction of the reference law.

\subsection{Average the test and keep the original candidate}
Write \(Qf=\int f\dd Q\) and let \(\tau\) be the unit shift on
the space of counts. This space has its product topology.
Call a probability law a competitor if it matches \(P\) on the
box of radius \(\alpha\) at every order. This class contains
\(P\) and is closed under integer shifts.

Suppose there are positive measures \(\mu_N\) of mass at most one,
the same for all competitors, such that for some \(\gamma>0\),
every continuous \(0\le f\le1\), integer \(j\) and competitor \(Q\),
\begin{equation}\label{eq:goal}
 \limsup_N\mu_N(f\circ\tau^j)\le Qf,\qquad
 \liminf_N\mu_N(1)\ge\gamma .
\end{equation}
Taking \(Q=P\) and \(j=0\) gives
\(\limsup_N\mu_N f\le Pf\). We claim that \(Q\ge\gamma P\).

Put \(p=Pf\). Given \(\varepsilon>0\), a finite convex average
\(g\) of translates of \(f\) satisfies \(P[(g-p)^2]<\varepsilon\).
Indeed, starting with \(g=f\), suppose \(P[(g-p)^2]\le d\), \(d>0\).
Mixing gives a translate with
\(P[g(g\circ\tau^j)]\le p^2+d/2\). Replacing \(g\) by
\((g+g\circ\tau^j)/2\) preserves its mean and reduces the variance
bound to \(3d/4\). Start with \(d=1\) and iterate finitely often.

Now \(\limsup_N\mu_N g\le Qf\) by the first inequality in
\eqref{eq:goal}. The bound for the reference applies to \((p-g)^2\).
If \(b=\gamma p-Qf>0\), choose the average with
\(\varepsilon<b^2\). Since \(2b(p-g)-b^2\le(p-g)^2\) and
\(\mu_N(1)\le1\), we would have
\[
 b^2\le\liminf_N\mu_N\big(2b(p-g)-b^2\big)
 \le\limsup_N\mu_N[(p-g)^2] < b^2 .
\]
Consequently \(Qf\ge\gamma Pf\). Approximate indicators of closed
sets from above by \((1-k\,\mathrm{dist}(\cdot,A))_+\) in a compatible
metric and use inner regularity. We obtain \(Q\ge\gamma P\) for
every competitor with the same \(\gamma\). The average was fixed
before the limit in \(N\), and the competitor was never averaged.
\Needspace{7\baselineskip}
\begin{lemma}[A common part forces uniqueness]\label{lem:dom}
Suppose a finite positive measure \(\mu\) of mass \(\lambda>0\)
is dominated by every law that matches \(P\) on the box of radius
\(\alpha\) at all orders. Then \(P\) is the only such law.
\end{lemma}
\begin{proof}
Apply the finite-average argument to the constant sequence
\(\mu_N=\mu\) with \(\gamma=\lambda\). The first inequality in
\eqref{eq:goal} follows by translating the competitor
in the opposite direction. Thus \(Q\ge\lambda P\) for each matching
law \(Q\). If \(\lambda=1\) equality follows from the total masses.
Otherwise the probability \(Q_1=(Q-\lambda P)/(1-\lambda)\)
has density at most \(1/(1-\lambda)\) with respect to \(Q\).
Its test expectations are finite and it satisfies the same
identities by linearity. The bound applies to \(Q_1\) with the
same \(\lambda\). Iteration gives matching probabilities \(Q_k\)
such that
\[
       Q=\big[1-(1-\lambda)^k\big]P+(1-\lambda)^k Q_k .
\]
Letting \(k\to\infty\) proves \(Q=P\).
\end{proof}

\subsection{The separating test we need}
We will construct \(\mu_N\) by keeping configurations selected
with a common rule. The following is the only property of the
critical windows used in this section. Its proof occupies
Sections~\ref{sec:windows}--\ref{sec:raysproduct}.
\begin{prop}[Separating tests on a union of windows]\label{prop:line}
Let \(W_n=[-n,n]\cap\Z\). For all sufficiently large integers \(N\)
there are families \(\cG_n\) of nonempty subsets of \(W_n\),
\(N\le n\le2N\), such that
\begin{equation}\label{eq:linecut}
 P\bigl(\exists n\in[N,2N]\colon X_{\rm ind}|_{W_n}\in\cG_n\bigr)
                 \ge p_*>0
\end{equation}
with \(p_*\) independent of \(N\). Identify sets with simple
configurations. For each \(S\in\cG_n\) there is a real Schwartz
function \(F_S\) with Fourier radius strictly below \(\alpha_*\),
nonnegative on \(\Z\), positive on \(S\), zero on \(W_n\setminus S\),
and satisfying
\begin{equation}\label{eq:ntail}
 \frac{F_S(j)}{\min_{i\in S} F_S(i)}
 \le N^{-40}(1+|j|/N)^{-6}\qquad(j\notin W_n,\ j\in\Z).
\end{equation}
\end{prop}

The lower bound in \eqref{eq:linecut} concerns the union of the
events. The probability for any particular window could be small.
We will sum the errors over all the windows and use the same
auxiliary marks at every size. This will make the rule for
selecting the first success common to every law.

\subsection{Thinning and the probability of a finite pattern}
A sharp spatial cutoff generally destroys the Fourier constraint.
We replace it by a smooth retention probability and compensate for
that probability in a generating function.
Choose an even nonnegative Schwartz probability density \(\kappa\)
of Fourier radius \(<\alpha_*\) with positive mass on every open
interval. For example, square and normalize a nonzero real even
Schwartz function of Fourier radius \(<\alpha_*/2\), using analyticity
to exclude an interval of zeros. Set
\(\chi_n=\kappa*\one_{[-n-1/2,n+1/2]}\).
Then \(0<\chi_n<1\), \(\chi_n\uparrow1\), and the Fourier support
of \(\chi_n\) is contained in that of \(\kappa\). Give each occurrence
label one independent uniform mark on \([0,1]\), used at every
scale. Let \(Y_n\) retain the labels with mark at most \(\chi_n(j)\)
at site \(j\). These configurations are finite almost surely by
the bounded site means from \eqref{eq:mom}. Denote their distributions
by \(P_n,Q_n\).

\begin{lemma}[A generating function for the retained labels]\label{lem:mark}
For any Schwartz \(F\) nonnegative on \(\Z\) with Fourier radius
\(<\alpha\), put \(U=F/\chi_n\) on \(\Z\). For \(k\ge0\),
\[
             \one_{\{|Y_n|=k\}}\prod_{y\in Y_n}U(y)
\]
has equal finite expectations for the two laws. Products count
occurrences with their multiplicities.
\end{lemma}

\begin{proof}
The conditional generating product is
\(\prod_x(1-\chi_n(x)+zF(x))\). In its expansion about factors
one, the coefficient sums are factorial integrals. For
\(|z|\le R\) they have the common absolute majorant
\[
  \sum_{q\ge0}\frac{\E X_{\rm ind}^{[q]}((\chi_n+RF)^{\otimes q})}{q!}
       \le \exp\!\left(a\sum_{j\in\Z}(\chi_n(j)+RF(j))\right)
\]
by matching with \(P\) and Hadamard's inequality.
The marked side is integrable on the same disk even if \(U\)
is unbounded, since its absolute product is bounded by
\(\prod_{y\in Y_n}(1+RU(y))\), of conditional expectation
\(\prod_x(1+RF(x))\). The two entire expectations therefore
agree coefficient by coefficient. Supplement~\ref{sup:mark}
justifies the passage from finite sets of labels.
\end{proof}

\subsection{A repeat in place of a missing site}
A test vanishing on the vacant sites cannot distinguish two
configurations supported on the same set of allowed sites.
For example, on \(S=\{-1,0,1\}\), replacing the two outside
occurrences by two more at \(0\) leaves three labels at the
center. No zero of the test detects the change. To detect a missing site \(j\), multiply the
test by \((j-x)^2\). This does not enlarge its Fourier support.

We use thinning size \(\ell=n\) at equality. We keep \(\ell\)
separate in the comparison so that it also applies to
Supplement~\ref{sub:strict}.

Fix \(N\le n\le2N\), an integer \(\ell\ge1\) and a family
\(\mathcal A\) of nonempty subsets of \(W_n\). Suppose that for
each \(S\in\mathcal A\) a real Schwartz test \(F_S\) of radius
\(<\alpha\) is nonnegative on \(\Z\), positive on \(S\), zero on
\(W_n\setminus S\), and satisfies \eqref{eq:ntail} with the
spatial scale \(N\) in \(1+|j|/N\) replaced by a fixed
\(\mathcal T\in[N,N^7]\). These are
assumptions on the tests only. Put \(U=F_S/\chi_\ell\) and, for
a finite multiset \(Y\), set
\[
 B_S(Y)=\one_{\{|Y|=|S|\}}
          \frac{\prod_{y\in Y}U(y)}{\prod_{i\in S}U(i)},\qquad
 \mathsf v_j(Y)=\frac{\prod_{y\in Y}(j-y)^2}
                {\prod_{i\in S\setminus\{j\}}(j-i)^2}\quad(j\in S).
\]
The numerator of \(\mathsf v_j\) vanishes as long as one occurrence
survives at \(j\). Only missing sites can therefore contribute.
Both \(B_S\) and \(B_S \mathsf v_j\) have equal expectations under \(P_\ell,Q_\ell\),
by applying Lemma~\ref{lem:mark} also to \((j-x)^2 F_S(x)\) with the
original normalizing constants. Polynomial multiplication preserves
spectral support.

For a multiset \(Y\ne S\) of size \(|S|\), cancel one occurrence
at each common site of \(S\) and \(Y\). Let \(D\) be the set of
missing sites of \(S\) and \(E\) the excess multiset of \(Y\).

Define \(R_j\) by the partial fractions
\[
   \frac{\prod_{e\in E}(z-e)}{\prod_{j\in D}(z-j)}
           =1+\sum_{j\in D}\frac{R_j}{z-j}.
\]

Then for \(j\in D\),
\[
 \mathsf v_j(Y)=\left(\frac{\prod_{e\in E}(j-e)}
                   {\prod_{i\in D\setminus\{j\}}(j-i)}\right)^2
       =R_j^2 .
\]

At any \(e\in E\), \(\sum_j R_j/(e-j)=-1\). Cauchy--Schwarz
gives \(\sum R_j^2\ge3/\pi^2\) since the sum of inverse squared
distances is at most \(\pi^2/3\). This already suffices with
coefficient \(\pi^2/3\) below. We use the sharp bound \(1/2\)
of Lemma~\ref{lem:res} in Supplement~\ref{sup:res}, attained
precisely when \(e-1,e+1\) are replaced by \(e,e\).

For \(j\in S\setminus D\) we have \(\mathsf v_j(Y)=0\). Hence
Lemma~\ref{lem:res} gives the pointwise inequality
\begin{equation}\label{eq:residue}
 \one_{\{Y=S\}}\ \ge\ B_S(Y)\left(1-2\sum_{j\in S}\mathsf v_j(Y)\right).
\end{equation}
At \(Y=S\) both sides equal one. For other cardinalities both
sides vanish. The coefficient \(2\) is optimal in the underlying
residue inequality. Any uniform positive lower bound in
Lemma~\ref{lem:res} would suffice for the limiting argument.

Take expectations in \eqref{eq:residue} under \(Q_\ell\), transfer
the right side to \(P_\ell\), and use \(B_S\ge\one_{\{Y=S\}}\). This gives
\begin{equation}\label{eq:atom}
 Q_\ell(S)\ge P_\ell(S)-\epsilon_{n,\ell}(S),\qquad
 \epsilon_{n,\ell}(S)=2\E_{P_\ell}\left[B_S\sum_{j\in S}\mathsf v_j\right].
\end{equation}
The error thus involves only the simple reference law. In particular,
a wrong pattern making a nonzero contribution must retain at least
one point outside the window.

\Needspace{6\baselineskip}
\begin{lemma}[Summability of the errors]\label{lem:err}
Under these hypotheses,
\(\sum_{S\in\mathcal A}\epsilon_{n,\ell}(S)=O(N^{-17})\)
uniformly in \(n,\ell\), the family and the tests.
\end{lemma}

The cancellation that makes the estimate uniform occurs before
we sum over patterns. An exterior point \(e\) costs a factor
\(1/\chi_\ell(e)\) in the product. Its probability of retention
contributes the inverse factor. After summing over the exterior
location, the remaining cost is
\[
 N^{-40}\sum_{e\in\Z}(1+|e|/\mathcal T)^{-6}
                  (1+|e|+2N)^2=O(N^{-19}).
\]
For each missing site there are at most \(2n+1\) choices,
and the sum of the squared residues costs one further factor
\(2n+1\). The complete summation is in Supplement~\ref{sup:err}.
Over all \(N+1\) windows the total error is \(O(N^{-16})\).

Now put \(\mathcal A=\cG_n\), \(\ell=n\),
\(\mathcal T=N\) and \(\epsilon_n(S)=\epsilon_{n,n}(S)\).

\subsection{Selecting a pattern with the same rule for every law}
The events \(Y_n\in\cG_n\) can overlap. To compare their union we
first show that thinning retains a positive probability of success.
We then compute the probability that a given success is the first one.

\stephead{Survival of a successful window}
On the event in \eqref{eq:linecut} choose the first successful
\emph{unthinned} restriction of the reference. Conditional on this
input, the chance of keeping exactly the restriction and no exterior
sites is at least
\[
 \prod_{j\in W_n}\chi_n(j)\prod_{j\notin W_n}(1-\chi_n(j))\ge c_\kappa>0.
\]
Put \(u_0=\int_{-1/2}^{1/2}\kappa(x)\dd x>0\).
For \(j\in W_n\) the interval for \(\chi_n(j)\) contains this
central cell, while outside it is disjoint from the cell up to
endpoints. Thus every factor is at least \(u_0\). At distance \(k\)
sites from the nearest edge site on the same side of the boundary,
the deficit of a factor is bounded by
\(\int_{|x|\ge k+1/2}\kappa(x)\dd x\). There are at most four factors
at each depth, so the total deficit is uniformly bounded. Use
\(-\log u\le (1-u)/u_0\) for \(u_0\le u\le1\). The probability of
some thinned success \(Y_n\in\cG_n\) is therefore at least
\(p_*c_\kappa\).

\stephead{The conditional rule for earlier windows}
For every input law stop at the first \emph{thinned} success between
\(N\) and \(2N\), returning \(Y_N\) on failure. Given \(Y_n=S\),
the earlier retained labels are obtained by giving its occurrences
independent uniforms on \([0,\chi_n(j)]\) and comparing with the earlier
thresholds. Indeed, first fix the input and the identities of the
retained labels. The retained marks then have the stated independent
uniform laws. At a site with \(s_j\) retained occurrences this product
law depends only on \(s_j\) and \(\chi_n(j)\), regardless of the number
of unobserved labels. Forgetting the identities and averaging over
the conditional input law therefore gives the same prescription.
Absent labels cannot have been retained earlier. The resulting
probability \(w_n(S)\) of no earlier success is independent of the
input law, since we can use this formula to define it at every \(S\).
When \(Q_n(S)=0\) the probability of first success there and the
product \(w_n(S)Q_n(S)\) both vanish.

Write \(\tau_*\) for the first success, with \(\tau_*=\infty\)
on failure. For every input law \(Q\),
\[
 \PP_Q(\tau_*=n,\ Y_n=S)=w_n(S)Q_n(S)\qquad(S\in\cG_n).
\]
Only \(Q_n(S)\) changes with the input law. With fresh marks a
label absent from \(Y_n\) could have appeared earlier, so we would
need the conditional law of the unobserved labels as well.

\subsection{The common fraction}
Denote by \(\delta_S\) a point mass on the full configuration space,
with zeros outside \(S\). The measure
\[
 \mu_N=\sum_{n=N}^{2N}\sum_{S\in\cG_n}
        w_n(S)[P_n(S)-\epsilon_n(S)]_+\,\delta_S
\]
has mass at least \(p_*c_\kappa-O(N^{-16})\) by Lemma~\ref{lem:err}.
By \eqref{eq:atom} it is dominated by \emph{every stopped law},
including that of the reference. At finite \(N\) this does not
assert domination by the original process.

The returned configuration lies coordinatewise between \(Y_N\)
and the input. With common marks it therefore converges locally
almost surely to the input.

For \(X\sim Q\), use the law of \(\tau^{-j}X\) as the
competitor in the stopped comparison and test with \(f\circ\tau^j\).
Since the returned configuration converges locally, bounded
convergence gives the first inequality below. Use the reference
itself for the second, and the mass estimate for the third.

\begin{equation}\label{eq:dominatedmean}
 \limsup_N\mu_N(f\circ\tau^j)\le Qf,\qquad
 \limsup_N\mu_N f\le Pf,\qquad
 \liminf_N\mu_N(1)\ge\gamma:=p_*c_\kappa/2>0 .
\end{equation}

Thus \(Q\ge\gamma P\) for all competitors, and
Lemma~\ref{lem:dom} gives uniqueness as soon as
Proposition~\ref{prop:line} is proved. Averaging the competitor
itself could have erased a multiple point at one isolated site.

\section{Finding a window with enough odd gaps}\label{sec:windows}

At equality, a surplus of odd gaps confined to the middle
leaves the outermost occupied sites poorly separated from the exterior.
We prove the probabilistic input to Proposition~\ref{prop:line}
at many distances from each end under the reference law \(P\).
For a simple pattern \(S\)
on \(W_n\) let \(A_j\) indicate a successive pair starting at \(j\)
with both endpoints in \(S\) and odd separation. There is no closing
gap. Write \(\rho=\rho(a)\) and put
\[
 d_n(j)=n-|j|,\qquad f_n(j)=H/\sqrt N+1/(2\sqrt{1+d_n(j)}),
 \qquad \cL(t)=1+\log^+(N/t),
\]
where \(\log^+ x=\max(0,\log x)\). Here \(H\) is a fixed positive
parameter. The inward coordinate at an end is \(j(k)=-n+k\) or
\(j(k)=n-k\).

We call the choice of the radius \(n\) a \emph{cut}. A ring at
an end consists of the sites with inward distances \(r\le k<2r\). The two
terms in \(f_n\) serve different purposes. The constant term changes
the number of odd gaps by order \(H\sqrt N\). The other term
accumulates a contribution of order \(\sqrt r\) between distances
\(r\) and \(2r\) from either end.

\stephead{What the three estimates will do}
Write the odd-gap excess as a nonnegative contribution \(b\) and
a signed error \(e\). Think of a selected site at distance \(d\)
from the nearer end. In Section~\ref{sec:mask} we shall construct a
product whose logarithm gains at least a constant times \(\sqrt{d/r}\)
per unit of \(b\) at distance \(r\) from that end, for \(r\) well
above \(d\) and well below \(N\). Thus \(\sqrt r\) units on one
ring contribute order \(\sqrt d\). Adding over rings gives the
logarithmic gain needed to survive rounding the roots of the product.
The center deals with sites for which few such rings remain.

This explains part (a) below. The error enters through a kernel
with a logarithmic singularity at the selected site, so part (b)
controls short intervals. Farther away the kernel has a factor
\(\sqrt{d/u}\) at distance \(u\) from the end. Part (c) takes the
weighted sum before bounding it, saving cancellation between rings.
The exponent \(3/4\) lies between the fluctuation scale \(1/2\) in
the logarithm and the linear gain in that logarithm.

\Needspace{20\baselineskip}
\begin{lemma}[Choice of a cut]\label{lem:cut}
There exist \(c,C>0\), depending
only on \(a\), with the following property. Fix \(H\ge1\) and take
\(N\) sufficiently large in terms of \(a,H\). With \(P\)-probability
at least \(p(H)=\e^{-4H^2}/12\), some integer \(n\in[N,2N]\)
admits a decomposition
\[
                         A_j-\rho=b_j+e_j\qquad(j\in W_n)
\]
with the following properties. Here and below a dyadic
length is an integer power of two.
\begin{enumerate}[(a)]
\item \(0\le b_j\le C f_n(j)\), and
\(\sum_{|j|\le n/2} b_j\ge cH\sqrt N\).
At either end \(\sum_{r\le k<2r}b_{j(k)}\ge c\sqrt r\)
for all dyadic \(\sqrt N\le r\le N/4\).
\item For each end, \(1\le t\le8N\) and every interval \(I\) of
\(\ell\) consecutive integers in \([0,2t]\cap[0,2n]\),
\begin{equation}\label{eq:interval}
 \left|\sum_{k\in I}e_{j(k)}\right|
 \le C\sqrt \ell\sqrt{1+\log^+(2t/\ell)+\log(2+\cL(t))}.
\end{equation}
\item For either end and \(1\le t\le2n\),
\begin{equation}\label{eq:weighted}
 \left|\sum_{k=\lceil t\rceil}^{2n}
            e_{j(k)}/\sqrt k\right|\le C \cL(t)^{3/4}.
\end{equation}
\end{enumerate}
\end{lemma}

\noindent\textit{Proof strategy.}
We will expose a family of local choices that, conditionally,
are independent. By slightly increasing some of their probabilities
we produce the positive term \(b\) in part~(a). Concentration estimates
give parts~(b) and~(c) for the remaining fluctuations. For a fixed cut,
the sum of squares of the changes in the field can grow like \(\log N\),
so the cost of changing probabilities at that cut may be unbounded.
Averaging the likelihoods over \(n\) keeps the second moment bounded.
The exposure must therefore be made once, before the cut is chosen.

\subsection{Concentration in a finite projection}\label{sub:conc}
Work on the even cycle of Section~\ref{sec:prelim} with
\(M>100N\) and rank \(\lfloor aM\rfloor\). Take \(M\) arbitrarily
large at fixed \(N\). Use the concentration bound \eqref{eq:concentration} of
Section~\ref{sec:scalar} for the original projection.
Write \(\rho_M\) for the mean number of cyclic odd gaps per site.
By Lemma~\ref{lem:rho} we may require \(N|\rho_M-\rho|\le1\).
The endpoint of a gap can lie arbitrarily far from its starting
site. To use concentration on an interval we count only gaps
internal to that interval. At most the last occupied site loses
a successor. Lemma~\ref{lem:fluct} will apply this observation
to every level set of a weight.

\subsection{A balanced change of two particles}
The obstacle is the conditional probability of a local change.
Moving a single particle produces a long-range field. Moving two
in opposite directions cancels its leading term. The remaining
effect of every exterior particle has the same sign, so we can
bound the field by filling the entire exterior.

Take centers in one residue class modulo \(256\) in
\([-2N+4,2N-4]\). For definiteness start at \(-2N+4\).
On the seven sites centered at \(i\) call the two words
\[
                   1010101 \quad\hbox{and}\quad 1100011
\]
eligible, with orientations \(X_i=0,1\), respectively.
Reveal which centers are eligible and all bits outside their
blocks. Each choice keeps the two endpoints, the count and the
sum of positions fixed. Only the three internal gaps change.
On a block wholly inside the window the change \(0\to1\)
adds two odd starts, at \(D_i=\{i-3,i+2\}\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.22cm,y=1cm,font=\small]
\foreach \x/\t in {0/{i-3},1/{i-2},2/{i-1},3/{i},4/{i+1},5/{i+2},6/{i+3}} {
  \node[above] at (\x,1.56) {\(\t\)};
  \draw[black!13] (\x,-.12)--(\x,1.55);
}
\foreach \y in {0,1.36} {
  \draw[black!48] (0,\y)--(6,\y);
  \foreach \x in {0,6}{\fill[ink] (\x,\y) circle(3pt);}
  \foreach \x in {1,2,3,4,5}{\draw[black!45,fill=white] (\x,\y) circle(2pt);}
}
\foreach \x in {2,4}{\fill[teal] (\x,1.36) circle(3pt);}
\foreach \x in {1,5}{\fill[teal] (\x,0) circle(3pt);}
\draw[teal,->,thick] (1.94,1.23)--(1.07,.13);
\draw[teal,->,thick] (4.06,1.23)--(4.93,.13);
\node[anchor=east] at (-.28,1.36){\(X_i=0\)};
\node[anchor=east] at (-.28,0){\(X_i=1\)};
\node[anchor=west] at (6.28,1.36){Gaps \(2,2,2\)};
\node[anchor=west] at (6.28,0){Gaps \(1,4,1\)};
\end{tikzpicture}
\caption{The outer particles shield the exterior gaps. The two
inner particles move one step each, preserving their midpoint.}
\label{fig:balanced}
\end{figure}

\stephead{The worst exterior is explicit}
Write \(s_u=\sin(\pi u/M)\) for \(1\le u<M\). The Fourier
determinant gives a factor \(4s_u^2\) for each occupied pair of
separation \(u\). Every assignment of the eligible orientations
has positive weight, since it preserves the rank. Fix all the
other orientations. Comparing the six internal pairs and then
the occupied exterior sites \(E\), measured clockwise from \(i\),
gives the conditional odds
\[
 \frac{\PP(X_i=1\mid\text{rest})}{\PP(X_i=0\mid\text{rest})}
   =\left(A_0\prod_{u\in E}c_u\right)^2,\qquad
 A_0=\frac{s_1^2s_5^2}{s_2^3s_4},\qquad
 c_u=\frac{s_{u+2}s_{u-2}}{s_{u+1}s_{u-1}} .
\]
For \(4\le u\le M-4\) the last ratio is
\((s_u^2-s_2^2)/(s_u^2-s_1^2)\in(0,1)\).
The product over the entire range telescopes to \((s_2/s_5)^2\).
The empty and full exteriors thus give bounds irrespective of
whether either is compatible with the rank. In particular
\[
 \frac1{64}\le\left(\frac{s_1^2}{s_2s_4}\right)^2
 \le \mathrm{odds}\le A_0^2<1.
\]
Indeed \(s_j\le j s_1\) for \(j=2,4\). Monotonicity of
\(\sin t/t\) on \((0,\pi)\) gives \(s_5/s_j\le5/j\) for \(j=2,4\),
so \(A_0\le25/(32\cos^2(\pi/M))<1\) for large \(M\).

\stephead{The total influence of the other blocks}
The conditional weight is proportional to
\[
 \exp\left(\sum_i\lambda_i X_i+\sum_{i<k}J_{ik}X_i X_k\right)
\]
because the logarithm is a sum of pair contributions.
Here \(\lambda_i\) is the log odds with every other eligible orientation
set to zero. Write \(d_r=\log s_{r+1}-\log s_r\) and
\(l(u)=\log c_u=d_{u+1}-d_{u-2}\).
For center separation \(r=|k-i|\) we have
\[
 J_{ik}/2=l(r-2)+l(r+2)-l(r-1)-l(r+1).
\]
The differences \(d_r\) decrease, by concavity of log sine.
Each of these four \(l\)'s lies in \([d_{r+3}-d_{r-4},0]\).
The intervals \([r-4,r+3]\) on either side of a fixed center are
disjoint, and \(d_{r+3}\ge0\) since \(M>100N\). Consequently
\[
       \sum_{k\ne i}|J_{ik}|\le8d_{252}\le8/252<1/24 ,
\]
using \(s_{253}/s_{252}\le253/252\).

In particular no individual field needs a favorable exterior.
The pair interaction can be negative, so a device that forces
two ones on every marked edge would be invalid. We instead record
the values actually present.

\stephead{Recovering independent choices}
For each edge put \(w=\exp(J_{ik}X_iX_k)\) and
\(c=\min(1,\e^{J_{ik}})\). Split \(w=c+(w-c)\).
Conditional on the orientations, tag the edge independently
with probability \(1-c/w\), recording \emph{both} endpoint
values on a tag. This probability is at most
\(1-\exp(-|J_{ik}|)\le |J_{ik}|\). An untagged edge contributes
the constant \(c\). All tagged edges have fixed endpoints.
Thus given the enlarged information \(\cS_0\), the untouched
eligible vertices \(\cF\) are independent, with probabilities
\(p_i=(1+\e^{-\lambda_i})^{-1}\in[1/65,1/2]\).
This exposure is made once for all cuts.

\begin{lemma}[Free centers for the balanced move]\label{lem:balanced}
For each fixed interval of length \(\ell\) in \([-2N,2N]\),
the probability that it contains fewer than \(c_0\ell\) free
centers is at most \(C\e^{-c\ell}\). The constants \(c_0,c,C>0\)
depend only on \(a\), for all sufficiently large \(\ell\) and
sufficiently large even \(M>100N\).
\end{lemma}
\begin{proof}
There are \(b=\ell/256+O(1)\) candidates. Each has probability
at least \(\eta(a)>0\) of displaying the first word, by full
support, cyclic invariance and local convergence. The count has
oscillation at most one on each of \(7b\) bits.
By \eqref{eq:concentration}, fewer than \(\eta b/2\) successes
have probability at most \(2\exp(-\eta^2 b/56)\).
Given the orientations and \(k\) eligible centers in the interval,
the number \(Z\) of tags touching them has conditional mean at
most \(k/24\), including edges crossing the interval boundary.
Independence gives
\[
 \PP(Z>k/4\mid\text{configuration})
 \le\exp\bigl((\e-1)k/24-k/4\bigr)\le \e^{-k/8}.
\]
Each tag removes at most two centers. On the two good events
at least \(\eta b/4\) remain.
\end{proof}
The five-site version of this assertion, with a different
conditional law, is proved separately in Supplement~\ref{sec:five}.

\subsection{Changing the probabilities at one cut}
We now prove the three estimates in Lemma~\ref{lem:cut} under a
change of measure that depends on \(n\). All expectations without
a change of measure refer to the original projection and the auxiliary
tags.
For each \(n\) give the free centers with \([i-3,i+3]\subset W_n\)
the additional field \(s_{ni}=f_n(i)/8\), and put \(s_{ni}=0\)
elsewhere. The likelihood
\[
                  \mathcal R_n=\prod_{i\in\cF}
                    \frac{\e^{s_{ni}X_i}}{1-p_i+p_i\e^{s_{ni}}}
\]
has conditional mean one given \(\cS_0\), so the exposed information
retains its law. We couple the two samples by drawing this
information once. Conditional on it, take independent uniforms \(U_i\)
and use the same \(U_i\) for the two Bernoulli trials at \(i\).
The first marginal is the original projection with its tags,
so the original concentration estimates apply. The second is the
tilted sample at this cut. We seek the decomposition for this
second sample, using the first one to bound its fluctuations.
The new success probability is at least the old one. The indicators
of upward flips \(Y_i\) are conditionally independent with probabilities
\[
                r_i=\frac{p_i\e^{s_{ni}}}{1-p_i+p_i\e^{s_{ni}}}-p_i .
\]
For \(N\ge4H^2\) we have \(0\le s_{ni}\le1\).
The logistic derivative gives \(0\le r_i\le s_{ni}/4\) and
\(r_i\ge c_*s_{ni}\) when \(p_i\in[p_0,1-p_0]\), with \(p_0=1/65\). Indeed the derivative
\(p(1-p)\e^v/(1-p+p\e^v)^2\) has a positive minimum on
\([p_0,1-p_0]\times[0,1]\).
In the coupled sample put
\begin{align*}
 b_j&=\sum_{i\in\cF}r_i\one_{D_i}(j),\\
 e_j&=A^{\rm orig}_j-\rho+
               \sum_{i\in\cF}(Y_i-r_i)\one_{D_i}(j).
\end{align*}
\stephead{The positive contribution}
All changed blocks are internal. The three-gap calculation gives exactly
\(A_j-\rho=b_j+e_j\). The pointwise upper bound follows by comparability
of \(f_n\) at distance at most three. Indeed the two values of
\(1+d_n\) differ by at most three and their ratio is between
\(1/4\) and \(4\). Apply Lemma~\ref{lem:balanced} to the central half and
each ring after trimming four sites at each end.
Each usable center in the central half contributes at least \(cH/\sqrt N\), each ring
center at least \(c/\sqrt r\), on the bounded fields.
The trimmed rings have length \(r-8\ge r/2\) for all sufficiently
large \(N\). At fixed \(n\) there are \(O(\log N)\) rings. The sum of the failure bounds is at most
\[
 C'\e^{-c'N}+
 C'\log(2N)\exp\bigl(-c'\sqrt N\bigr)=o(1)
\]
for some \(c'>0\), uniformly in the cut. The minimum trimmed length
eventually exceeds the threshold in Lemma~\ref{lem:balanced}. This gives
part (a) at one cut under its tilted law, independently of \(H\) once
\(N\) is large enough.

\stephead{What remains random}
For an interval count, a gap can end outside the interval.
Count only internal gaps at each positive level of a weight \(w\).
On each interval component this loses at most the last occupied
start. Changing bit \(j\) now has influence at most \(2w_j\).
For the other term of \(e\), disjointness of the \(D_i\) bounds
the sum of squared ranges by \(2\|w\|_2^2\). Combining the
two estimates costs no independence between the errors.

In particular an interval of length \(\ell\) and a tail beginning
at an integer \(1\le t\le 2n\) satisfy, respectively,
\[
 \left|\sum_{j\in I}e_j\right|\le6+u\sqrt\ell,\qquad
 \left|\sum_{k=t}^{2n}\frac{e_{j(k)}}{\sqrt k}\right|
       \le6+u\sqrt{3\cL(t)}
\]
each with failure probability at most \(4\e^{-u^2/32}\).
Lemma~\ref{lem:fluct} and Supplement~\ref{sup:uniform}
give the estimates and show how to impose them simultaneously
at one fixed cut. For the tail, taking \(u=16\cL(t)^{1/4}\) at dyadic \(t\)
makes the failure probabilities summable and gives the exponent
\(3/4\). The two sums of failure probabilities are each below \(1/8\).
Part (a) fails with probability below \(1/4\) for large \(N\).
Consequently the tilted law gives its own cut probability at
least \(1/2\). We need no event on which every cut succeeds.

\subsection{Averaging the likelihoods over the cuts}
\begin{proof}[Completion of the proof of Lemma~\ref{lem:cut}]
We return to the original probability space. The logarithm of the mixed second moment can grow
like \(\log N\) when the cuts are close. We keep the dependence
on their separation until after averaging.
The second derivative of \(\log(1-p+p\e^s)\) is at most \(1/4\).
Integrating the mixed second difference and using conditional
independence yields
\[
 \E[\mathcal R_n\mathcal R_m\mid\cS_0]\le
 \exp\left(\tfrac14\sum_{i\in\cF}s_{ni}s_{mi}\right).
\]

For \(\Delta=|n-m|\), the singular part of the sum is
controlled by
\(\sum_{k=1}^{2N+1}(k(k+\Delta))^{-1/2}\). Splitting at
\(1+\Delta\) leaves only a logarithm of the ratio
\((2N+1)/(1+\Delta)\). With the chosen tilt this gives

\[
 \E[\mathcal R_n\mathcal R_m\mid\cS_0]
 \le \e^{4H^2}\max\{1,N/(1+\Delta)\}^{1/8}.
\]

The exponent \(1/8\) is strictly less than one. Thus averaging
over the separation costs a bounded factor even though the
diagonal bound grows with \(N\). Supplement~\ref{sup:mixed}
gives the constants and the sum. In particular, for
\(\overline{\mathcal R}=(N+1)^{-1}\sum_{n=N}^{2N}\mathcal R_n\),
\[
 \E\overline{\mathcal R}^{\,2}\le 3\e^{4H^2}.
\]

Let \(E_n\) be the event that the pattern at cut \(n\) admits
the decomposition and let \(E=\bigcup_{n=N}^{2N}E_n\). Each tilt
gives its own event probability at least \(1/2\), so
\[
 \E[\overline{\mathcal R}\one_E]
 \ge (N+1)^{-1}\sum_{n=N}^{2N}\E[\mathcal R_n\one_{E_n}]\ge1/2 .
\]
 Cauchy--Schwarz now
gives \(\PP(E)\ge\e^{-4H^2}/12\).
For fixed \(N\), \(E\) depends only on the finite pattern in
\([-2N,2N]\), since existence of a decomposition is a property of
that pattern. Letting \(M\to\infty\) gives the claimed bound for \(P\).
\end{proof}
We may require nonempty patterns. Indeed for an empty pattern the
sum of \(A_j-\rho\) over the window would be \(-(2n+1)\rho\),
incompatible with \(b\ge0\) and \eqref{eq:interval} at \(t=2n\)
for large \(N\).

\section{From an excess of gaps to logarithmic gain}\label{sec:mask}

Fix a nonempty pattern \(S\) satisfying Lemma~\ref{lem:cut}. We now construct
the function \(F_S\) in Proposition~\ref{prop:line}. Prescribing the
zeros inside the window is easy. The difficulty is to keep the
function small at every exterior site, relative even to its
\emph{smallest} value on \(S\), with Fourier radius strictly less
than \(\alpha_*\).

Start with a constant density of roots just below the critical
density. Insert the roots prescribed by the pattern and move the
difference onto two exterior rays. We calculate only the change in
potential, which vanishes outside. The surplus on each ring then
adds a positive amount to the logarithm of every selected value.
Section~\ref{sec:raysproduct} converts the density to a discrete
product by comparing two observations before taking any limit.

We add \(K\) sites at each end of the window to give the outermost
points room for this estimate. The guard width \(K\) is an integer at least two, fixed as \(N\) grows.
A constant denoted by \(C_K\) may depend on \(K\) and the constants
of Lemma~\ref{lem:cut}, and is uniform in \(H\) once \(N\) is
sufficiently large for the fixed \(K,H\). Table~\ref{tab:order}
summarizes the order of choices.

\begin{table}[!htbp]
\centering\small
\caption{Choice of parameters in the proof of Proposition~\ref{prop:line}.}
\label{tab:order}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}p{.32\linewidth}p{.60\linewidth}@{}}
\toprule
Parameters & Dependence and purpose\\
\midrule
\(a\) & The frequency of eligible words, hence the constants in
Lemma~\ref{lem:cut}. The spacing \(256\) is absolute.\\[3pt]
\(c_1,c_2,c_3\) & The gain coefficients use \(c\) and absolute
constants. They are independent of \(K\) and \(H\).\\[3pt]
Guard width \(K\) & Take \(c_3\sqrt K>75\).
The error coefficient \(C_K\) may now depend on \(K\).\\[3pt]
Drift \(H\) & Absorb \(C_K\) in \eqref{eq:gain}.
The resulting probability bound is positive and fixed.\\[3pt]
Size \(N\) & Take \(N\) large at these fixed values. The auxiliary
cycle size in Section~\ref{sec:windows} tends to infinity at fixed \(N\).\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Prescribed roots and the signed density}
Put
\[
             R=n+K+\tfrac12,\qquad m=2\alpha_*-1/N=1-\rho-1/N .
\]
The interval \((-R,R)\) consists of the unit cells of \(W_n\)
and the \(2K\) extra cells, up to endpoints. We call the extra cells
the guard cells. The number \(m>0\) for large \(N\) is our target
density of roots. Its deficit of \(1/N\) from \(2\alpha_*\) leaves
room for the last localization step.

Place a root at each integer of \((-R,R)\) outside \(S\).
In every even internal gap of \(S\), double one of the roots.
Beyond each extreme point of \(S\), double a root in the guard
cells if necessary to make the number on that side even.
Every internal gap now has even root count, and the inner list has
even cardinality.

Let \(r_{\rm in}(y)\) be constant on each unit cell, equal to the
multiplicity of the root at its center. Put \(h_0=m-r_{\rm in}\) on \((-R,R)\) and extend \(b_j,e_j\)
constantly on the corresponding cells, by zero on the \(K\) extra
cells at either end. Then
\begin{equation}\label{eq:surplus}
 |h_0|\le2,\qquad h_0=b+e+v,\qquad
                  \left|\int_I v(y)\dd y\right|\le C_K
\end{equation}
on every subinterval \(I\). Explicitly, \(v=1-r_{\rm in}-A_j-1/N\) on
the window cell at \(j\), and \(v=m-r_{\rm in}\) on a guard cell.
To check the primitive bound, the cells from a selected site
up to but excluding the next one, at distance \(d\), contain
\(d-(d\bmod 2)\) roots. The sum of \(1-r_{\rm in}\) is exactly the
odd-gap indicator there. A partial gap has at most one selected
endpoint and one extra root. Leading and trailing stretches cost
bounded error as well. Rounding endpoints, the loss \(1/N\) on
an interval of length \(O(N)\), and the extra cells cost \(O_K(1)\).
This gives \eqref{eq:surplus} with the indicated positive sign for
\(b\). The pointwise magnitudes of \(b,e,v\) are bounded for large
\(N\), since \(H/\sqrt N\le1\).

\subsection{Redistribution to the two exterior rays}
As in Figure~\ref{fig:rays}, we replace a unit mass at \(y\) inside the interval by a probability
measure on the exterior rays with the same exterior logarithmic
potential. This is balayage in logarithmic potential theory
\cite[\S3]{Saff}. We give the formula and its proof because the size
and the sign of the interior change both matter.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[teal!11] (-3.15,-.18) rectangle (3.15,.18);
\foreach \l/\r in {-4.3/-3.15,3.15/4.3}{
 \fill[ink!19] (\l,-.18) rectangle (\r,.18);
 \draw[black!40] (\l,-.23)--(\l,.23) (\r,-.23)--(\r,.23);
}
\draw[ink,<->] (-6.45,0)--(6.45,0);
\foreach \x in {-4.3,4.3}{\draw[dashed,black!50] (\x,.32)--(\x,1.48);}
\draw[teal,->,thick] (-.9,.12) .. controls (-2,2) and (-4.85,1.7) .. (-5.64,.15);
\draw[teal,->,thick] (-.9,.12) .. controls (.9,2.3) and (4.2,2) .. (5.64,.15);
\fill[teal] (-.9,0) circle(2.5pt);
\node[below] at (-.9,-.17){\(y\)};
\node[below] at (-4.3,-.19){\(-R\)};
\node[below] at (4.3,-.19){\(R\)};
\node[above] at (1.1,.19){Window cells};
\node at (-3.72,.52){\(K\)};
\node at (3.72,.52){\(K\)};
\node[below] at (0,-.78){Interior \(r_{\rm in}\)};
\node[below] at (-5.58,-.78){\(m+B_*\)};
\node[below] at (5.58,-.78){\(m+B_*\)};
\end{tikzpicture}
\caption{The window and its \(K\) guard cells on each side.
The cell boundaries end at \(\pm R\), where \(R=n+K+1/2\).
Distribute \(m-r_{\rm in}(y)\) over both rays according to \(\omega_y\).
This weight can have either sign. We must prove \(m+B_*>0\).}
\label{fig:rays}
\end{figure}
\Needspace{12\baselineskip}
\begin{lemma}[Balayage onto two rays]\label{lem:bal}
For \(|y|<R\) let
\[
 \dd\omega_y(z)=\one_{\{|z|>R\}}\,
 \frac{\sqrt{R^2-y^2}}{\pi\sqrt{z^2-R^2}\,|z-y|}\dd z .
\]
This is a probability and, for real \(x\notin\{-R,y,R\}\),
\begin{equation}\label{eq:bal}
 \int\log|x-z|\dd\omega_y(z)-\log|x-y|=
 \begin{cases}
 G(x,y)=\operatorname{arsinh}
 \dfrac{\sqrt{(R^2-x^2)(R^2-y^2)}}{R|x-y|},& |x|<R,\\[5pt]
 0,& |x|>R .
 \end{cases}
\end{equation}
The singularity at \(x=y\) is logarithmic.
\end{lemma}

Supplement~\ref{sup:bal} derives this identity by transporting
a Cauchy measure. The zero in the exterior lets us move mass
without paying for its distance from an exterior observation.

Apply Lemma~\ref{lem:bal} to each mass element \(h_0(y)\dd y\), with its
sign. The exterior correction \(B_*\) and the change \(\zeta\)
from the constant density are given by
\begin{equation}\label{eq:nu}
 B_*(z)\dd z=\int_{-R}^R h_0(y)\dd\omega_y(z)\dd y,\qquad
 \zeta=-\one_{\{|y|<R\}}h_0(y)\dd y+
                     \one_{\{|z|>R\}}B_*(z)\dd z .
\end{equation}
Then \(\zeta(\R)=0\), \(\|\zeta\|_{\rm TV}=O(N)\), and
\begin{equation}\label{eq:density}
 |B_*(z)|\le
 \begin{cases}
 C\sqrt{N/t},&t=|z|-R\in(0,R],\\
 C N^2/|z|^2,&|z|\ge2R .
 \end{cases}
\end{equation}
For the first estimate integrate \(\sqrt u/(t+u)\) up to \(2R\)
in distance from the adjacent endpoint. The second follows from
\(|z-y|\ge |z|/2\). The same bounds hold with \(|h_0|\) in place
of \(h_0\). These bounds and the integrable logarithmic singularity
justify Fubini. Thus the potential
\(V(x)=\int\log|x-z|\dd\zeta(z)\) has the representation
\[
 V(x)=
 \begin{cases}
  \displaystyle\int_{-R}^R b(y)G(x,y)\dd y+
          \int_{-R}^R (e+v)(y)G(x,y)\dd y,& |x|<R,\\[4pt]
  0,& |x|>R .
 \end{cases}
\]
We must control the second integral without losing the gain in the
first. We also need positivity of the new exterior density, since
only a positive measure can be replaced by roots.

\subsection{Positivity and the gain on the selected sites}
Measure \(u\in(0,2R)\) inwards from either tip, reflecting as
needed, and put \(g=e+v\) in this coordinate.
By \eqref{eq:weighted} and the bounded primitive of \(v\),
\[
  \left|\int_t^{2R}g(u)\,\frac{\dd u}{\sqrt u}\right|
     \le C_K\cL(t)^{3/4}\qquad(1\le t\le2R).
\]
The passage from lattice cells to this estimate is proved in
Supplement~\ref{sup:cells}.
\Needspace{10\baselineskip}
\begin{lemma}[Interior and exterior estimates]\label{lem:gain}
There are \(c_1,c_2>0\) independent of \(K,H\) with the
following property. For fixed \(K\ge2\), \(H\ge1\) and all
\(N\ge N_0(a,K,H)\), the exterior density \(m+B_*(z)\) is positive
on both rays and, for \(d=R-|x|\ge1\),
\begin{equation}\label{eq:gain}
 V(x)\ge\sqrt d\,\big[c_1 \cL(d)+c_2 H-C_K(1+\cL(d)^{3/4})\big].
\end{equation}
In particular, for \(H\) sufficiently large in terms of \(K\),
there is a \(c_3>0\) independent of \(K,H\) such that, for all
sufficiently large \(N\) at these fixed values,
\begin{equation}\label{eq:K}
           V(i)\ge c_3\sqrt K\log N\qquad(i\in S).
\end{equation}
\end{lemma}

\begin{proof}
\textit{Exterior positivity.}
At exterior distance \(t>0\), multiply the \(g\)-contribution to
\(B_*\) by \(\pi\sqrt t\). It becomes
\[
 \int_0^{2R}\frac{g(u)}{\sqrt u}\,
          \frac{u}{u+t}\sqrt{\frac{2R-u}{2R+t}}\dd u .
\]
Write \(\phi_t(u)\) for the multiplier of \(g(u)/\sqrt u\).
Both factors are monotone with values in \([0,1]\), so its
variation is at most two. Put \(U(s)=\int_s^{2R}g(u)\dd u/\sqrt u\).
Integration by parts on \([1,2R]\) gives
\(\phi_t(1)U(1)+\int_1^{2R} U\dd\phi_t\), of modulus at most
\(3\sup_{1\le s\le 2R}|U(s)|\). Apply \eqref{eq:gtail} here and
use boundedness of \(g\) below one.
The absolute scaled error is at most
\(C_K(1+\log N)^{3/4}\), uniformly in \(t\).
For \(0<t\le\sqrt N\), every dyadic ring with
\(N^{2/3}\le r\le N^{3/4}\) has \(u\asymp r\) for fixed \(K\)
and large \(N\). Since \(u\ge t\) and \(u\le R\), both factors of the
multiplier are bounded below by \(1/2\) for large \(N\).
The scaled kernel there is at least \(c/\sqrt r\). Lemma~\ref{lem:cut}(a) supplies a fixed positive
gain per ring from \(b\). Their number is bounded below by a positive
multiple of \(\log N\). The gains dominate the error.
For \(t>\sqrt N\) the unscaled error is
\(O_K(N^{-1/4}(1+\log N)^{3/4})=o(1)\), whereas
\(m\to2\alpha_*>0\) and \(b\ge0\). Thus \(m+B_*>0\)
on both rays, including arbitrarily close to either tip.

\stephead{The error inside the interval}
For \(d=R-|x|\ge1\) let \(G_d(u)=G(R-d,R-u)\), using the nearer
tip. We use the estimate
\begin{equation}\label{eq:local}
 \left|\int_0^{2R}g(u)G_d(u)\dd u\right|
                        \le C_K\sqrt d\, \cL(d)^{3/4}.
\end{equation}
The two ranges require different estimates. Near \(d\) we
anchor the primitive at the singularity. Beyond \(2d\) we use
the weighted tail in \eqref{eq:gtail}.

For the near part, \eqref{eq:interval} controls the primitive
on each side of \(d\), so its product with the logarithmic
singularity tends to zero. For the far part,
\(\sqrt{u/d}\,G_d(u)\) is bounded and decreasing for \(u>2d\).
The integrations by parts proving \eqref{eq:local} are in
Supplement~\ref{sup:local}. The estimate uses cancellation
\emph{before} summing the contributions from the rings.

\stephead{The contribution of the drift \(b\)}
Let \(c\) be a common lower coefficient for the two mass bounds in
Lemma~\ref{lem:cut}(a). For a dyadic \(r\) with
\[
 r_0=4\max(d,\sqrt N)\le r\le N/8
\]
the cells of the ring satisfy \(r\le u\le9r/4<R\) once
\(N\ge(K+1)^2\), since \(r\ge4K+4\). The argument
of \(\operatorname{arsinh}\) in \eqref{eq:bal} is at least
\(\sqrt{d/u}\), since \(2R-u,2R-d\ge R\) and \(u-d\le u\).
Using \(\operatorname{arsinh}(v)\ge v/2\) on \([0,1]\) gives
\(G_d(u)\ge\frac14\sqrt{d/r}\). This yields at least \(c/4\)
per ring after division by \(\sqrt d\).

For \(1\le d\le N\), the number of powers of two in this range is at least
\[
 \log_2(N/(8r_0))-1
 =\min\{\log_2(N/d),\tfrac12\log_2 N\}-6
 \ \ge\ \frac{\log(N/d)}{2\log 2}-6 .
\]
The lower bound with \(\log^+(N/d)\) holds also for \(d>N\) by
nonnegativity. In particular the coefficient of \(\cL(d)\) is uniform
in the guard width.

The central cells are disjoint from the rings and satisfy \(|y|\le R/2\).
There \(R^2-x^2\ge Rd\), \(R^2-y^2\ge3R^2/4\) and \(|x-y|\le2R\).
As \(R\le3N\), the argument in \eqref{eq:bal} is at least
\(\tfrac14\sqrt{d/N}\), whence \(G(x,y)\ge\tfrac18\sqrt{d/N}\).
The central contribution is at least \(cH\sqrt d/8\). Combine this
with \eqref{eq:local} and absorb the additive loss in the ring count,
including the constant in \(\cL\), into \(C_K\). This proves \eqref{eq:gain} with
\(c_1=c/(8\log 2)\) and \(c_2=c/8\) independently of \(K,H\).

\stephead{The least gain on the selected sites}
For fixed \(K\), choose \(H\ge1\) with
\[
 c_2 H\ge1+C_K+\frac{27C_K^4}{32c_1^3}.
\]
Indeed the last term is the maximum of \(C_K v^{3/4}-c_1 v/2\)
over \(v\ge0\). The bracket in \eqref{eq:gain} is now at least
\(c_1\cL(d)/2+1\) uniformly.
At a selected site we have \(d\ge K+1/2\). If \(d\le\sqrt N\), then
\(\cL(d)\ge(\log N)/2\). Otherwise \(\sqrt d>N^{1/4}\).
In the latter case \(N^{1/4}\ge c_3\sqrt K\log N\) for sufficiently
large \(N\) at fixed \(K\). Both estimates give \eqref{eq:K} with
\(c_3=c_1/4\).
\end{proof}

\section{The separating function on the line}\label{sec:raysproduct}
Take \(K\) so large that \(c_3\sqrt K>75\), then choose \(H\)
by Lemma~\ref{lem:gain}. For each \(n\) take \(\cG_n\) to consist
of all nonempty patterns admitting the decomposition of
Lemma~\ref{lem:cut}. That lemma gives \eqref{eq:linecut} with
\(p_*=\e^{-4H^2}/12\). For every such pattern,
\[
          V(i)\ge75\log N\quad(i\in S),\qquad
          V(j)=0\quad(|j|>R).
\]
The remaining task is to turn the gain into an actual test.
We will spend only \(8\log N+O(1)\) on the comparison at bounded
multiples of the window size. The distinction between that loss
and the cost in Fourier radius is crucial.

\subsection{Pairing the exterior roots}
Take \(\sigma=m\dd t+\zeta\) from \eqref{eq:nu} on the whole line.
Its density inside \((-R,R)\) is \(r_{\rm in}\). On each exterior
ray it is strictly positive and has infinite mass, since \(m>0\)
and \(\zeta\) has finite total variation. Let \(u_l,-v_l\) be
the points at mass \(l\) from the respective tips, starting at
\(u_0=v_0=R\). Integration gives
\[
    |mu_l-l|,\ |mv_l-l|\le mR+\|\zeta\|_{\rm TV}.
\]
In particular \(u_l-v_l=O_N(1)\). Bounds with a subscript \(N\)
may depend on the fixed pattern.

Keep the inner roots of Section~\ref{sec:mask}. Put a double
root at each median \(p_k=u_{2k+1}\), \(-q_k=-v_{2k+1}\).
Writing \(s\) for the inner roots with multiplicity, set
\[
 P_0(z)=\prod_s(z-s)
   \prod_{k\ge0}\left[\left(1-\frac z{p_k}\right)
                     \left(1+\frac z{q_k}\right)\right]^2.
\]
The correction to one in the brackets is
\(z(p_k-q_k-z)/(p_kq_k)\), summable uniformly on compact sets.
Thus \(P_0\) is entire, real on the real line and has precisely
the prescribed zeros. It is nonnegative at the integers and
positive on \(S\) by the even gap and end counts. This includes
a singleton \(S\) and allows an inner root at zero.

Let \(I_l=[-v_{2l},u_{2l}]\) and write \(\lambda_l\) for the
root measure through the first \(l\) pairs of medians, including
the inner roots. On \(I_l\) the cumulative discrepancy from
\(\sigma\) is at most one in absolute value. It resets at the
end of each inner cell and each exterior piece of mass two.
Integrating by parts, for continuous \(f\) of bounded variation,
\begin{equation}\label{eq:raydisc}
 \left|\int f\dd\lambda_l-\int_{I_l} f\dd\sigma\right|
          \le \operatorname{Var}_{I_l}f.
\end{equation}

\subsection{Comparing two observations}
For \(x,y\in\R\) and \(\delta>0\) put
\[
 c_x(t)=\max(\delta,|x-t|),\qquad
 D_{x,y}(t)=\log\frac{c_x(t)}{c_y(t)},\qquad
 L=\log(1+|x-y|/\delta).
\]
The triangle inequality gives \(|D_{x,y}|\le L\). If \(y\le x\),
the ratio increases up to \(y-\delta\), decreases up to
\(x+\delta\), then increases to one. Its logarithm has variation
at most \(4L\). Interchanging \(x,y\) covers the other order.
Reflection about \((x+y)/2\) changes its sign. Consequently
\begin{equation}\label{eq:raycancel}
                     \int_{I_l} D_{x,y}(t)\dd t\longrightarrow0 .
\end{equation}
Indeed the integral up to \(x+y+v_{2l}\) starting at \(-v_{2l}\)
is zero. The remaining strip has bounded length for fixed
\(N,x,y\), and \(D_{x,y}\) tends to zero there.

Fix \(i\in S\), let \(j\) be any integer and take
\(\delta=1/(2N)\). Every root has distance at least one from
\(i\). For the finite product, clipping at \(j\) can only
increase the modulus. Its ratio to the value at \(i\) is therefore
bounded by \(\exp(\int D_{j,i}\dd\lambda_l)\), including at a zero.
The normalizing factors in the product cancel. Apply
\eqref{eq:raydisc} and \eqref{eq:raycancel}, then use bounded
convergence against \(\zeta\). This gives
\[
 |P_0(j)|\le P_0(i)\exp\left(\int D_{j,i}\dd\zeta+4L\right).
\]

Within \(1/4\) of an integer, \(|\dd\zeta/\dd t|\le16N\) for
large \(N\), uniformly in \(K,H\). Indeed the tips are
half-integers, \(R\le4N\), and the exterior formula gives
\(|B_*(t)|\le2R/\sqrt{t^2-R^2}\) by integrating
\(\sqrt{R^2-y^2}/|t-y|\) over \((-R,R)\), whose integral is
at most \(\pi R\) by comparison with the nearest tip.
The inner bound is two. Since
\(\int_{-\delta}^{\delta}\log(\delta/|t|)\dd t=2\delta\),
each clipping costs at most 16. We obtain
\begin{equation}\label{eq:rayprice}
 |P_0(j)|\le P_0(i)\exp\{V(j)-V(i)+32\}
                   (1+2N|j-i|)^4.
\end{equation}
For \(|j|>R\), \(V(j)=0\). Using \(|i|\le2N\), the last
factor is at most \(5^4N^8(1+|j|/N)^4\). The remaining integers
outside \(W_n\) are guard zeros.

\subsection{Growth away from the real axis}
Take \(x=\Re z\), \(w=|\Im z|\) and now set \(\delta=1\).
To compare with \(P_0(i)\), add to \(D_{x,i}\) the nonnegative
function
\[
 U(t)=\tfrac12\log(1+w^2/c_x(t)^2)
     =\int_0^w\frac{s}{c_x(t)^2+s^2}\dd s .
\]
Indeed \(|z-t|\le c_x(t)\exp U(t)\).
The maximum of \(U\) is at most \(\log(1+w)\), and its variation
is at most twice this bound. Replacing \(c_x(t)\) by \(|x-t|\)
under the integral and integrating first in \(t\) bounds
\(\int U\dd t\) by \(\pi w\). Write \(J=L+\log(1+w)\).
By \eqref{eq:raydisc} the rounding cost is at most \(4J\),
and the integral against \(\zeta\) costs at most
\(\|\zeta\|_{\rm TV}J\). With \eqref{eq:raycancel} this gives
\begin{equation}\label{eq:growthline}
 |P_0(z)|\le P_0(i)\exp\{\pi m w+(4+\|\zeta\|_{\rm TV})J\}
       \le A_N(1+|z|)^{B_N}\e^{\pi m w}.
\end{equation}
Only the coefficient of \(w\) in the exponential will determine
the Fourier support.

\subsection{Localization and strict Fourier support}
Let \(\chi\) be the square of the inverse Fourier transform of a
smooth even nonnegative probability density supported in
\([-1/2,1/2]\). Set \(F_S(z)=P_0(z)\chi(z/(200N))\).
The transform of \(\chi\) is smooth and supported in \([-1,1]\).
Also \(\chi(t)\ge1/2\) for \(|t|\le1/100\), by
\(|\chi(t)-1|\le2\pi|t|\). At integer sites, order ten decay of
\(\chi\) and \eqref{eq:rayprice} give
\[
    \frac{F_S(j)}{F_S(i)}
       \le C N^{-67}(1+|j|/N)^{-6}\qquad(j\notin W_n).
\]

This proves \eqref{eq:ntail} for sufficiently large \(N\),
uniformly over the chosen patterns. The estimate uses the
\(N^8\) loss in \eqref{eq:rayprice} against the gain \(N^{75}\).
The cutoff preserves the integer signs and the zeros on
\(W_n\setminus S\).

For every integer \(k\ge0\), multiplying the cutoff by \(z^k\)
corresponds on the real axis to differentiating its Fourier
transform, up to constants. Its support stays in
\([-1/(200N),1/(200N)]\). Fourier inversion extends the result
to the complex plane by the identity theorem. Together with
\eqref{eq:growthline} this yields, for every \(k\),
\[
 (1+|z|)^k|F_S(z)|\le C_{k,N}\exp(2\pi b_N|\Im z|),
 \qquad b_N=m/2+1/(200N).
\]
Cauchy's estimates on unit circles give rapid decay of all real
derivatives. For \(|\xi|>b_N\), shift the Fourier integral by
\(-\ii\,\sgn(\xi)Y\). With fixed \(Y\), the vertical sides of
the rectangle vanish in the limit by the bound with \(k=2\).
The integral along the shifted line is bounded in modulus by
\(C'_N\exp(-2\pi Y(|\xi|-b_N))\). Letting \(Y\) tend to infinity
proves the asserted support, since \(b_N\le m/2+1/(4N)<\alpha_*\).

This finishes Proposition~\ref{prop:line}. An alternative
periodic construction is given in Supplement~\ref{sup:periodic}.

\begin{proof}[Proof of Theorem~\ref{th:C}]
The first successful retained window in Section~\ref{sec:common}
now gives \eqref{eq:dominatedmean} with \(\gamma>0\). Hence
\(\gamma P\) is a common part of all competitors.
Lemma~\ref{lem:dom} proves part (i), including equality.
For a stationary process or an independent offset,
Lemma~\ref{lem:align} gives \(d_n(F)=0\) for every test, so the aligned
process on the specified grid has law \(\pa\). In the stationary
case the same lemma proves independence and uniformity. In the
independent case every offset law is allowed by translation of tests.
The mean measure of \(aE\) for Borel \(E\subset[0,1)\) is
\(a\PP(\Theta\in E)\), so Lebesgue intensity forces uniformity.
The converse follows by integration.
\end{proof}

Returning to \(\frac13\Z\), the certified bounds of
Supplement~\ref{sec:certificate} put \(1/3<h(1/3)<5/12\).
At \(B=1\) the transfer of Section~\ref{sec:low} can therefore
produce double points. At \(B=5/4\), any law that matches the tests
on this grid already matches them at equality and hence is \(\pa\).

\section{Stability and the limits of uniqueness}\label{sec:limits}
Two questions remain about the hypotheses. What happens if
the number of matched orders tends to infinity while the parameters
move? What if the offset can depend on the counts?

\subsection{Stability at the threshold}
How much coincidence can persist as the parameters approach the
threshold from below? Even if the laws vary with the parameters and
only finitely many orders are matched at each step, the answer tends
to zero as the number of orders grows. In fact the entire count law
on a fixed finite block stabilizes.

\begin{corollary}[Uniform local stability of the counts]\label{cor:stability}
Let positive spacings and bandwidths satisfy
\((a_s,B_s)\to(a,B)\), where \(a,B>0\), \(a(1+B)\le1\)
and \(aB\ge h(a)\). Let the positive integers \(r_s\) tend to infinity.
For each \(s\) let a law \(Q_s\) of the form \eqref{eq:model} at
spacing \(a_s\) satisfy \eqref{P} at bandwidth \(B_s\) for orders
\(1,\ldots,r_s\). Assume at each step that the grid is specified,
the offset is independent, or the process is stationary.
For every fixed finite \(J\subset\Z\), the distributions of
\((N_{k+j})_{j\in J}\) under \(Q_s\) converge in total variation
to the \(J\)-marginal of \(\pa\), uniformly in \(k\in\Z\).
For any fixed polynomial in these counts, its expectation is finite
for all sufficiently large \(s\), simultaneously for all translates,
and converges uniformly in \(k\) to the corresponding expectation under \(\pa\). In particular,
\[
               \sup_{k\in\Z}\E_{Q_s}(N_k)_2\longrightarrow0 .
\]
\end{corollary}

\begin{proof}
Recenter at an arbitrary sequence of indices \(k_s\). Alignment
retains at least \(\lfloor r_s/2\rfloor\) orders. Estimate
\eqref{eq:mom} bounds every fixed moment of each site uniformly
in its position for all sufficiently large \(s\). This gives
tightness and uniform integrability of each polynomial on a fixed
block. Every test compactly supported in frequency inside the limiting
box is eventually admissible. Its spatial tails are uniformly
summable, so each subsequential limit matches all orders at the
limiting parameters. Theorem~\ref{th:C} identifies it with \(\pa\).
On a countable block space convergence of all atom masses to a
probability law implies total variation convergence. Since \(k_s\)
was arbitrary, the conclusions are uniform. Supplement~\ref{sup:stability}
gives the moment and limit arguments.
\end{proof}

Fix \(0<a<1\). For \(0<B\le(1-a)/a\), let \(m_a(B)\) be the
supremum of \(\E(N_0)_2\) over all mimics on \(a\Z\).
Allowing an independent offset gives the same supremum by
Lemma~\ref{lem:align} and translation of tests. For stationary
processes the supremum is at most \(m_a(B)\). Theorem~\ref{th:B}
and the corollary applied to near maximizers give
\[
  m_a(B)>0\quad(0<B<h(a)/a),\qquad
  \lim_{B\uparrow h(a)/a} m_a(B)=0 .
\]
The stationary supremum is also positive below threshold by
Theorem~\ref{th:B}, and tends to zero by the same upper bound.
At the threshold, any prescribed positive tolerance can be enforced
at every site by matching sufficiently many orders. Otherwise one
could take \(r_s=s\) at fixed parameters and contradict the corollary.
Each order still uses every admissible test. The argument gives
neither a rate nor a finite order forcing exact simplicity.

\subsection{Uniform offset and exact intensity do not imply uniqueness}
\begin{prop}\label{prop:phase}
For every \(a(1+B)\le1\) there are distinct simple common-grid
mimics with uniform offset, Lebesgue first moment measure and
\(\E[N_i\mid\Theta]=a\) at every site. One law is the uniform suspension
of \(\pa\). The other can be chosen with count marginal different from
\(\pa\), with dependent offset and counts, and without invariance
even under translation by \(a\).
\end{prop}

Perturb the uniform suspension using a centered function
of three sites orthogonal to every single-site count.
Couple its translates to a high-frequency function of the
physical offset. The first cancellation preserves
conditional means. In the second, Poisson summation removes the
free variables. At most three anchored sites remain, so their
total frequency cost is at most \(3(1+B)\), independently of the
order of the test. A pulse outside this band is invisible to all
the tests. Supplement~\ref{sup:dependent} constructs the function
and proves that the count marginal actually changes.

The distinction also matters for the half-lattice tests of
Lagarias and Rodgers. Proposition~\ref{prop:K} in
Supplement~\ref{sup:half} shows that those tests at every order
already force stationarity.

\Needspace{10\baselineskip}
\stephead{Uniqueness and simplicity}
The example in Proposition~\ref{prop:phase} changes the count law while keeping
every site simple. Simplicity itself is easier to detect when
the band is wide enough.
For \(aB>1/2\), every common-grid mimic is simple, whatever
the dependence between offset and counts. Choose real
bandlimited Schwartz functions
\(\chi,\psi\) of radii less than \((B-1/(2a))/3\) with
\(\chi(0)=1\), \(\psi\ge0\), \(\psi(0)>0\), and test
\[
       F_t(x,y)=\psi(x-t)\sinc((x-y)/a)\chi(x-y).
\]
The frequency in \(y\) has radius at most \(1/(2a)\) plus the
radius of \(\chi\), and that in \(x\) costs at most the additional
radius of \(\psi\). Only coincident sites contribute on any common
grid. By Theorem~\ref{th:A}, existence of the mimic puts us in the
sampling range, so the binary sampled law gives expectation zero. Thus
\(\E\sum_j\psi(a(j+\Theta)-t)(N_j)_2=0\) for every \(t\).
Integrating in \(t\) and using nonnegativity proves the assertion.

At \(aB=1/2\) this test has no room for its two cutoffs. We do not use this argument to draw any conclusion at that endpoint
for a dependent offset without stationarity. Below Nyquist, in the sampling range
with \(B>0\) and
\[
                        h(a)\le aB<1/2 ,
\]
can a nonstationary mimic with dependent offset have
\(\E[(N_0)_2]>0\)? The case \(B=1\), \(a=a_c(1)\) already poses
this question. It suffices to ask about the origin, since translation
by any integer multiple of \(a\) preserves \eqref{P}. We leave open
both the case \(0<\sum_j\E[(N_j)_2]<\infty\) and the problem with
no restriction on that sum.

\smallskip
\noindent\textit{Formal verification.} Supplement~\ref{sec:formal} relates
the registered Lean proof of the classification to the proofs in this revision.

\section*{Declaration on the use of AI tools}
AI tools assisted with the development and review of proofs and
the computational checks, including the Lean formalization and its
review. An AI system drafted and revised the English text.
\partstart{S}
\setcounter{section}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{S\arabic{section}}
\renewcommand{\thesubsection}{\thesection.\alph{subsection}}
\thispagestyle{empty}
\pdfbookmark[0]{Supplementary proofs}{suppstart}
\begin{center}
{\large\bfseries Existence and Multiplicity Thresholds for\\ Lattice Mimics of the Sine Process\par}
\medskip
{\LARGE\color{ink}\bfseries Supplementary proofs\par}
\medskip
Cheolmin Kim \enspace$\cdot$\enspace Independent Researcher\par
{\small 22 December 2026 \enspace$\cdot$\enspace v1.2.0\par}
\end{center}

\noindent Unprefixed numbers refer to the main paper. The bibliography
is shared. For Theorem~\ref{th:A}, use the alignment argument in
\ref{sup:alignment}. Theorem~\ref{th:B} uses
\ref{sup:rank} and~\ref{sup:transfer} for the construction
and \ref{sup:alignment} for ergodicity. The endpoint argument for
Theorem~\ref{th:C} uses \ref{sup:alignment}, \ref{sup:rank}
and \ref{sup:mark}--\ref{sup:bal}. The last of these estimates
is shared by both product constructions.

\bigskip
\division{Proofs used in the main argument}
\guide{sup:alignment}{Aligning a randomly shifted grid}
\guide{sup:rank}{Two couplings for finite projections}
\guide{sup:transfer}{Controlling a positive transfer}
\guide{sup:mark}{Extracting a single finite pattern}
\guide{sup:fluct}{Fluctuations for a fixed window}
\guide{sup:bal}{Potential estimates on the two rays}

\bigskip
\division{Alternative arguments}
\guide{sub:strict}{A single window with excess bandwidth}
\guide{sup:periodic}{An alternative periodic product}
\guide{sec:five}{The five-site experiment}

\bigskip
\division{Scope, examples and formal proofs}
\guide{sup:stability}{Stability and a dependent offset}
\guide{sup:half}{The half-lattice test class}
\guide{sec:certificate}{Certified bounds for the two examples}
\guide{sec:formal}{Correspondence with the formal proofs}

\bigskip
\noindent\textit{Two ways to read the endpoint proof.}
Start with the reduction in Section~\ref{sec:common}. To check the
existence of useful windows, follow Section~\ref{sec:windows}
with~\ref{sup:fluct}. To check the Fourier budget, follow
Section~\ref{sec:mask} with~\ref{sup:bal}, then take either
Section~\ref{sec:raysproduct} or~\ref{sup:periodic}.
The single-window argument requires a strict gap and the
five-site calculation gives a separate supply estimate.
\clearpage

\section{Aligning a randomly shifted grid}\label{sup:alignment}
\subsection{The covariance bound}
We use the variables of Lemma~\ref{lem:align} on the original
probability space, including the offset.

Expand the covariance \(\E Z_n\overline{Z_m}\) by shared occurrence
labels. For disjoint labels apply \eqref{P} at order \(2r\).
After subtracting the product of means every remaining determinant
permutation crosses between the two groups in both directions.
Since \(|\sinc|\le1\), for groups \(x,y\) of size \(r\) this gives
\[
 |D_{2r}(x,y)-D_r(x)D_r(y)|
          \le (2r)!\max_{i,j}|\sinc(x_i-y_j)|^2 .
\]
When each variable is within \(a|m-n|/4\) of its group center, each
cross entry is \(O_a((1+|m-n|)^{-1})\) for separated centers.
The complementary part is bounded by any prescribed inverse power
by Schwartz decay. With \(s\ge1\) shared labels, the product on the \(2r-s\)
distinct labels has the form, up to permutations,
\[
 F_n(x,y)\overline{F_m(x,z)},\qquad
 x\in\R^s,\quad y,z\in\R^{r-s}.
\]
A shared coordinate can have frequency as high as \(2B\) in
absolute value, so we use the local moment bound instead.
Each such coordinate carries two rapidly decreasing envelopes
separated by \(a|m-n|\). To see the resulting gain,
bound each translated test by a product of \((1+|x_i-na|)^{-k}\)
times a constant. The expected factorial mass of each unit box in
the distinct labels is uniformly bounded by the mixed moment estimate
of Section~\ref{sec:prelim}. For a shared label the sum of the products of the two
envelopes is \(O_{a,k}((1+|m-n|)^{-k})\) for
\(k>1\), by splitting according to which center is farther and summing
the other envelope. The other variables have uniformly summable bounds.
Combining the two cases gives
\[
 |\E Z_n\overline{Z_m}|\le \frac{C_F}{(1+|n-m|)^2}.
\]
The row sums of these bounds are uniformly finite. Thus
\(\E|\sum_n u_n Z_n|^2\le C'_F\sum_n|u_n|^2\) for finitely
supported \(u\), by \(2|u_nu_m|\le |u_n|^2+|u_m|^2\).
Duality gives \eqref{eq:bessel}.

\subsection{When the discrepancy vanishes}\label{sup:phasecases}
The discrepancy after alignment is square summable by
Section~\ref{sec:prelim}. Here are the two cases in which it
vanishes identically.

\stephead{Stationarity}
Apply the covariance argument at order one, available since \(2r\ge2\).
Take \(H=\one_{\{X=0\}}\) in \eqref{eq:bessel} with \(L_1(F)\ne0\). Then \(\E HZ_n=-\PP(X=0)L_1(F)\) is constant
in \(n\). Square summability forces \(\PP(X=0)=0\).
Suppose now that \(X\) is stationary. Any point determines the
offset modulo \(a\).
Since the sample is almost surely nonempty, the representative in
\([0,1)\) and then all its counts are measurable functions of the
sample. One can use the leftmost point in the first nonempty member
of a fixed enumeration of half-open integer unit cells.
Translation by \(a\) preserves that offset and shifts \(N\), hence
\(d_n\) is constant and vanishes. For bounded observables \(f(N)\)
and \(g(\Theta)\), translate by \(au\), \(0\le u<1\). Translation by \(a\) gives
\(\E[f(\tau N)h(\Theta)]=\E[f(N)h(\Theta)]\) for every bounded
\(h\), with \(\tau\) the corresponding index shift. Translation by
\(au\) shifts the indices once on \(\{\Theta+u\ge1\}\) and leaves
them unchanged elsewhere. Absorb the indicator of this event and
the rotated \(g\) into \(h\) to remove the shift. Thus \(\E fg=\E f(N)g((\Theta+u)\bmod1)\).
Integrating over \(u\) gives independence and uniformity.

\stephead{An independent offset}
Here the count law need not be shift invariant. Put \(\sigma=\sum_i\xi_i\) and
\(\phi(s)=\E\e^{2\pi\ii a\Theta s}\). For the averaged test
\(\overline F(x)=\E F(x+a\Theta\one)\), independence gives
\[
 \E Y^{[r]}(\overline F)=\E X^{[r]}(F)=L_r(F)=L_r(\overline F),
 \qquad \widehat{\overline F}(\xi)=\phi(\sigma)\widehat F(\xi).
\]
The last equality of integrals uses common-translation invariance.
Thus the aligned discrepancy annihilates these averaged tests.
The entire function \(\phi\) equals one
at zero. Its zeros \(s_j\) on \([-rB,rB]\) are finite in number,
with multiplicities \(m_j\). Put
\[
 \Pi(z)=\prod_j(z-\e^{-2\pi\ii a s_j})^{m_j}.
\]
The quotient \(\Pi(\e^{-2\pi\ii a s})/\phi(s)\) is smooth on the
relevant real interval after removable extensions, since
\(s\mapsto\e^{-2\pi\ii a s}\) has nonzero derivative everywhere.
Apply the averaged identity to the test whose transform is
\(\widehat F_n\) times this quotient at \(s=\sigma\). This operation
preserves smoothness and compact support inside the open box. Since
\(\widehat F_{n+1}=\e^{-2\pi\ii a\sigma}\widehat F_n\), we obtain
\(\Pi(E)d=0\) with \((Ed)_n=d_{n+1}\). On \(\ell^2\) such a nonzero polynomial has
trivial kernel by Plancherel. This includes singular phase laws.

\section{Two couplings for finite projections}\label{sup:rank}
\subsection{Inclusion at successive ranks}
For the monotonicity in Lemma~\ref{lem:rho} we couple successive
ranks.

For nested projections with ranks \(r,r+1\), couple the two random sets
by inclusion (cf.\ \cite[Theorem 6.2]{Ly}). Here are the details in finite dimension. Their unit exterior vectors are \(w\) and \(w\wedge v\)
for a unit vector \(v\) in the difference. For a family \(\mathcal A\)
of \(r\)-sets let \(\Gamma(\mathcal A)\) be its upper neighbors and
let \(w'\) retain just the coordinates of \(w\) outside \(\mathcal A\).
On sets outside \(\Gamma(\mathcal A)\), the coordinates of \(w'\wedge v\)
and \(w\wedge v\) coincide. The map \(u\mapsto u\wedge v\) is contractive,
as is seen in an orthonormal basis containing \(v\). Thus the two laws
\(P_r,P_{r+1}\) satisfy
\[
 1-P_{r+1}(\Gamma(\mathcal A))\le \|w'\wedge v\|^2
 \le \|w'\|^2=1-P_r(\mathcal A).
\]
Use the two laws as source and sink capacities on the inclusion graph
with unit edge capacities. A cut crossing an inclusion edge costs at
least one. Every other cut with lower family \(\mathcal A\) on the
source side costs at least \(1-P_r(\mathcal A)+P_{r+1}(\Gamma(\mathcal A))\).
Max-flow min-cut gives a unit flow, the required coupling. Iterate it
and bound the gain per insertion by two to prove the second line of Lemma~\ref{lem:rho}.

\subsection{Exposure in order of influence}\label{sup:cover}

\begin{proof}[Proof of Lemma~\ref{lem:thin}]
We use stochastic covering \cite[Proposition 2.2]{PP} and expose
the sites in decreasing order of \(c_j\), as in
\cite[Theorem 2.3 and \S5]{AP}. We prove the covering property
here and keep track of the conditional ranges.

\stephead{Two sites after any exposure}
Write the projection as \(UU^*\), with \(U^*U=I_L\). Cauchy--Binet gives
\[
 p(z)=\E\prod_{j\in T}z_j
 =\binom Lt^{-1}[v^{L-t}]\det\bigl(vI_L+U^*\operatorname{diag}(z)U\bigr).
\]
Indeed, each full sample \(S\) contributes its probability times
\(\prod_{j\in S}(v+z_j)\) to the determinant. If every \(z_j\)
has positive imaginary part, all roots in \(v\) lie strictly below
the real axis, by taking the inner product with a null vector.
Differentiation preserves this property, since the logarithmic
derivative is a sum of reciprocals \(1/(v-\zeta)\) with negative
imaginary part for \(\Im v\ge0\). Evaluating the appropriate
derivative at zero gives \(p(z)\ne0\).

After any conditioning on bits of positive probability, let
\(a+bz+cw+dzw\) be the unnormalized generating polynomial of two
remaining bits. It is a coefficientwise limit of the preceding
polynomials. Substitute \(\ii R\) at the prescribed ones,
\(\ii/R\) at the prescribed zeros, and \(1+\ii/R\) at all other
sites except the pair. Divide by \(\ii R\) for each prescribed one
and let \(R\to\infty\). If \(ad>bc\), setting \(z=\ii\) gives a
simple root \(w=-(a+b\ii)/(c+d\ii)\) in the upper half-plane.
The approximants would have such a root as well. Thus \(ad\le bc\),
which says that the two bits have nonpositive covariance.

\stephead{From two sites to a swap}
We give the fixed-size induction of Feder and Mihail in the form
needed here (cf.\ \cite[proof of Theorem 6.5]{Ly}).
Write \(X_j=\one_{\{j\in T\}}\) in any conditional law. For an
increasing event \(A\) ignoring site \(i\), put
\(D_j=\operatorname{Cov}(\one_A,X_j)\). We claim \(D_i\le0\).
This is immediate if \(X_i\) is constant. If only two bits vary,
one is the complement of the other. Otherwise condition on any
nonconstant \(X_j\), \(j\ne i\). By induction on the number of
nonconstant bits and the total covariance formula,
\[
 D_i\le D_j\bigl(\E[X_i\mid X_j=1]-\E[X_i\mid X_j=0]\bigr).
\]
The factor in parentheses lies in \([-1,0]\) by the two-site
inequality. If \(D_i>0\), then \(D_j\le-D_i\) for each of at least
two other bits, contradicting \(\sum_jD_j=0\).

Thus the remaining set given \(X_i=1\) is stochastically dominated
by the remaining set given \(X_i=0\), whenever both are possible.
Their sizes differ by one. Applying the inequality to the upward
closure of each family on the smaller level gives the cut condition
in Lemma~\ref{lem:rho}. Coupling by inclusion and restoring bit \(i\)
therefore changes just one pair of sites.

\stephead{Conditional ranges}
At the exposure of \(i\) the compensating site is still unexposed,
so its oscillation is at most \(c_i\). The conditional mean of
\(F\) ranges over an interval of length at most \(2c_i\). For the
centered martingale increment the second derivative of the conditional
log moment generating function is a tilted variance, at most \(c_i^2\)
by centering at the interval midpoint. Integrating twice and iterating
gives \(\E\exp(\lambda(F-\E F))\le\exp(\lambda^2 V/2)\).
Use \(\lambda=\pm u/V\) for \eqref{eq:concentration}. For independent
summands replace \(c_i\) by \(d_i/2\). For a local function the
exponential moments with \(t=L\) pass to \(\pa\) by local convergence.
\end{proof}

\section{Controlling a positive transfer}\label{sup:transfer}
\subsection{Root counts on an arc}

The two constructions in Proposition~\ref{prop:scalar} also give
local counts. These control the sizes of the products when the
cycle grows. In the following lemma an arc is a consecutive list
of sites in the positive direction, of length at most one turn.
An arc of length \(M\) has a specified first site.

\begin{lemma}[Local counts for both root lists]\label{lem:arcs}
Let \(m_j\) be the multiplicities in the first list. In the second
list place each root half a step before the right endpoint of its
odd gap, and call the resulting set \(Z\). For an arc \(I\), let
\(A_I\) count the odd gaps internal to the ordered list \(T\cap I\),
without closing it. Then
\begin{equation}\label{eq:prefixroot}
 \left|\sum_{j\in I}(1-m_j)-A_I\right|\le1,\qquad
          0\le |Z\cap(I-\tfrac12)|-A_I\le1 .
\end{equation}
\end{lemma}
\begin{proof}
Each target contributes \(1\) to the first sum, and each doubled
site contributes \(-1\). If \(I\) contains \(u\ge1\) targets, its
\(u-1-A_I\) internal even gaps each account for one doubled site.
At most two more doubled sites lie in \(I\), one at either end.
Thus the sum is \(A_I+1\) minus an integer between zero and two.
If there are no targets, \(I\) is contained in a single gap and has
at most one doubled site.

For the second list, mark the right endpoint of every odd gap.
All internal odd gaps contribute their marks. Only the first
target of \(I\) can carry an additional mark, including when
the omitted gap is the closing gap of a full turn.
\end{proof}

\subsection{Good targets}\label{sup:good}

\begin{proof}[Proof of Lemma~\ref{lem:goodcenter}]
For a half-integer prefix \(J\), order the sites of \(I=J+1/2\)
in the positive direction even if the prefix was read to the left. Write
\(Z_J=|Z\cap J|\). By translation invariance,
\(\E Z_J=\ell\E\nu/M\). Since \(Z_J-A_I\) takes values in
\([0,1]\), Lemma~\ref{lem:arcs} gives
\[
       |(Z_J-\E Z_J)-(A_I-\E A_I)|\le1 .
\]
This step removes any dependence on the location of the preceding
target outside \(I\). The internal count \(A_I\) has bit oscillations
at most two on \(I\) and zero elsewhere. For \(A_0\ge2\), a failure
on \(J\) requires a deviation of \(A_I\) exceeding
\(A_0(1+\ell)^{3/4}/2\). Lemma~\ref{lem:thin} bounds the probability
by \(2\exp(-A_0^2\sqrt\ell/32)\) for \(\ell\ge1\). For the integer
prefixes the count has oscillations at most one and the same
bound suffices. A union bound at a fixed center gives
\[
 \PP(\nu>\beta M)+
 8\sum_{\ell\ge1}\exp\bigl(-A_0^2\sqrt\ell/32\bigr).
\]
The cyclic count \(\nu\) also has oscillations at most two.
Set \(b=(\beta-\rho_p(a))/2>0\). For large \(L\) the convergence
\(\E\nu/M\to\rho_p(a)\) gives \(\beta M-\E\nu\ge bM\). The subsample
bound of Lemma~\ref{lem:thin} gives
\(\PP(\nu>\beta M)\le2\exp(-b^2M/8)\).
Choose \(A_0\) to make the series small, then take \(L\) large.
Summing over all centers, without conditioning on occupation, proves
the claim.
\end{proof}

\subsection{The two product estimates}\label{sup:distort}
We prove \eqref{eq:distort} for a good target \(y\), with the notation
of Section~\ref{sec:low}.

Put
\[
 \lambda_M(u)=\log\left(2\sin\frac{\pi\max(d(u,0),1/2)}M\right),
 \qquad \mathcal W(u)=\lambda_M(j-u)-\lambda_M(y-u).
\]
Since \(j-y\) is an integer, translation by \(j-y\) permutes each
full mesh separately. Consequently the sum of \(\mathcal W\) on either
mesh is zero.
Subtract \(\E\nu/M\) or \(t/M\) from the indicators on the
respective full meshes. Then omit the target \(y\) by subtracting
its original contribution, at a cost of one in the discrepancy.
Split at the antipode. On a subarc in either direction out
to distance \(J\ge1\), each partial sum \(D_h\) of centered indicators
is a difference of prefixes up to the omitted site, of modulus at most
\(2A_0(1+2J)^{3/4}+1\). With \(W_h\) the successive weights
\(\mathcal W\), the contribution of \(l\) sites is
\[
 D_l W_l+\sum_{h<l}D_h(W_h-W_{h+1})
  =O\big((1+J)^{3/4}(\sup|\mathcal W|+\operatorname{TV}\mathcal W)\big).
\]
For \(r=0\) the difference vanishes. When \(d(u,y)\le2r\), both
truncated distances are between \(1/2\) and \(3r\). Subtract
\(\log(2\pi/M)\) from each logarithm. The inequalities
\(2x/M\le\sin(\pi x/M)\le\pi x/M\) on \(0\le x\le M/2\)
and monotonicity on boundedly many pieces give supremum and
variation \(O(\log(2+r))\). On dyadic shells
\(J<d(u,y)\le2J\), \(J\ge2r\), the shortest segment of arguments
stays at least \(J/2\) from \(M\Z\). The log-sine derivatives are
\(O(1/J)\) and \(O(1/J^2)\), giving supremum and variation
\(O(r/J)\) for the difference. The shell costs \(O(rJ^{-1/4})\)
sum to \(O(r^{3/4})\). On the half-integer mesh the cutoff at \(1/2\) changes
no distance to an integer. The root sum therefore gives exactly
\(\log|\Sigma_Z(j)/\Sigma_Z(y)|\). On the integer mesh omit \(y\) and use
\(j\notin T\), so all remaining distances are at least one.
For the target sum we have
\[
 \frac{w_j}{\Lambda_y}
 =\frac{4\sin^2(\pi r/M)}{(2\pi/L)^2}
   \exp\left(2\sum_{u\in T\setminus\{y\}}\mathcal W(u)\right).
\]
The first factor is at least \((2b_Lr/\pi)^2\) for \(j\notin T\).
Here \(r\ge1\) and \(b_L\ge a/2\) for large \(L\).
This proves \eqref{eq:distort}.

\subsection{A hit that disappears in the limit}

\begin{observation}[Why a finite circle is different]
At \(a=1/3\), \(B=5/4\), even arbitrarily large circles admit a
positive chance of a double point. Indeed take \(L\) even, \(M=3L\)
and just one source. The event that all \(L-1\) targets lie at even
sites has positive probability, since every \(L\)-set has positive
Vandermonde weight. On that event add a small positive multiple of
\((-1)^j\) to the weights \(w_j\), leaving the weights unchanged
otherwise. All odd sites have positive weight, and the added mode
\(M/2\) exceeds \(D=H_L\). Lemma~\ref{lem:quad} applies and the source
can hit a target. But there is at most one hit, so the expected number
of ordered coincidences per unit length is at most \(2/L\).
\end{observation}

\section{Extracting a single finite pattern}\label{sup:mark}
\subsection{Integrability of the generating function}

\begin{proof}[Proof of Lemma~\ref{lem:mark}]
\stephead{An integrable bound shared by both laws}
The conditional generating product over input labels is
\(\prod_x(1-\chi_n(x)+zF(x))\). For \(|z|\le R\), the expansion
about factors one has expected absolute majorant
\[
 \sum_{\ell\ge0}\frac{\E X_{\rm ind}^{[\ell]}((\chi_n+RF)^{\otimes \ell})}{\ell!}
 \le\exp\left(a\sum_{j\in\Z}(\chi_n(j)+RF(j))\right).
\]
Each summand agrees with its reference value by factorial matching
on the full lattice. For distinct sites Hadamard's inequality bounds
each inclusion determinant by \(a^\ell\), and repeated sites contribute
zero under \(P\). The term for \(\ell=0\) is one. The division by \(\ell!\)
passes from ordered distinct labels to unordered subsets. This bound
uses no assumed growth rate for the moments of \(Q\).

\stephead{Recovering the coefficients}

On the marked side an absolute majorant on this disk is
\(\prod_x(1+R U(x)\one_{\{x\ {\rm retained}\}})\).
By monotone convergence its conditional expectation is
\(\prod_x(1+RF(x))\), which is integrable by the preceding expansion.
On labels in \([-m,m]\) the conditional identity reads
\[
 \E\left[\prod_{y\in Y_n\cap[-m,m]}zU(y)\,\middle|\,X_{\rm ind}\right]
       =\prod_{x:\,|x|\le m}(1-\chi_n(x)+zF(x)).
\]
The two majorants allow \(m\to\infty\) in expectation by dominated
convergence, even when \(U\) is unbounded. The factorial identities are applied to the full Schwartz
envelopes, never to spatially truncated tests. Expanding with
\(-\chi_n+zF\) gives equal entire expectations for \(P,Q\).
The marked series also converges absolutely on each disk by the
same majorant. Its coefficients of \(z^k\) give the assertion.
\end{proof}

\subsection{The sharp cost of moving an occurrence}\label{sup:res}

A function vanishing on \(W_n\setminus S\) rules out points on the
wrong sites inside the window. It cannot by itself detect a repeated
point of \(S\) that replaces a missing point. The next lemma detects such a change and also allows excess
points outside the window.

\begin{lemma}[Sharp residue bound]\label{lem:res}
Let \(D\) be a nonempty finite subset of \(\Z\), and let \(E\)
be a multiset of \(|D|\) integers with support disjoint from \(D\).
Define the residues \(R_j\) by
\[
 \frac{\prod_{e\in E}(z-e)}{\prod_{j\in D}(z-j)}
       =1+\sum_{j\in D}\frac{R_j}{z-j}.
\]
Then \(\sum_{j\in D}R_j^2\ge 1/2\). Equality holds if and only if
\[
                D=\{e-1,e+1\},\qquad E=\{e,e\}
                \quad\text{for some }e\in\Z .
\]
\end{lemma}
\begin{proof}
At any \(e\in E\) we have \(\sum_j R_j/(e-j)=-1\).
Cauchy--Schwarz already gives \(3/\pi^2\) as a lower bound,
enough for uniqueness. The following refinement identifies the
least costly change of pattern.

If two zeros \(e<f\) have separation \(h=f-e\ge2\), add their
equations before applying Cauchy--Schwarz. Then
\[
 4\le\sum_{j\in D}R_j^2
 \sum_{k\in\Z\setminus\{e,f\}}
 \left(\frac1{e-k}+\frac1{f-k}\right)^2
 =\left(\frac{2\pi^2}3+\frac2{h^2}\right)\sum_{j\in D}R_j^2 .
\]
Each square sums to \(\pi^2/3-h^{-2}\). The mixed product sums to
\(2h^{-2}\) by partial fractions, since the symmetric principal
value of each simple fraction is zero with only its own pole
omitted. The coefficient is strictly less than eight.

Otherwise center the coordinates at \(o=(\min E+\max E)/2\).
Set \(x_j=j-o\), \(y_e=e-o\), \(S=\sum x_j^2\), \(U=\sum y_e^2\)
and \(r=|D|\), counting all repetitions of zeros. Comparing
coefficients of \((z-o)^{-2}\) in the quotient gives
\[
 2\sum_j x_jR_j=S-U+\left(\sum_j x_j-\sum_e y_e\right)^2,
 \qquad
 \sum_j R_j^2\ge\frac{(S-U)^2}{4S}.
\]
Indeed, writing \(w=z-o\), the logarithm of the quotient at
infinity is \((\sum x_j-\sum y_e)/w+(S-U)/(2w^2)+O(w^{-3})\).
Exponentiating gives the identity. In both remaining cases
\(S>U\), so the bound
increases with \(S\). For two adjacent zero sites \(r\ge2\),
\(U=r/4\) and \(S\ge9r/4\), giving \(4r/9\ge8/9>1/2\). For one site \(e\), \(U=0\)
and \(S\ge r\). A lone residue is a nonzero integer. For \(r\ge2\)
equality requires \(S=r=2\), forcing the poles \(e\pm1\).
The residues are then \(-1/2,1/2\), as claimed.
\end{proof}

\subsection{Summing the exterior errors}\label{sup:err}

\begin{proof}[Proof of Lemma~\ref{lem:err}]
Take the finite sum over \(S\) inside the expectation. Condition
under \(P\) on the input and all interior marks, fixing
\(I=Y_\ell\cap W_n\). Write \(E=Y_\ell\setminus W_n\). Both are sets,
since only the reference occurs here. A nonzero term requires
\(I\subseteq S\) by the zeros of \(F_S\), and
\(r=|E|=|S\setminus I|\) by the size indicator. If \(r=0\)
then \(Y_\ell=S\) and all residues vanish.
Using \(\chi_\ell\le1\) on the missing sites gives
\[
 B_S\le\prod_{e\in E}
 \frac{N^{-40}(1+|e|/\mathcal T)^{-6}}{\chi_\ell(e)},\qquad
 \sum \mathsf v_j\le(2n+1)\prod_{e\in E}(1+|e|+2N)^2 .
\]
In the second bound use the residue formula and denominator distances
at least one. The conditional probability of this exterior set is
at most \(\prod_{e\in E}\chi_\ell(e)\), canceling the reciprocals
before summation. Write \(m=2n+1\) and
\[
 q_N=N^{-40}\sum_{e\in\Z}(1+|e|/\mathcal T)^{-6}(1+|e|+2N)^2
      =O(N^{-40}\mathcal T^3)=O(N^{-19}).
\]
For fixed \(I,E\) with \(|E|=r\ge1\) there are at most
\(\binom{m-|I|}{r}\le\binom mr\) possible \(S\). The sum of the
products of exterior weights over sets of size \(r\) is at most
\(q_N^r/r!\), by expanding the power over ordered tuples. Thus
\[
 \sum_{S\in\mathcal A}\epsilon_{n,\ell}(S)
 \le 2m\sum_{r=1}^m\binom mr\frac{q_N^r}{r!}
 \le 2m((1+q_N)^m-1)=O(N^{-17}).
\]
The conditional bound is uniform in the input and in \(I\).
In particular there is no dependence on a lower bound for
\(\chi_\ell\). Summing over the \(N+1\) cuts costs \(O(N^{-16})\)
in total.
\end{proof}

The powers are chosen for convenience. With a right side
\(N^{-A}(1+|j|/\mathcal T)^{-6}\) and \(\mathcal T\ge N\), the
total error tends to zero whenever \(N^{3-A}\mathcal T^3=o(1)\).

\section{Fluctuations for a fixed window}\label{sup:fluct}
Fix a cut and use the tilted law of Section~\ref{sec:windows}.
Parts (a)--(c) refer to Lemma~\ref{lem:cut}.

\subsection{One estimate for both types of fluctuation}

The weights in parts (b) and (c) have a common feature. At every
positive height their superlevel sets are intervals. The following
bound also allows several components. For deterministic \(w\ge0\)
on \(W_n\), extend \(w\) by zero on \(\Z\) and write
\[
             V_+(w)=\sum_{j\in\Z}(w_j-w_{j-1})_+ .
\]
If the superlevel sets are intervals, \(V_+(w)=\|w\|_\infty\).

\Needspace{8\baselineskip}
\begin{lemma}[Weighted fluctuations at a fixed cut]\label{lem:fluct}
Under the joint law \(\PP\) of this coupling, for every such \(w\)
and \(u\ge0\),
\[
 \PP\left(\left|\sum_{j\in W_n} w_j e_j\right|>
 V_+(w)+|\rho_M-\rho|\,\|w\|_1+u\|w\|_2\right)
 \le 4\e^{-u^2/32}.
\]
The bound is uniform in \(H\) and in the conditional flip probabilities.
\end{lemma}
\begin{proof}
For \(v\ge0\) let \(\mathcal I_v\) be the interval components
of \(\{j:w_j>v\}\). A component starts at \(j\) precisely when
\(w_{j-1}\le v<w_j\), so
\(\int_0^\infty|\mathcal I_v|\dd v=V_+(w)\).
For the original occupied set \(S_{\rm orig}\) define
\[
       T_w=\int_0^\infty\sum_{I\in\mathcal I_v} A(S_{\rm orig}\cap I)\dd v ,
\]
counting only internal gaps without closing any interval.
Let \(U_w=\sum_j w_j A_j^{\rm orig}\) count weighted starts in
the window and let \(C_w\) use the cyclic successors instead.
At height \(v\) the three counts on each component agree except
possibly at its last occupied site, even for a singleton. Integrating over levels gives
\[
       0\le U_w-T_w\le V_+(w),\qquad
       0\le C_w-T_w\le V_+(w).
\]
Since \(\E C_w=\rho_M\|w\|_1\), the difference between
\(U_w-\rho_M\|w\|_1\) and \(T_w-\E T_w\) is bounded in absolute
value by \(V_+(w)\). Both remainders lie in the same interval.

Changing bit \(j\) affects at most one component at each level
\(v<w_j\), and there it changes the internal count by at most two.
Thus the bit oscillation of \(T_w\) is at most \(2w_j\).
For \(w\ne0\), \eqref{eq:concentration} at deviation
\(u\|w\|_2/2\) gives a failure probability at most
\(2\e^{-u^2/32}\).

The other random term is
\(\sum_{i\in\cF}(w_{i-3}+w_{i+2})(Y_i-r_i)\).
Conditional on \(\cS_0\) the summands are independent. Their
squared range lengths sum to at most \(2\|w\|_2^2\), since the
affected pairs are disjoint. At the same deviation the
bounded-variable estimate of Lemma~\ref{lem:thin}
gives at most \(2\e^{-u^2/4}\), also after averaging.
The triangle inequality and a union bound prove the claim.
No independence between the two errors is needed.
The cases \(u=0\) and \(w=0\) are immediate.
\end{proof}

Apply Lemma~\ref{lem:fluct} to an interval indicator of length
\(\ell\), and then to \(w_{j(k)}=k^{-1/2}\) for \(t\le k\le 2n\),
zero elsewhere, with \(1\le t\le2n\) integral. In both cases
\(V_+(w)\le1\) and \(\|w\|_1\le5N\). The squared norms are
\(\ell\) and \(\sum_{k=t}^{2n}1/k\le1+\log(2n/t)\le 3\cL(t)\).
Since \(N|\rho_M-\rho|\le1\), we obtain
\[
 \left|\sum_{j\in I}e_j\right|\le6+u\sqrt\ell,\qquad
 \left|\sum_{k=t}^{2n}\frac{e_{j(k)}}{\sqrt k}\right|
       \le 6+u\sqrt{3\cL(t)}
\]
each outside an event of probability at most \(4\e^{-u^2/32}\).

\subsection{Simultaneous bounds at one cut}\label{sup:uniform}

Work at one fixed cut. To sum over dyadic \(1\le t\le16N\),
use the following bound for decreasing \(F\ge0\):
\[
 \sum_t F(\cL(t))\le 6F(1)+\frac1{\log 2}\int_1^\infty F(v)\dd v .
\]
At most five scales have \(t\ge N\). Below \(N\) the arguments
are spaced by \(\log 2\), so set aside the first and integrate.

For \eqref{eq:interval}, at each such \(t\) test aligned dyadic intervals of length
\(\ell\le4t\) in the required range. There are at most \(2(1+t/\ell)\)
at each end. Taking \(u=16\sqrt{1+\log(1+t/\ell)+\log(2+\cL(t))}\)
gives a failure bound for both ends together at this pair of scales of
\[
       16\e^{-8}(1+t/\ell)^{-7}(2+\cL(t))^{-8}.
\]
In the sum over lengths, allow two terms for \(\ell>t\)
and use \(\sum_{j\ge0}2^{-7j}<2\) for \(\ell=t/2^j\).
The last factor sums over \(t\) to at most
\(6/3^8+1/(7\cdot3^7\log 2)<1\).
Thus the total is at most \(64\e^{-8}<1/8\).
Split an interval into maximal aligned dyadic subintervals.
There are at most two of each length, since each parent crosses
an endpoint and two siblings would merge. Summing their bounds costs a constant
since \(\sum_{j\ge0}2^{-j/2}\sqrt{1+j}<\infty\). Rounding \(t\)
up to a power of two and replacing \(\log(1+t/\ell)\) by
\(\log^+(2t/\ell)\) also cost only a constant in \eqref{eq:interval}.

For \eqref{eq:weighted} use \(u=16\cL(t)^{1/4}\) at dyadic
\(t\le2n\). The same integral bound with \(F(v)=\e^{-8\sqrt v}\)
gives a total for both ends of at most
\(8(6+9/(32\log 2))\e^{-8}<1/8\). For intermediate
\(t\), put \(s=2^{\lfloor\log_2 t\rfloor}\). Subtract the terms
with \(s\le k\le\lceil t\rceil-1\) from the tail starting at \(s\). Every prefix of
these terms before weighting has sum bounded by
\(C'\sqrt s\sqrt{1+\log(2+\cL(s))}\) by \eqref{eq:interval},
using \(\ell\log(s/\ell)\le s/\e\). Partial summation against
\(k^{-1/2}\) costs a factor \(O(s^{-1/2})\).
Now use \(\cL(s)\le\cL(t)+\log 2\) and
\(\sqrt{1+\log(2+v)}\le C v^{3/4}\) for \(v\ge1\) to get
\eqref{eq:weighted}.
For fixed \(H\) the
failure bound for (a) is below \(1/4\) for all sufficiently large
\(N\). Hence all three properties hold with probability at least
\(1/2\) under the tilt for this cut. Existence of a decomposition depends
only on the tilted pattern. No simultaneous success across cuts is required.

\subsection{Summing the mixed moments}\label{sup:mixed}
Given the exposed information the second derivative bound for the
logarithm of the Bernoulli normalizer gives
\(\E[\mathcal R_n\mathcal R_m\mid\cS_0]\le
 \exp(\sum_{i\in\cF}s_{ni}s_{mi}/4)\).

For clarity put \(\Delta=|n-m|\). On the common interval a distance
\(k-1\) from the nearer endpoint of the smaller window occurs at
most twice. The larger window has distance \(k-1+\Delta\). Extending
to all sites and using \(\sum_{k=1}^{2N+1}k^{-1/2}\le2\sqrt{3N}\),
we get
\[
 \sum_i s_{ni}s_{mi}
 \le 5H^2+4\sqrt3 H+
       \tfrac12\sum_{k=1}^{2N+1}\frac1{\sqrt{k(k+\Delta)}} .
\]
Up to \(k=1+\Delta\) the sum costs at most two, and the rest costs
at most \(\log((2N+1)/(1+\Delta))\). Hence, with
\(\theta=1/8\) and \(H\ge1\),
\[
 \E[\mathcal R_n\mathcal R_m\mid\cS_0]
 \le \e^{4H^2}\max\{1,N/(1+\Delta)\}^{\theta}.
\]
Indeed \(\frac54 H^2+\sqrt3 H+
\theta(2+\log 3)\le4H^2\). To sum this bound set
\(w_\Delta=\max\{1,N/(1+\Delta)\}^{\theta}\).
There are \(N+1\) ordered pairs at separation zero and
\(2(N+1-\Delta)\) at each positive separation. In particular,
\(w_0=N^\theta\) and \(w_N=1\). With \(j=1+\Delta\),
\[
 \sum_{\Delta=0}^N w_\Delta
 =N^\theta\sum_{j=1}^N j^{-\theta}+1
 \le N/(1-\theta)+1 .
\]
For the averaged likelihood
\(\overline{\mathcal R}=(N+1)^{-1}\sum_{n=N}^{2N}\mathcal R_n\)
it follows that
\[
 \E\overline{\mathcal R}^{\,2}
 \le \frac{2\e^{4H^2}}{N+1}\sum_{\Delta=0}^N w_\Delta
 \le \frac{16}{7}\e^{4H^2}\le3\e^{4H^2}.
\]

\stephead{A sign refinement}
For two balanced moves at distance \(r\), use \(s_u\) from
Section~\ref{sec:windows}.

The interaction in fact has negative sign. For \(g(u)=2\log s_u\)
and \(Df(u)=f(u+2)+f(u-2)-f(u+1)-f(u-1)\), it is \(D^2g(r)\).
The identity \(Df(u)=\int_1^2\int_{-v}^v f''(u+w)\dd w\dd v\)
and \(g^{(4)}<0\) prove the sign. The argument needs only the absolute bound.

\section{Potential estimates on the two rays}\label{sup:bal}
\subsection{The kernel and its integral}

\begin{proof}[Proof of Lemma~\ref{lem:bal}]
Put
\(w_y=\sqrt{(R+y)/(R-y)}\). Push the Cauchy density
\(w_y/(\pi(w_y^2+s^2))\) forward by
\(z=R(s^2+1)/(s^2-1)\). The inverse branches
\(s=\pm\sqrt{(z+R)/(z-R)}\), with
\(|\dd s/\dd z|=R/(|s|(z-R)^2)\), give the displayed density.
For complex \(q\), the Cauchy mean of \(\log|\ii s-q|\) is
\(\tfrac12\log((w_y+|\Re q|)^2+(\Im q)^2)\). Indeed put
\(s=w_y\tan(\theta/2)\) and use the circle mean of
\(\log|A+B\e^{\ii\theta}|\), equal to \(\log\max(|A|,|B|)\)
by the logarithmic series for unequal moduli. For equal
nonzero moduli use \(\int_0^\pi\log(2\sin t)\dd t=0\), which
follows by symmetry and the sine double-angle formula. In particular the
numerator gives the larger of \(|w_y-q|,|w_y+q|\), and the
denominator \(|1+\e^{\ii\theta}|\) has mean logarithm zero.
Factor
\[
 R\frac{w^2-1}{w^2+1}-x
 =(R-x)\frac{(w-w_x)(w+w_x)}{(w-\ii)(w+\ii)},\qquad
 w_x^2=(R+x)/(R-x).
\]
At \(w=\ii s\) the rational map gives \(z\) and at \(w=w_y\)
it gives \(y\). For exterior \(x\) the numerator roots are imaginary,
so the means agree with evaluation at \(w_y\). For interior \(x\)
take \(w_x>0\). The difference is
\(\log|(w_y+w_x)/(w_y-w_x)|\), equal to \eqref{eq:bal} by taking
the hyperbolic sine.
\end{proof}

Write \(x=R\tanh\sigma\) and \(y=R\tanh\tau\). In the proof above
\(w_x=\e^\sigma\) and \(w_y=\e^\tau\). Thus, for \(x\ne y\),
\[
 G(x,y)=\log\coth\frac{|\sigma-\tau|}{2},\qquad
 \partial_\tau G=-\frac{1}{\sinh(\tau-\sigma)} .
\]
Since \(y-x=R\sinh(\tau-\sigma)/(\cosh\sigma\cosh\tau)\), we have
\begin{equation}\label{eq:kernelder}
 (y-x)\partial_y G(x,y)
       =-\frac{\sqrt{R^2-x^2}}{\sqrt{R^2-y^2}} .
\end{equation}
Integrating by parts on either side of \(x\) gives
\[
 \int_{-R}^R G(x,y)\dd y
 =\sqrt{R^2-x^2}\int_{-R}^R\frac{\dd y}{\sqrt{R^2-y^2}}
 =\pi\sqrt{R^2-x^2}.
\]
The boundary term \((y-x)G(x,y)\) vanishes at both endpoints
and on both sides of the logarithmic singularity.

\subsection{Estimates in the distance from an endpoint}\label{sup:cells}
The two estimates on \(e_j\) in Lemma~\ref{lem:cut} have distinct
uses. An interval bound controls the logarithmic singularity near
\(y=x\). A weighted tail bound controls the longer range part of the
potential, where summing interval bounds separately would lose a
power of the logarithm.

Use inward distance \(0<u<2R\) from either tip, reflecting the
argument as necessary. Write \(g=e+v\) in this coordinate and
\(\cL_0(t)=\sqrt{1+\log(2+\cL(t))}\). For \(1\le t\le2R\) we have
\begin{align}
 \left|\int_I g(u)\dd u\right|
 &\le C_K\left[1+\sqrt \ell\sqrt{\cL_0(t)^2+\log^+(2t/\ell)}\right],
 \quad I\subset[0,2t]\cap[0,2R],\quad |I|=\ell,\label{eq:gint}\\
 \left|\int_t^{2R}g(u)\frac{\dd u}{\sqrt u}\right|
 &\le C_K \cL(t)^{3/4} .\label{eq:gtail}
\end{align}
The cell of \(j(k)\) corresponds, up to endpoints, to the inward
interval \([k+K,k+K+1)\). On the \(K\) guard cells at either end,
\(e=0\). The full window cells inside \(I\) form a consecutive
index interval in \([0,2t]\cap[0,2n]\), and \(2R\le 8N\) eventually.
For \eqref{eq:gint} apply \eqref{eq:interval} to these indices and
\eqref{eq:surplus} to \(v\). The two cut cells cost \(O_K(1)\).
If the number of full cells is \(h\le \ell\), use
\(h\log(\ell/h)\le \ell/\e\) for \(h>0\). When \(\ell<1\) use boundedness.

For \eqref{eq:gtail} integrate the bounded primitive of \(v\) from
\eqref{eq:surplus} against the decreasing weight, at cost \(O_K(1)\).
For each full window cell with \(k\ge1\),
\[
 \left|\int_{k+K}^{k+K+1}u^{-1/2}\dd u-k^{-1/2}\right|
 \le (K+1)/(2k^{3/2}).
\]
This is summable against the bounded \(e_{j(k)}\). The first cell,
partial endpoints and the change of cutoff by at most \(K+1\) terms
cost \(O_K(1)\). Apply \eqref{eq:weighted} at \(t\) if \(t\le2n\),
taking the discrete tail to be empty otherwise. Both ends obey these
estimates.

\subsection{The local error in the potential}\label{sup:local}
We prove \eqref{eq:local} in the notation of Section~\ref{sec:mask},
with \(G_d(u)=G(R-d,R-u)\).

For \(0\le u\le2d\), put \(P_d(u)=\int_d^u g(v)\dd v\). For
\(0<\ell=|u-d|\le d\), \eqref{eq:gint} at scale \(d\) gives
\[
 |P_d(u)|\le C_K\sqrt\ell
             \left(\cL_0(d)+\sqrt{\log(2d/\ell)}\right).
\]
For \(\ell\ge1\) the term \(1\) in \eqref{eq:gint} is absorbed by
\(\sqrt\ell\). For \(\ell<1\), boundedness of \(g\) gives \(O(\ell)\).
Set \(u=d\,s\). By \eqref{eq:kernelder}, for \(0<s<2\), \(s\ne1\),
\[
 \left|\frac{\dd}{\dd s}G_d(d\,s)\right|
 =\frac{1}{|1-s|\sqrt{s}}\sqrt{\frac{2R-d}{2R-ds}}
 \le\frac{\sqrt2}{|1-s|\sqrt{s(2-s)}} ,
\]
since \(d\le R\). At \(u=0\) the kernel vanishes and at \(2d\)
it is bounded by an absolute constant, using its limiting value
when \(d=R\). At \(d\) the product \(P_dG_d\) tends to zero
on both sides. Integration by parts on the two pieces therefore
bounds the near contribution by a constant times
\[
 C_K\sqrt d\,\cL_0(d)
 \left(1+\int_0^2\frac{1+\sqrt{\log(2/|1-s|)}}
                         {\sqrt{s(2-s)}\,\sqrt{|1-s|}}\dd s\right).
\]
The integral is finite at \(0,1,2\). The estimate is uniform
even when the far range disappears at \(d=R\).

For \(2d\le u<2R\) let
\[
 z=\sqrt{\frac{d(2R-u)}{u(2R-d)}}\le 1/\sqrt2 .
\]
The logarithmic formula for \(G\) gives \(G_d(u)=2\operatorname{artanh}z\).
Consequently
\[
  \sqrt{u/d}\,G_d(u)
  =2\sqrt{\frac{2R-u}{2R-d}}\int_0^1\frac{\dd t}{1-t^2z^2}.
\]
Both factors on the right decrease with \(u\). Their product,
including the factor two, is at most four and tends to zero.
Partial integration against the tail
\(\int_u^{2R}g(v)v^{-1/2}\dd v\) in \eqref{eq:gtail} now bounds
the far contribution by \(8 C_K\sqrt d\,\cL(d)^{3/4}\), including
the boundary term. Since \(\cL_0(d)\le C\cL(d)^{3/4}\), the two
ranges give \eqref{eq:local}.

\section{A single window with excess bandwidth}\label{sub:strict}
Take the laws \(P,Q\), the cutoffs and the parameters
of Section~\ref{sec:common}. Here a fixed frequency margin
pays for the gain on every typical window.

Suppose \(\alpha>\alpha_*\). We prove Theorem~\ref{th:C}(i) in
this range without Proposition~\ref{prop:line}. We use three nested
intervals. Thin at size \(\ell=N-k\), prescribe the pattern on
\(W_N\), and add an outer strip of zeros out to radius \(R\), where
\[
                k=\lceil\sqrt N\rceil,\qquad R=N+k,\qquad M=2R .
\]
The inner strip keeps the retained labels inside the window with
high probability. The outer strip lets us amplify the values on
the window while keeping the exterior small.

\stephead{A typical retained pattern}
Set \(\delta_N=\sqrt N\log N\). For a fixed sufficiently large \(C\), let
\(\mathcal A_N\) consist of the nonempty subsets \(S\) of \(W_N\)
such that
\begin{equation}\label{eq:strictgood}
       \bigl|A(S\cap I)-\rho(a)\,\# I\bigr|\le C \delta_N
           \qquad\text{for every interval } I\subset W_N .
\end{equation}
Here \(A\) counts only internal gaps on the line. We claim that
\(P_\ell(\mathcal A_N^c)=O_A(N^{-A})\) for every fixed \(A>0\).

Before thinning, the expected count on \(I\) differs from
\(\rho(a)|I|\) by at most one. Only the last occupied site can
have its successor outside \(I\). By Lemma~\ref{lem:thin} the
probability of a deviation larger than \(\delta_N\) on a nonempty
\(I\) is at most \(2\exp(-\delta_N^2/(8|I|))\), since each bit has
oscillation at most two. Summing over \(O(N^2)\) intervals
still gives \(O_A(N^{-A})\).

The expected number of labels lost on \(W_{N-2k}\) or retained
outside \(W_N\) satisfies
\[
 a\!\left(\sum_{|j|\le N-2k}(1-\chi_\ell(j))+
                  \sum_{|j|>N}\chi_\ell(j)\right)
 \le 4a\sum_{v\ge k}\int_{|x|\ge v}\kappa(x)\dd x=O_A(N^{-A}).
\]
The distance from the thinning boundary increases by one for
each step away from it. Markov's inequality therefore confines
all losses in \(W_N\) to its \(4k\) outermost sites and excludes
all exterior labels except on an event of probability \(O_A(N^{-A})\).
Since the reference is binary, at most \(4k\) labels are lost
there. A deletion changes each internal count by at most two.
Thus the additional error is at most \(8k=o(\delta_N)\), and
\(\rho(a)>0\) excludes the empty pattern in \eqref{eq:strictgood}
for large \(N\). This proves the claim.

\stephead{The cyclic product}
Represent the even cycle by \([-R,R)\cap\Z\). For \(S\in\mathcal A_N\)
take the first root list of Proposition~\ref{prop:scalar} with
targets \(S\), and write \(m_j\) for the root multiplicities. Thus
every site of this period outside \(W_N\) is a root. For
\(\bar m=1-\rho(a)\), every consecutive arc \(J\) satisfies
\[
             \left|\sum_{j\in J}(m_j-\bar m)\right|\le C' \delta_N .
\]
In fact \(J\cap W_N\) is a union of at most two intervals. On each
use Lemma~\ref{lem:arcs} and \eqref{eq:strictgood}, then add \(O(k)\)
for the extra sites, where \(0\le m_j\le2\).

Choose the sign of
\[
 P_M(x)=\pm\prod_{j=-R}^{R-1}\bigl(2\sin(\pi(x-j)/M)\bigr)^{m_j}
\]
to make it positive on \(S\). It is nonnegative on \(\Z\). Applying
the discrepancy estimate to the whole period bounds its Fourier
radius by \(\sum_j m_j/(2M)\le\alpha_*+O(\delta_N/M)\). Uniformly in \(S\),
\begin{equation}\label{eq:strictroot}
 \log |P_M(j)|\le C'\delta_N\log M\quad(j\in\Z),\qquad
 \log P_M(i)\ge-C'\delta_N\log M\quad(i\in S).
\end{equation}
Here \(\log 0=-\infty\). On the cycle replace the singular
value of \(\log|2\sin(\pi j/M)|\) at zero by
\(\log(2\sin(\pi/(2M)))\). The resulting kernel has supremum norm
and total variation \(O(\log M)\). Its sum is
\(\log(2M\sin(\pi/(2M)))=O(1)\), since factoring
\((z^M-1)/(z-1)\) at \(1\) gives
\(\prod_{j=1}^{M-1}2\sin(\pi j/M)=M\).
The constant part \(\bar m\) therefore contributes \(O(1)\).
Summation by parts against \(m_j-\bar m\) costs \(O(\delta_N\log M)\).
Truncation only increases the log at a root and changes nothing on
\(S\), proving \eqref{eq:strictroot}.

\stephead{Spending the extra bandwidth}
Fix \(0<\gamma<\pi(\alpha-\alpha_*)\). Define
\[
 C_R(x)=\cos\!\left(\gamma\sqrt{x^2-R^2}\right),\qquad
              F_S(x)=P_M(x)C_R(x)^2\Phi(x/R),
\]
where \(\Phi\) is nonnegative Schwartz of radius at most one
and positive on \([-1,1]\). Such a function is obtained by dilating
a squared bandlimited bump nonzero at zero. The cosine series shows
that \(C_R\) is entire, with no choice of branch. For \(|x|\ge2R\) the \(j\)-th
derivative of \(\sqrt{x^2-R^2}\) is \(O_{R,j}(|x|^{1-j})\)
for \(j\ge1\). By the chain rule and compactness on the remaining
interval, all derivatives of \(C_R\) are bounded. Hence \(F_S\) is Schwartz.

To check its Fourier support, let \(T_m(\cos u)=\cos(mu)\) be the
Chebyshev polynomial. With \(R\) fixed, replace \(C_R\) by
\[
 C_{R,m}(x)=T_m\!\left(\frac{\cos(\gamma x/m)}{\cos(\gamma R/m)}\right).
\]
Each approximant has radius at most \(\gamma/(2\pi)\). At fixed
\(x\) the argument of \(T_m\) is
\(1+\gamma^2(R^2-x^2)/(2m^2)+O_{x,R,\gamma}(m^{-4})\).
The cosine and hyperbolic cosine formulas give
\(C_{R,m}(x)\to C_R(x)\), including \(x=\pm R\). For all large
\(m\) the absolute value on the real line is bounded by
\(T_m(\sec(\gamma R/m))\to\cosh(\gamma R)\).
Dominated convergence after multiplication by \(P_M\Phi(\cdot/R)\)
therefore gives \(P_M C_{R,m}^2\Phi(\cdot/R)\to F_S\) in \(L^1\).
The transforms converge uniformly, so \(F_S\) has radius at most
\[
      \alpha_*+O(\delta_N/M)+\gamma/\pi+1/R<\alpha
\]
for all sufficiently large \(N\). We took the limit in \(m\) at fixed \(N\).

For \(|x|\ge R\) we have \(|C_R(x)|\le1\). On \(W_N\),
\[
       C_R(x)^2=\cosh^2\!\left(\gamma\sqrt{R^2-x^2}\right)
              \ge \tfrac14\exp(2\gamma N^{3/4}).
\]
The intervening integer sites are roots. Consequently, for
\(|j|\ge R\), \eqref{eq:strictroot} gives
\[
 \frac{F_S(j)}{\min_{i\in S}F_S(i)}
 \le C_\Phi\exp\!\left(2C'\delta_N\log M-2\gamma N^{3/4}\right)
                           (1+|j|/R)^{-6}.
\]
Since \(\delta_N\log M=o(N^{3/4})\) and \(R\le N^7\), this proves
\eqref{eq:tail} on the entire exterior.

\stephead{Comparing the laws}
The retained laws are supported on the countable set of finite
multisets. Use \eqref{eq:atom} and Lemma~\ref{lem:err} at \(n=N\)
and \(\ell=N-k\). The total variation distance is
\[
  \sum_Y [P_\ell(Y)-Q_\ell(Y)]_+
         \le \sum_{S\in\mathcal A_N}\epsilon_{N,\ell}(S)
                          +P_\ell(\mathcal A_N^c)
         =O(N^{-17}).
\]
Only the reference law enters the failure term. As \(\ell\to\infty\)
each retained field agrees eventually with its input on every
fixed finite set, almost surely under the common marks. The two
input laws thus agree on every cylinder event. This proves
Theorem~\ref{th:C}(i) when \(\alpha>\alpha_*\).

\stephead{What changes at equality}
The choice of \(\gamma\) required a fixed positive gap
\(\alpha-\alpha_*\), and the estimate is not uniform as this gap closes.
At equality the gain must come from the pattern itself. The remark

\stephead{The same gain as a constant surplus}
Use the integral of the kernel from Supplement~\ref{sup:bal}.
The multiplier \(C_R^2\) uses Fourier
radius at most \(\gamma/\pi\). Put \(v=\gamma\sqrt{R^2-x^2}\).

For \(|x|<R\) the difference in logarithmic gain is exactly
\[
 \frac{2\gamma}{\pi}\int_{-R}^R G(x,y)\dd y-\log C_R(x)^2
   =2\log\frac{2}{1+\e^{-2v}}\ \in [0,2\log 2).
\]
Thus extra bandwidth supplies the gain of a constant surplus
\(2\gamma/\pi\) up to a bounded error. At equality the pattern
must supply the surplus.

\section{An alternative periodic product}\label{sup:periodic}
Take the notation of Section~\ref{sec:common}. We give a second
way to finish the test construction after Lemma~\ref{lem:gain}.
The following form keeps the original spatial scale of the
periodic proof. It also follows immediately from
Proposition~\ref{prop:line} since its tail bound with \(N\)
implies the one with \(N^7\).

\begin{prop}[Separating tests on a union of windows]\label{prop:mask}
Let \(W_n=[-n,n]\cap\Z\). For all sufficiently large integers \(N\)
there are families \(\cG_n\) of nonempty subsets of \(W_n\),
\(N\le n\le2N\), such that
\begin{equation}\label{eq:cut}
 P\bigl(\exists n\in[N,2N]\colon X_{\rm ind}|_{W_n}\in\cG_n\bigr)
                 \ge p_*>0
\end{equation}
with \(p_*\) independent of \(N\). Identify sets with simple
configurations. For each \(S\in\cG_n\) there is a real Schwartz
function \(F_S\) with Fourier radius strictly below \(\alpha_*\),
nonnegative on \(\Z\), positive on \(S\), zero on \(W_n\setminus S\),
and satisfying, with \(\mathcal T=N^7\),
\begin{equation}\label{eq:tail}
 \frac{F_S(j)}{\min_{i\in S} F_S(i)}
       \le N^{-40}(1+|j|/\mathcal T)^{-6}\qquad(j\in\Z\setminus W_n).
\end{equation}
\end{prop}

\subsection{From a density to a trigonometric polynomial}
We now replace the exterior density by double roots on a long
circle. Section~\ref{sec:raysproduct} gives a construction on the
whole line from this point. Supplement~\ref{sec:formal} gives a
direct comparison on the circle at integer sites. The relevant
error is the difference of the logarithms of the products. Its
coefficient must be independent of the guard width \(K\), since
we will use \(K\) to make the lower bound in \eqref{eq:K} larger
than twice that error.

\stephead{Rounding the mass}
Let \(\mathcal T=N^7\) and \(J=[-\mathcal T/2,\mathcal T/2)\). The nonnegative density
\(\sigma=m\dd z+\zeta\) from \eqref{eq:nu} and Lemma~\ref{lem:gain}
restricted to \(J\) has mass
\(m\mathcal T+O(N^2/\mathcal T)\) by \eqref{eq:density} and \(\zeta(\R)=0\).
Keep the inner roots. On each of the two exterior segments of
\(J\), add a constant density to bring the mass up to the least
even integer no smaller than its present value. Write \(\tau\) for
the added measure. Each segment has length at least \(\mathcal T/3\)
for large \(N\), so \(0\le\dd\tau/\dd z\le6/\mathcal T\).
This small change avoids a remainder concentrated at either end.

Partition each exterior segment from the tip outwards into
successive pieces of mass two for \(\sigma+\tau\). Put a double
root at the median of each piece. The resulting root measure
\(\lambda\) has even total mass \(m\mathcal T+O(1)\), since the
inner count is even and \(\tau(J)<4\). For any absolutely
continuous \(w\) on \(\overline J\),
\begin{equation}\label{eq:prefix}
 \left|\int_J w\dd(\lambda-\sigma-\tau)\right|
                       \le\operatorname{TV}(w).
\end{equation}
Indeed each cell or piece of positive mass carries at most two
units, moved to its median (the center for an inner cell). Empty
cells contribute nothing. The cumulative mass of
\(\lambda-\sigma-\tau\) has modulus at most one and returns to
zero at every boundary. Integration by parts gives \eqref{eq:prefix}.

List the roots with repetition as \(z_i\), and put
\[
 P_{\mathcal T}(x)=\pm\prod_i 2\sin(\pi(x-z_i)/\mathcal T),\qquad
 q_{\mathcal T}(y)=\log|2\sin(\pi y/\mathcal T)|.
\]
Even cardinality gives period \(\mathcal T\) and frequency radius at most
\(\lambda(J)/(2\mathcal T)\). Choose the sign positive on \(S\).
Even inner gap counts, both end parities and exterior double roots
give nonnegativity at every integer of \(J\), and hence on \(\Z\)
since \(\mathcal T\) is integral.

\stephead{Changing from the line to one period}
The real logarithm and its periodic version differ by a constant
and a smooth error away from the seam. Total mass zero will control
the constant. Near the seam it is the small density of the remote
tail that controls the extra singularity.

The period mean of \(q_{\mathcal T}\) is zero by the circle mean formula.
We first compare the continuous potentials, uniformly for \(x\in J\),
\begin{equation}\label{eq:period}
 \int_J q_{\mathcal T}(x-z)\dd\zeta(z)
       = V(x)+O\left(\frac{N^2(1+\log \mathcal T)}{\mathcal T}\right).
\end{equation}
The omitted real logarithm outside \(J\) costs the stated bound
by \eqref{eq:density}. Indeed with \(z=\mathcal T w\), \(|x/\mathcal T|\le1/2\),
the translated log singularity is uniformly integrable near
\(|w|=1/2\), and the tail has weight \(|w|^{-2}\).
On \(J\) subtract \(\log(2\pi/\mathcal T)\zeta(J)\), of size
\(O(N^2\log \mathcal T/\mathcal T)\). The remaining correction to the logarithm is
\(F((x-z)/\mathcal T)\), \(F(u)=\log|\sinc u|\). Subtract \(F(x/\mathcal T)\)
using \(|\zeta(J)|=O(N^2/\mathcal T)\). For \(|z|\le \mathcal T/4\) use smoothness
on \([-3/4,3/4]\) and
\[
              \int_{|z|\le \mathcal T/4}|z|\dd|\zeta|(z)\le C N^2(1+\log \mathcal T)
\]
from \eqref{eq:density}. On the rest of \(J\) the density is
\(O(N^2/\mathcal T^2)\), whence
\[
 \int_{J\cap\{|z|>\mathcal T/4\}} |F((x-z)/\mathcal T)|\dd|\zeta|(z)
       \le \frac{C N^2}{\mathcal T}\|F\|_{L^1[-1,1]} .
\]
The endpoint singularities are logarithmic. This proves
\eqref{eq:period} uniformly up to the seam.

\stephead{Cost of rounding the logarithmic potential}
Truncate \(q_{\mathcal T}\) from below at \(q_{\mathcal T}(1/N)\)
and call the result \(\widetilde q_{\mathcal T}\). The sine chord
bound and \(\mathcal T=N^7\) place its minimum above
\(\log 4-8\log N\). Its maximum is \(\log 2\). Over a period
the variation is twice the oscillation, hence at most \(16\log N\). Apply \eqref{eq:prefix} with
\(w(z)=\widetilde q_{\mathcal T}(x-z)\). The extra density costs
only a bounded amount, uniformly in \(x\), since
\[
 \int_J |w|\dd\tau\le
  6\int_{-1/2}^{1/2}\bigl|\log|2\sin(\pi u)|\bigr|\dd u<\infty .
\]
Here truncation raises only negative values, leaving them negative
for large \(N\).

For \(\sigma\), a circular arc of radius \(s\le1\) has mass at
most \(C(s+\sqrt{Ns})\) by \eqref{eq:density} and the bounded inner
density. Since \(|q_{\mathcal T}'(s)|\le1/s\) near zero, truncation
costs at most
\[
 C\int_0^{1/N}(s+\sqrt{Ns})\,\frac{\dd s}{s}=O(1).
\]
For \(\lambda\), truncation gives an upper bound everywhere and
is exact at \(i\in S\), whose circular distance from every root
is at least one. The constant density has zero integral against
the untruncated kernel. Hence \eqref{eq:K} and \eqref{eq:period}
give, with the absolute coefficient \(C_4=16\),
\begin{align}
 \log P_{\mathcal T}(i)&\ge (c_3\sqrt K-C_4)\log N-O(1) &&(i\in S),\label{eq:innerP}\\
 \log|P_{\mathcal T}(x)|&\le C_4\log N+O(1) &&(R<|x|\le \mathcal T/2).\label{eq:outerP}
\end{align}
The log modulus globally is bounded above by \(O(N+\log N)\).
Indeed \(|h_0|\le2\) and
\(G(x,y)\le\log(1+2R/|x-y|)\) bound \(V\) from above by \(O(N)\)
in the interior. At the tips use continuity, or take one-sided
limits of the bound for the trigonometric product. We use \(\log 0=-\infty\).

\subsection{Localization with strict Fourier support}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:mask}]
We have separated \(S\) from the exterior in one period. The
next factor suppresses every other period at a cost of only
\(N^2/\mathcal T\) in Fourier radius, well within the margin \(1/(2N)\).
Take a nonnegative Schwartz function \(\Phi\) of Fourier radius
at most one, bounded below by a positive constant on \([-1,1]\), by dilating a squared
bandlimited bump nonzero at zero. Define
\begin{equation}\label{eq:test}
           F_S(x)=P_{\mathcal T}(x)\sinc(x/\mathcal T)^{2N^2}\Phi(x/\mathcal T).
\end{equation}
The function in \eqref{eq:test} is real and Schwartz. Its Fourier radius is at most
\[
       \alpha_*-\frac1{2N}+O(1/\mathcal T)+N^2/\mathcal T+1/\mathcal T<\alpha_* .
\]
The negative term comes from choosing \(m=2\alpha_*-1/N\).
Write \(m_\Phi=\min_{[-1,1]}\Phi>0\) and
\(M_\Phi=\sup_x(1+|x|)^6\Phi(x)<\infty\).
On \(W_n\), the powered sinc is \(1+o(1)\) uniformly since
\(N^2(n/\mathcal T)^2=o(1)\). By \eqref{eq:innerP} there is a
constant \(c_\Phi>0\), independent of the pattern and \(N\) for
fixed \(K,H,\Phi\), such that
\[
 \min_{i\in S}F_S(i)\ge c_\Phi N^{c_3\sqrt K-C_4}.
\]
The guard sites \(n<|j|<R\) are roots. For \(R<|j|\le \mathcal T/2\),
\eqref{eq:outerP} bounds the ratio in \eqref{eq:tail} by
\[
  C_\Phi N^{2C_4-c_3\sqrt K}(1+|j|/\mathcal T)^{-6}
\]
with another such constant.
For \(|j|\ge \mathcal T/2\), use \(|\sinc(j/\mathcal T)|\le2/\pi\) and the global
log bound. Once \(c_3\sqrt K>C_4\), the ratio is bounded there by
\[
 \frac{M_\Phi}{c_\Phi}
 \exp\bigl(O(N+\log N)-2N^2\log(\pi/2)\bigr)(1+|j|/\mathcal T)^{-6}.
\]
Choose \(K\) with \(c_3\sqrt K>2C_4+43\), then choose \(H\)
as above and finally take \(N\) sufficiently large for these fixed
constants. In the first estimate the
extra factor \(N^{-3}\) absorbs the fixed prefactor. The last estimate decays
faster than any power after removing the common weight. This proves
\eqref{eq:tail}. Take \(\cG_n\) to consist of all nonempty
patterns admitting the decomposition of Lemma~\ref{lem:cut}.
They are finite families and their union probability is at least
\(p(H)>0\). This proves Proposition~\ref{prop:mask}, which suffices in Section~\ref{sec:common} with \(\mathcal T=N^7\). Only a test was constructed by periodization.
The competing field on the infinite grid was never periodized.
\end{proof}

\section{The five-site experiment}\label{sec:five}
There is also a supply theorem for a move of a single particle.
We give it separately since the fields here need not be uniformly
bounded. Use the same finite projection and window as in
Section~\ref{sec:windows}. All orientations, fields and bonds in
this appendix refer to the following experiment.
We need moves that increase two odd-gap indicators without changing
any others, and that keep the number of points fixed. Select centers
\(i\in q_0\Z\cap[-2N+4,2N-4]\) for a fixed large
integer \(q_0\ge8\). On the five sites \(i-1,\ldots,i+3\) expose
whether the configuration is one of
\[
                            10101,\qquad11001 .
\]
Call a center \emph{eligible} if one of these two words occurs.
At an eligible center leave the choice of word unobserved, and reveal
all bits outside the eligible blocks.
The blocks are disjoint. Let \(X_i=1\) indicate the second orientation.
Changing the orientation from zero to one moves a particle from
\(i+1\) to \(i\). For a fully internal block it replaces the gaps
\((2,2)\) by \((1,3)\), adding one at exactly \(A_{i-1}\) and
\(A_i\). In Figure~\ref{fig:flip} the end particles stay fixed, so all gaps joining the
block to its exterior are unchanged.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1cm,font=\small]
\foreach \x/\t in {0/{i-1},1/{i},2/{i+1},3/{i+2},4/{i+3}} {
  \node[above] at (\x,1.58) {\(\t\)};
  \draw[black!13] (\x,-.12)--(\x,1.55);
}
\foreach \y in {0,1.36} {
 \draw[black!48] (0,\y)--(4,\y);
 \foreach \x in {0,4}{\fill[ink] (\x,\y) circle(3pt);}
 \foreach \x in {1,2,3}{\draw[black!45,fill=white] (\x,\y) circle(2pt);}
}
\fill[teal] (2,1.36) circle(3pt);
\fill[teal] (1,0) circle(3pt);
\draw[teal,->,thick] (1.94,1.23)--(1.07,.13);
\node[anchor=east] at (-.28,1.36){\(X_i=0\)};
\node[anchor=east] at (-.28,0){\(X_i=1\)};
\node[anchor=west] at (4.28,1.36){Gaps \(2,2\)};
\node[anchor=west] at (4.28,0){Gaps \(1,3\)};
\end{tikzpicture}
\caption{A single change of orientation. Moving the middle point
one step to the left increases the number of odd gaps by two.
Keeping the two end points fixed protects both exterior gaps.}
\label{fig:flip}
\end{figure}
\stephead{The interaction between orientations}
Write \(\eta\) for the original occupation field. Factoring the Fourier determinant
gives a weight proportional to
\[
                     \prod_{j<k:\,\eta_j=\eta_k=1}
                                 4\sin^2(\pi(j-k)/M).
\]
Thus, conditional on the exposure, the orientation weight is
proportional to
\[
 \exp\left(\sum_i\lambda_i X_i+\sum_{i<k}J_{ik} X_i X_k\right),\qquad
 J_{ik}=2\log\frac{\sin^2(\pi d/M)}
                   {\sin(\pi(d-1)/M)\sin(\pi(d+1)/M)} .
\]
Here \(d=k-i\). Indeed the pair coefficient is the log ratio of the product of the
two equal-orientation weights to the product for unequal orientations.
The second derivative of log sine gives
\(0<J_{ik}\le C/d^2\), so \(\sum_{k\ne i}J_{ik}\le C/q_0^2\).

\stephead{Conditional independence}
Expand each pair factor as \(1+(\e^{J_{ik}}-1)X_iX_k\).
Record a bond when taking the second term, equivalently sample
independent bonds given the orientations with probabilities
\((1-\e^{-J_{ik}})X_iX_k\). Given the exposed information and bonds,
all incident vertices are forced to one. The remaining eligible
vertices \(\mathcal F\) are independent Bernoulli with
\(p_i=(1+\e^{-\lambda_i})^{-1}\), by the expanded weight. Call the
enlarged information \(\cS_0\). This single exposure serves all cuts. We will need a positive
proportion of free centers at which both outcomes have appreciable
conditional probability.
\begin{lemma}[Free centers]\label{lem:supply}
One can choose \(q_0\ge8\) and \(c_0,p_0,c,C>0\), depending only
on \(a\), with the following property. For each fixed interval of
\(\ell\) sites in \([-2N,2N]\), the probability that fewer than
\(c_0\ell\) free centers in it satisfy \(p_0\le p_i\le1-p_0\) is
at most \(C\e^{-c\ell}\). This event is measurable with respect to
\(\cS_0\). The estimate holds for all sufficiently large \(\ell\)
and all sufficiently large even \(M>100N\).
\end{lemma}
\begin{proof}
Fix the interval and denote its deterministic candidate centers by
\(\mathcal I\). Put \(q=|\mathcal I|=\ell/q_0+O(1)\), counting
also the candidates whose blocks cross the ends of the interval.
The four omitted sites at each end of \([-2N,2N]\) change this
estimate by a bounded amount. Each candidate is eligible with
probability at least \(\eta_*>0\) by full support and local
convergence, uniformly by cyclic invariance. The constant
\(\eta_*\) is independent of \(q_0\). The eligible count depends
on \(5q\) bits, each with oscillation at most one. By
\eqref{eq:concentration} it is at least \(\eta_* q/2\) except
with probability \(2\exp(-\eta_*^2 q/40)\).

\stephead{Log odds before the bonds are sampled}
Given the other orientations, the conditional log odds at an
eligible center are
\begin{equation}\label{eq:odds}
 \mathfrak h_i=2\sum_{k\ne i,i+1}\eta_k
 \log\left|\frac{\sin(\pi(k-i)/M)}{\sin(\pi(k-i-1)/M)}\right|
       =\lambda_i+\sum_{k\ne i}J_{ik}X_k ,
\end{equation}
the last sum over other eligible centers. The first formula
defines a linear function of the original bits at \emph{every}
cyclic site, including sites that are ineligible. We estimate
this linear function before conditioning on eligibility. To
control the number of large values we bound the sum of their
absolute values over the deterministic set \(\mathcal I\).

\stephead{A sharp convolution bound}
Write \(\mathfrak h=\mathcal D_M\eta\) for the cyclic operator
in \eqref{eq:odds}. Put \(g_j=\log(2\sin(\pi j/M))\) for
\(1\le j<M\) and set \(g_0=g_1\). Its cyclic difference
\(2(g_j-g_{j-1})\) gives exactly the coefficient at offset \(j\),
including the two zeros at \(0,1\). Hence the constant mode
vanishes. With \(\widehat g(k)=\sum_{j=0}^{M-1}g_j\e^{-2\pi\ii jk/M}\),
the multiplier has modulus \(4\sin(\pi x)|\widehat g(k)|\) for
\(x=k/M\), where by symmetry we need only \(0<x\le1/2\).

To compute \(\widehat g(k)\), truncate the series
\(g_j=-\sum_{n\ge1}\cos(2\pi nj/M)/n\), \(j\ne0\), at \(n=LM\).
This series follows from the power series for the logarithm by
radial passage to the limit and Dirichlet's test. On summing over
\(j\ne0\), the two residue classes \(n\equiv\pm k\bmod M\)
contribute with multiplicity, even when they coincide. Thus, with
\(H_s=\sum_{n=1}^s1/n\),
\[
 \widehat g(k)=g_1+\lim_{L\to\infty}\left[
 H_{LM}-\frac12\sum_{r=0}^{L-1}
 \left(\frac1{r+x}+\frac1{r+1-x}\right)\right].
\]
Subtract \(H_L\) from both terms in brackets. Pairing \(n+x\)
with \(n-x\) leaves one endpoint term of order \(1/L\), giving
\[
 \widehat g(k)=-\frac1{2x}+\log(2M\sin(\pi/M))
             -\sum_{n\ge1}\frac{x^2}{n(n^2-x^2)} .
\]
The sum is at most \(\frac13\sum_{n\ge1}n^{-3}\le1/2\). The
logarithm lies between \(\log4\) and \(\log(2\pi)<2\). Their
difference therefore lies in \((0,1/x)\), so the multiplier
has modulus at most \(2\sin(\pi x)/x<2\pi\). By Parseval,
\(\|\mathcal D_M\|_{2\to2}\le C_*=2\pi\). This uniform constant
is sharp, since the modulus at \(k=1\) tends to \(2\pi\).

\stephead{Controlling all signs}
For a fixed sign vector \(\sigma\) on \(\mathcal I\), extended by
zero elsewhere, \(\sum_i\sigma_i\mathfrak h_i\) has mean zero
because the constant mode vanishes and all bit means agree. The sum of its
squared bit oscillations is
\(\|\mathcal D_M^*\sigma\|_2^2\le C_*^2q\).
The sum of absolute values is the maximum of these linear forms
over the \(2^q\) choices of signs. A union bound in
\eqref{eq:concentration} gives
\[
 \PP\left(\sum_{i\in\mathcal I}|\mathfrak h_i|>2C_*q\right)
             \le 2^{q+1}\e^{-2q}.
\]
On the complementary event at most \(\eta_*q/4\) candidates have
\(|\mathfrak h_i|>u_*=8C_*/\eta_*\).
Together with the eligible count, this leaves at least
\(\eta_*q/4\) eligible centers with bounded log odds.
The maximizing signs may depend on the sample. The union bound
was taken over a fixed family.

\stephead{Removing the incident centers}
Use independent uniforms for all candidate pairs. Given the
orientations, a bond has probability at most \(1-\e^{-J_{ik}}\),
including probability zero for an ineligible pair. By using the
same uniforms with these upper probabilities we dominate the
number of bonds touching \(\mathcal I\) by a sum \(Z_{\rm bond}\) of independent
Bernoulli variables. This includes bonds to centers outside the
interval. The bound on the row sums of \(J\) gives
\(\E Z_{\rm bond}\le Cq/q_0^2\). Now fix \(q_0\) large enough to make
this at most \(\eta_*q/64\). The bound
\(\E\e^{Z_{\rm bond}}\le\exp((\e-1)\E Z_{\rm bond})\) follows by
multiplying the Bernoulli factors. Thus
\[
 \PP(Z_{\rm bond}>\eta_*q/16)
 \le\exp\bigl((\e-1)\E Z_{\rm bond}-\eta_*q/16\bigr)
 \le \exp(-\eta_*q/32).
\]
Each bond removes at most two centers. Except on the three
failure events, at least \(\eta_*q/8\) of the counted centers
are free. By \eqref{eq:odds} they satisfy
\(|\lambda_i|\le u_*+C/q_0^2\). Thus we may take
\[
 p_0=(1+\exp(u_*+C/q_0^2))^{-1},\qquad c_0=\eta_*/(16q_0),
\]
since \(q\ge\ell/(2q_0)\) for large \(\ell\). The intermediate
counts used the original bits. The final count depends only on the
exposed fields and bonds, as required.
\end{proof}

For this experiment tilt only blocks \([i-1,i+3]\subset W_n\) by
\(s_{ni}=f_n(i)\) and couple with the original sample as in
Section~\ref{sec:windows}. The weighted fluctuation inequality
of Lemma~\ref{lem:fluct} holds with \(D_i=\{i-1,i\}\).
Indeed the projection contribution is unchanged, and the only
altered estimate in the proof is
\(\sum_{i\in\cF}(w_{i-1}+w_i)^2\le2\|w\|_2^2\), again by
disjointness. No uniform estimate for each exterior is used here.

\section{Stability and a dependent offset}\label{sup:stability}
\subsection{Passing all orders to a local limit}

\begin{proof}[Proof of Corollary~\ref{cor:stability}]
\textit{Alignment and recentering.}
Fix any sequence of indices \(k_s\). Remove the specified offset
by translation. For either random-offset hypothesis, apply
Lemma~\ref{lem:align} separately at each order \(r\le\lfloor r_s/2\rfloor\).
In all three cases the process
\[
                   \sum_{j\in\Z}N_{k_s+j}\delta_{a_s j}
\]
satisfies \eqref{P} through order \(\lfloor r_s/2\rfloor\), since
translation by a lattice vector preserves the test class and the
reference functional. This step uses no limit of the offset laws.

\stephead{Compactness of the recentered counts}
Choose one majorant \(f\) in \eqref{eq:mom} of radius \(<B/2\).
Eventually \(a_s<1\) and \(B_s>B/2\). Every possible position of
site \(i\) lies in the deterministic unit interval starting at
\(a_s i\), whatever the offset. Thus \eqref{eq:mom} for the
original process gives, for each integer \(q\ge1\),
\[
            \sup_{s\ge s(q)}\sup_{j\in\Z}
                     \E_{Q_s} N_{k_s+j}^{\,q}<\infty
\]
by expanding in falling factorials, once also \(r_s\ge q\).
The first moments give tightness on the product of discrete count
spaces. Indeed enumerate the sites and choose a finite bound at the
\(j\)-th site with failure probability at most \(\epsilon 2^{-j}\),
\(j\ge1\). The product of these finite sets is compact.

\stephead{Identification of any subsequential limit}
Fix a weakly convergent subsequence and an admissible test \(F\)
of order \(r\) at \(B\). Compact containment makes \(F\) admissible
eventually. In the factorial sum a tuple of indices \(i_1,\ldots,i_r\)
has expected weight bounded by a product of order-\(r\) moment
bounds by H\"older, even for repeated indices. Moreover
\[
 |F(a_s i_1,\ldots,a_s i_r)|
       \le C_{F,a}\prod_{\ell=1}^r(1+|i_\ell|)^{-2}
\]
once \(a_s\ge a/2\). This gives uniformly summable tails. On any
fixed finite set of indices the sum is a polynomial of degree at
most \(r\) with converging coefficients. Once \(r_s\ge2r\), we have both the aligned identity at order \(r\)
and moment bounds through \(2r\), which give uniform integrability. All fixed moment bounds pass to the
limit by truncation. The limit therefore satisfies \eqref{P}
at spacing \(a\) and bandwidth \(B\). By Theorem~\ref{th:C}(i)
its count law is \(\pa\).

On the countable state space of a finite block, convergence of atom
probabilities to a probability law implies total variation convergence
by restriction to finite sets of arbitrarily large limiting mass.
The moment bounds also give convergence of every fixed polynomial
expectation. Since the limit is the same on every subsequence and
for every choice of \(k_s\), both conclusions are uniform in the
translation. Finally \((N_k)_2\) vanishes under \(\pa\).
\end{proof}

\subsection{A perturbation invisible at every order}\label{sup:dependent}

\begin{proof}[Proof of Proposition~\ref{prop:phase}]
Start with the product of \(\pa\) and the uniform physical offset
\(\theta=a\Theta\in[0,a)\). Expectations in the proof refer to this
product law unless indicated otherwise. We perturb the law by coupling
a local function of the counts to a high frequency function of the
offset. Two cancellations are needed. The local function will preserve
the one-site means at each fixed offset, and the high frequencies
will disappear from every test in \eqref{P} after integration over
the offset.

\stephead{A function of three sites}
Put \(I=\{0,1,2\}\), \(K=K_a\), \(K_S=K[S,S]\) and
\(N_S=\prod_{j\in S}N_j\), with \(N_\varnothing=1\).
We claim that there is a nonconstant real function \(\mathsf L\) of these
three bits such that
\[
               \E \mathsf L=0,\qquad \E(\mathsf L N_i)=0\quad(i\in\Z).
\]
For \(\mathsf L=\sum_{S\subseteq I}c_S N_S\) put
\[
        A=\sum_{\varnothing\ne S\subseteq I}c_S
            \operatorname{emb}_I(\adj K_S).
\]
The embedding fills the rows and columns outside \(S\) with zeros
in a matrix indexed by \(I\). Impose \(\E \mathsf L=0\) and \(A=0\).
Since \(A\) is real symmetric, these are at most seven homogeneous
linear equations in eight coefficients. A nonzero solution gives
a nonconstant \(\mathsf L\), by the monomial basis on the binary cube, full
support of \(\pa\) and the equation \(\E \mathsf L=0\).

To see why these few equations suffice, write \(v_i=K[I,i]\).
For a nonempty \(S\), the expansion
\[
 \det\begin{pmatrix} K_S & K[S,i]\\ K[i,S] & a\end{pmatrix}
 = a\det K_S-K[i,S](\adj K_S)K[S,i]
\]
also applies when \(i\in S\). Multiply by \(c_S\), sum over \(S\),
and include the constant monomial, whose contribution is \(a c_\varnothing\).
We obtain
\begin{equation}\label{eq:anchor}
 \E(\mathsf L N_i)=a\E \mathsf L-v_i^{\mathsf T} A v_i+
 \begin{cases}
   (K[I,I]A)_{ii},&i\in I,\\
   0,&i\notin I.
 \end{cases}
\end{equation}
Indeed, for \(i\notin S\) the bordered determinant is
\(\E(N_SN_i)\). For \(i\in S\) the determinant vanishes because
a row repeats, whereas \(N_SN_i=N_S\). The missing term is then
\(\det K_S\). The identity \(K_S\adj K_S=(\det K_S)\operatorname{Id}_S\)
shows that the last term of \eqref{eq:anchor} restores exactly
\(\sum_{S\ni i}c_S\det K_S\). This proves the claim for every site,
including the three sites of \(I\).

\stephead{Coupling the function to the offset}
Let \(\mathsf L_j\) use the same polynomial on \(j+I\). Choose a real
Schwartz function \(\phi\) with
\[
 \phi(aj)=\one_{\{j=0\}},\qquad
 \supp\widehat\phi\ \cap[-3(1+B),3(1+B)]=\varnothing .
\]
Take \(\phi(x)=\sinc(x/a)\psi(x)\cos(2\pi\omega x)\), with
\(\psi\) real Schwartz of radius \(R_\psi\), \(\psi(0)=1\), and
\(\omega>3(1+B)+1/(2a)+R_\psi\). The sinc factor has bounded
derivatives of every order. Tilt the product law by the density
\[
 1+\varepsilon Z_\phi,\qquad Z_\phi=\sum_{j\in\Z}\phi'(\theta+aj)\mathsf L_j .
\]
Uniform Schwartz summability bounds \(Z_\phi\). By translation
invariance of \(\pa\), the claim about \(\mathsf L\) gives
\(\E[Z_\phi\mid\theta]=\E[Z_\phi N_i\mid\theta]=0\) for every \(i\).
Thus for small nonzero \(\varepsilon\) the density is strictly
positive, integrates to one and preserves both the phase distribution
and the conditional one-site means. Integrating those means over
a cell gives Lebesgue intensity.
Under the original law,
\[
                 \E[Z_\phi\mid N]=(\mathsf L_{-1}-\mathsf L_0)/a
\]
by integrating the derivative on each cell. The difference is
nonzero in \(L^2\), since otherwise \(\mathsf L_0\) would be shift invariant
and constant by mixing. Writing \(\E_\varepsilon\) for expectation under the tilted law
therefore gives
\[
 \E_\varepsilon[\mathsf L_{-1}-\mathsf L_0]
    =\frac{\varepsilon}{a}\,\E[(\mathsf L_{-1}-\mathsf L_0)^2]\ne0 .
\]
Translation by one lattice step would force the left side to be zero. The nonempty sample determines its phase, so this
also distinguishes the physical laws and the count marginals differ.
To see dependence directly, the conditional probability of each
cylinder event varies continuously with \(\theta\) on \([0,a]\),
by uniform summability. Independence would make each of these
probabilities constant. At \(a\) the conditional law is the one-step
shift of the law at zero by reindexing the series. Constancy would
therefore give a shift-invariant count law, a contradiction.

\stephead{Cancellation at every order}
It remains to show \(\E[Z_\phi X^{[r]}(F)]=0\) for every admissible \(F\).
Expand \(\mathsf L_j\) into
monomials with \(s=|S|\) anchors. For a test of order \(r\) prescribe
which \(\ell\) coordinates hit anchors and their injection into \(S\).
Let \(k=r-\ell\), \(y=\theta+aj\), \(u=(y+ai)_{i\in S}\), and
\(F_A(u,x)\) be \(F\) with the prescribed substitutions and \(k\)
free arguments \(x\). The inclusion weight is
\(a^{s+k}D_{s+k}(u,x)\), taking \(D_0=1\). Repetition among the free
sites or an additional hit on an anchor gives determinant zero.
Summation over \(j\) and integration over \(\theta\) combine to
give \(\dd y/a\). The free positions range independently over
\(y+a\Z\), because the determinant already enforces distinctness.
Each free coordinate has Fourier radius strictly below
\(B+1\le1/a\) in the product with the determinant, so Poisson
summation on \(y+a\Z\) gives the contribution, apart from its coefficient,
\[
 a^{s-1}\int_{\R^k}\int_{\R}
         \phi'(y)F_A(u,x)D_{s+k}(u,x)\dd y\dd x .
\]
If \(s=0\) the only \(y\)-dependence now lies in \(\phi'\),
whose integral is zero. For \(s>0\) and fixed \(x\) the last two factors have \(y\)-radius at most
\(\ell B+s\le3(1+B)\) by Fourier inversion.
Each substituted coordinate of the test costs at most \(B\).
In a determinant permutation the only factors depending on \(y\)
join an anchor and a free coordinate. At most \(2\min(s,k)\)
entries do so, each with radius \(1/2\) by the interval representation
of sinc. Both factors of the product are Fourier transforms of finite
measures, also if \(\ell=0\). Thus the inner integral is zero.
For any fixed overlap pattern, the integrand in absolute value is
bounded by \(C_r|\phi'(y)|\prod_{i=1}^k(1+|x_i|)^{-2}\), using
\(D_{s+k}\le1\). Each envelope has a uniformly bounded sum on
\(y+a\Z\) as well as a finite integral. The overlap list is finite,
so this also justifies all interchanges before Poisson summation.
This proves \(\E[Z_\phi X^{[r]}(F)]=0\) for the original law.
\end{proof}

\section{The half-lattice test class}\label{sup:half}

Let \(\mathcal K_r\) be the Schwartz class whose Fourier
support is contained in
\[
 \{\xi:\textstyle\sum_i\xi_i\ne0\}
 \ \cup\ \{\xi:\textstyle\sum_i|\xi_i|<2\}
\]
as in \cite[Theorems 2.4, 4.7 and \S6]{LR20}. For a stationary law
the Fourier transform of each tempered factorial measure is a delta
in the sum variable times a distribution in the remaining coordinates.
Indeed the measure in a common anchor and the displacements has
Lebesgue measure as the translation-invariant anchor factor. Thus only
the trace of a test on \(\sum_i\xi_i=0\) matters. There
\(2\max_i|\xi_i|\le\sum_i|\xi_i|\), with equality for \(r\le3\).
At \(B=1\) a stationary box mimic therefore satisfies every
\(\mathcal K_r\) identity. For compact Fourier support cut off smoothly
inside the box near the allowed trace. For general support first use
large smooth compact cutoffs and pass in Schwartz space. The fourth
order example in Section~\ref{sec:intro} explains why this argument
does not give the converse.

\Needspace{9\baselineskip}
\begin{prop}[Stationarity from the half-lattice tests]\label{prop:K}
For locally finite counting measures on \(\R\), equality of factorial
expectations with sine on every \(\mathcal K_r\) forces stationarity
of the law.
\end{prop}
\begin{proof}
For a bounded interval \(I\) centered at \(x_0\), choose a nonnegative
Schwartz function \(g\ge1\) on \(I-x_0\) with Fourier radius
strictly below one. For every translate \(I+t\), put
\(g_r(x)=g((x-x_0-t)/r)\), using the order \(r\) as the dilation factor. Its tensor power has total absolute
frequency below one. It gives
\[
                  \E(X(I+t))_r\le (r\|g\|_1)^r .
\]
Thus factorial measures are tempered by the unit-box argument of
Section~\ref{sec:prelim}. Also \(\E(1+z)^{X(I+t)}<\infty\) for
\(0<z<1/(\e\|g\|_1)\) by the factorial expansion and
\(r!\ge(r/\e)^r\).

\Needspace{24\baselineskip}
Testing off the sum hyperplane shows that each Fourier transformed
factorial measure is supported there, since the sine measure is
translation invariant. For any Schwartz \(F\), its factorial
expectation on \(F(\cdot-t\one)\) is a bounded continuous function
of \(t\) by the translated box bounds. Its distributional Fourier
transform in \(t\) is supported at zero. Indeed integration against
a Schwartz function with transform compactly supported away from
zero multiplies the joint transform by a factor vanishing near
the hyperplane. Large compact cutoffs justify the same statement
for noncompact joint support. A distribution supported at one
point is a finite sum of derivatives of a delta, so the translated
expectation is a bounded polynomial, hence constant.

Invariance on smooth compactly supported tests identifies the locally
finite factorial measures with their translates, by uniqueness of
Radon measures. Evaluating these measures on products of disjoint
bounded Borel sets, each set repeated as many times as its desired
order, gives all joint falling factorial moments. Thus these moments
are invariant under common shifts. The exponential moment
on a containing interval makes their joint probability generating
function analytic near the point with all coordinates one. Its
derivatives there determine the joint law. These laws determine
the counting measure.
\end{proof}
By Proposition~\ref{prop:K}, the nonstationary law of
Proposition~\ref{prop:phase} cannot satisfy all the half-lattice tests. Our uniqueness
proof uses the full coordinate box at every order.
Whether the smaller trace in \cite[\S6]{LR20} suffices to determine
the sampled law on the half-lattice is a separate question.

\section{Certified bounds for the two examples}\label{sec:certificate}
Let \(V_j=\det(I-K_a[\{1,\ldots,j\},\{1,\ldots,j\}])\)
be the probability of \(j\) consecutive vacancies. By \eqref{eq:vac},
the even and odd partial sums bound \(h(a)\) from below and
above. Equivalently one can use second differences of \(V_j\) as
in the gap calculation of \cite[Theorem B.1]{LR20}. There the
second difference is multiplied by \(2\) to condition on occupation
at spacing \(1/2\). Here \(\rho(a)\) counts gaps per site.
These enclosures serve only to locate the examples.

For \(f(a)=2a+\rho(a)-1\) a rational enclosure is
\[
 \begin{aligned}
 10^{24} f(0.3999384135154356)&\in[-91032063,-91032062],\\
 10^{24} f(0.3999384135154357)&\in[159524343,159524344].
 \end{aligned}
\]
Also \(B_{\rm crit}(1/3)=h(1/3)/(1/3)\) satisfies
\[
           1.2499783033847945<B_{\rm crit}(1/3)<1.2499783033847946 .
\]
Thus the examples at \(1\) and \(5/4\) are on opposite sides.

\stephead{Entrywise approximation}
The file \texttt{vacancy.py} at the top level of the accompanying
source archive uses the following
rational bounds. Set \(n=22\) and \(u=10^{-38}\).
Approximate \(\pi=16\arctan(1/5)-4\arctan(1/239)\) by 42 terms
of each alternating series, rounding to the nearest \(10^{-55}\).
The identity follows by tangent addition and the quadrant.
The two first omitted terms with their multipliers and rounding
give error below \(10^{-54}\). For \(1\le d<n\) reduce \(ad\) by
the nearest integer \(k\) and evaluate the sine at
\((ad-k)\pi\) by its degree-61 Taylor polynomial. Multiply by
\((-1)^k\) to recover the original sign. The reduced argument has
absolute value below two and \(2^{63}/63!<10^{-54}\).
The sine Lipschitz estimate and \(\pi>3\) therefore give error
below \(10^{-52}\) in \(-\sin(\pi ad)/(\pi d)\) before rounding
to the nearest \(u\). Use diagonal \(1-a\) exactly. Each entry
error is below \(u\).

\stephead{Determinants and the alternating bounds}
Let \(\widetilde V_j\) be the leading determinants of the resulting
rational Toeplitz matrix. Every original row has norm at most one
by the complementary projection. Telescoping rows and Hadamard's
inequality give
\[
       |V_j-\widetilde V_j|\le\delta,\qquad
       \delta=n(nu)(1+nu)^{n-1}\quad(0\le j\le n).
\]
The script uses exact Schur complements. For entries \(r_d\) it
checks the normal equations \(R_j c=(r_1,\ldots,r_j)^{\mathsf T}\),
\(R_j=(r_{|i-k|})_{1\le i,k\le j}\), and multiplies the previous
determinant by \(r_0-\sum_i c_i r_i\). Reversal of the preceding
coordinates puts the bordering column in this order. As a second check, the script clears a common denominator
and recomputes every leading minor by fraction-free elimination,
checking divisibility at each step. Write
\(\widetilde S_k=\sum_{j=1}^k(-1)^{j-1}\widetilde V_j\).
The vacancy events are nested and \(V_j\le(1-a)^j\) by Hadamard.
Thus the alternating series in \eqref{eq:vac} gives
\[
 \widetilde S_{22}-22\delta\le h(a)\le\widetilde S_{21}+21\delta .
\]
Using \(f(a)=2(a-h(a))\) and rounding outwards gives the stated
bounds.

\section{Correspondence with the formal proofs}\label{sec:formal}

The classification in Theorems~\ref{th:A}--\ref{th:C} and the reference result
share a single formal statement, \texttt{Mimics.ClassificationGoal}.
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-22-000082\&version=1}{Palomar PALOMAR-2026-12-22-000082, version 1}
records \texttt{Mimics.lattice\_classification} using the earlier proof
\texttt{Mimics.classification\_101}. That registration covers the earlier
proof of the common statement. The revised proofs below were checked
separately in Lean.

The main argument follows the nonperiodic proof in the revised formalization. Its two entry points are
\begin{itemize}[nosep]
\item \texttt{Mimics.Rays.proposition\_6\_1\_strong} for Proposition~\ref{prop:line},
\item \texttt{Mimics.classification\_110\_rays} for the classification.
\end{itemize}
Supplement~\ref{sup:periodic} retains the periodic route. Both
routes use the same formal statements of the main theorems.

The Lean 4 declaration \texttt{Mimics.classification\_110} combines
the reference result with Theorems~\ref{th:A}, \ref{th:B} and~\ref{th:C}.
The proofs use the same statements as the earlier formalization.
In Section~\ref{sec:low}, the projection identity is expressed
as a weighted Gram determinant, including singular tuples.
In Section~\ref{sec:common}, finite averages give the domination
inequality directly. The argument below records the differences
in intermediate estimates and the scope of the additional product
calculation.

\stephead{Centers and rings}
The seven-site proof uses candidates \(4+256i\) from the left
endpoint. The matrix sum uses two directed contributions per pair,
each half of \(J_{ik}\). Splitting each directed factor separately
gives the same probability of no tag as splitting the full factor.
For a free center the log odds lie in \([-10,10]\), a consequence
of the same two extremal exteriors using only
\(0\le\log(s_{j+1}/s_j)\le1/j\) for \(1\le j\le4\).
The supply argument can therefore use \(p_0=1/(1+\e^{10})\).
It suffices to count a fixed subfamily of disjoint seven-site words
with orientation zero. The deterministic center convention of
Supplement~\ref{sec:five} is separate.

The cut construction supplies the lower mass bound at every integer
radius in range. For Lemma~\ref{lem:gain} and the subsequent proof of
Theorem~\ref{th:C}, one may use only the dyadic radii of
Lemma~\ref{lem:cut}. The first one used is the least power of two
at least \(4\max(d,\sqrt N)\). It is below \(8\max(d,\sqrt N)\).
If there are \(k\) admissible radii up to \(N/8\), the next one exceeds
\(N/8\), hence \(\cL(d)\le13+2k\). The formal proof bounds the ring and
central contributions separately and averages the two lower bounds.
It obtains \(c_1=c_2=c/16\) in \eqref{eq:gain} and \(c_3=c/64\) in
\eqref{eq:K}. These choices retain independence from \(K,H\).

\stephead{A comparison at the observation sites}
The variation estimate in Supplement~\ref{sup:periodic} is checked also in its
original normalization. On one half-period the truncated logarithm
is monotone with oscillation at most \(8\log N\). Reflection and a
change of cut give the same total bound \(16\log N\) on every full
period. Applying \eqref{eq:prefix} on the three consecutive segments
gives this bound for displacement against \(\sigma+\tau\), for every
real observation point. Removing \(\tau\) is a separate operation.

For the test itself only integer observations enter the inequalities.
Here is a direct comparison that avoids \eqref{eq:period}. Put
\(T=\mathcal T=N^7\) and write \(\dd\zeta=Z(z)\dd z\). Define
\[
 L(u)=\log\max\{(8N)^{-1},(T/\pi)|\sin(\pi u/T)|\},\qquad
 D_s(u)=\log^+(s/|u|).
\]
Values of \(D_s\) at the origin do not affect the integrals.
For \(j\in\Z\), \(|j|\le T/2\), subtract
\(\log\sinc(j/T)\) from \(\one_J(z)L(j-z)-\log|j-z|\).
Denote the result by \(E_j(z)\).
For \(N\ge16\), \(K<N\), the following majorant holds almost everywhere,
with \(u=j-z\),
\[
 |Z(z) E_j(z)|\le
 \frac{16}{N}|Z(z)|+16N D_{1/(2N)}(u)
 +2880N^2\log N\,\frac{\one_{\{|z|>N^4\}}}{|z|^{3/2}}+144D_1(u).
\]
The integral of the constant subtracted above vanishes since
\(\zeta(\R)=0\). On \(|z|\le N^4\), the sinc factor stays above \(1/4\), and its
logarithm changes by at most \(16/N\) by the Lipschitz bound for sinc.
Clipping adds at most \(D_{1/(2N)}(u)\). On its support the half-integer
tips are at distance at least \(1/2-1/(2N)\) from \(z\), giving
\(|Z(z)|\le16N\).

On the complement, \(|L|\le7\log N\), \(|\log\sinc(j/T)|\le1\)
and \(|u|\le T/2+|z|\). Using \(\log^+|u|\le\log T+\log(1+|z|)\)
and \(\log(1+|z|)\le2\sqrt{|z|}\) gives
\(|E_j(z)|\le20\log N\sqrt{|z|}+D_1(u)\). Use
\(|Z(z)|\le144N^2/|z|^2\) there. Since \(\int D_s=2s\),
\(\int |Z|\le24N\), and \(\int_{|z|>N^4}|z|^{-3/2}\dd z=4/N^2\),
the integrated error is at most \(12300\log N\).

The bound \(|L|\le7\log N\) on at most four monotone pieces costs
\(56\log N\) in variation. The extra mass below four costs another
\(28\log N\). Thus with \(U(j)=\int L(j-z)\dd\lambda(z)-m\int_J L\),
\[
                  |U(j)-V(j)|\le12384\log N .
\]
At selected sites clipping is inactive. Elsewhere \(U\) bounds the
log modulus from above, up to the same additive normalization at
every site. Choose \(K\) and then \(H\) to obtain \(25000\log N\)
in \eqref{eq:K}. The selected lower bound is \(12616\log N\);
the exterior upper bound is \(12384\log N\). The central-period
ratio is at most \(N^{-232}\), including the zero guard values.
Globally the ratio is at most \(\exp(24N)\) by the interior bound
and periodicity. The powered sinc absorbs this factor outside the
central period. With \(|\lambda(J)-mT|\le5\) and the last bump chosen
of radius \(1/100\), the excess width is bounded by
\((5/2+N^2+1/100)/T<1/(2N)\).
This yields \eqref{eq:tail} and strict support for the Schwartz test.
The uniform untruncated comparison \eqref{eq:period} remains a
separate analytic estimate in the text.

\stephead{The shorter tail}
The declaration \texttt{Mimics.Endpoint.symmetric\_windows}
also gives \eqref{eq:ntail}. On the central period and off it the
localized ratio is bounded by
\(256N^{-232}(1+|j|/N^7)^{-6}\), since the localization has lower
bound \(1/4\) on \(S\). Replacing \(N^7\) by \(N\) costs at most
\(N^{36}\). For each period root \(s\), Euler's product with
\(u=(x-s)/N^7\) expresses the sine factor as
\(\pi u\lim_{k\to\infty}\prod_{j=1}^k(1-u/j)(1+u/j)\).
This gives a symmetric product of linear factors with periodically
repeated roots.

The proof used in the main text, \texttt{Mimics.classification\_110\_rays},
uses the nonperiodic product of Section~\ref{sec:raysproduct}.
It shares the choice of windows and the potential estimate through
Lemma~\ref{lem:gain}. Starting there, it constructs the medians,
compares the products and proves strict Fourier support directly.
The two proofs rejoin at the separation property of
Proposition~\ref{prop:mask}. The same finite averaging argument
then gives Theorem~\ref{th:C}.

\stephead{The count law in Proposition~\ref{prop:phase}}
In lattice units we can replace the derivative of the original pulse by
\(\sinc(y)\operatorname{Re}(\e^{2\pi\ii\,20y}\widehat\chi(y))\),
where \(\chi\) is a nonnegative smooth cutoff equal to one on
\([-1,1]\) and supported on \([-2,2]\). This pulse vanishes at
nonzero integers and is positive at zero. Its transform vanishes on
\([-12,12]\), which contains the surviving frequencies in the
overlap expansion. Let \(J_0\) be the resulting joint law,
\(S_1N=(N_{j+1})_j\), and \(D^-=\{N:S_1^{-1}N\in D\}\).
The continuous conditional probabilities \(p_D(t)\) on the closed
phase cell satisfy \(p_{D^-}(1)=p_D(0)\). For an event \(D\)
separating two values of the three-site function one has
\(p_D(0)\ne p_{D^-}(0)\).

If the count marginal still equals \(\pa\), choose \(0<v<1\) so that
\(\int_0^v(p_D-p_{D^-})\ne0\). Translate by \(-av\). The phase becomes
\(t-v\) modulo one and the counts change to \(S_1N\) exactly when \(t<v\).
The probability of \(D^-\) changes by the displayed integral. Translation
preserves mimicry and failure of step invariance. Reindexing preserves
the conditional site means. A product law after translation would make
\(p_{D^-}\) constant on each of the two original subintervals.
Continuity at \(v\) forces equal constants, contradicting the two
endpoint values. This proves all the assertions for one law.

\stephead{Scope}
In Theorem~\ref{th:B} the almost-sure spatial interpretation uses the
ergodic theorem applied to the bounded contact observable. For
Proposition~\ref{prop:K} the formal argument obtains a positive local
exponential moment and uses averaging in the sum coordinate. It does
not require the specific radius of convergence estimated in the text.
\partstart{R}
\runtitle{References}
\markboth{References}{References}
\pdfbookmark[0]{References}{bibheading}


\begin{thebibliography}{99}
\small\raggedright
\item[]\textit{Numbered results refer to the linked preprint or
authors' version when one is specified.}
\setlength{\itemsep}{5pt plus 1pt minus 1pt}
\bibitem{AP}
R. Adamczak and B. Polaczyk.
Concentration inequalities for some negatively dependent binary random variables.
\emph{ALEA} \textbf{20} (2023), 1283--1314.
\doi{10.30757/ALEA.v20-48}.

\bibitem{AAFP}
M. Adamaszek, H. Adams, F. Frick, C. Peterson and C. Previte-Johnson.
Nerve complexes of circular arcs.
\emph{Discrete Comput. Geom.} \textbf{56} (2016), 251--273.
\doi{10.1007/s00454-016-9803-5}. \arxiv{1410.4336v1}.

\bibitem{Bu}
A. I. Bufetov. Quasi-symmetries of determinantal point processes.
\emph{Ann. Probab.} \textbf{46} (2018), 956--1003.
\doi{10.1214/17-AOP1198}. \arxiv{1409.2068v3}.

\bibitem{DT}
D. L. Donoho and J. Tanner.
Sparse nonnegative solution of underdetermined linear equations
by linear programming.
\emph{Proc. Natl. Acad. Sci. USA} \textbf{102} (2005), 9446--9451.
\doi{10.1073/pnas.0502269102}.
\href{https://people.maths.ox.ac.uk/tanner/papers/NonNegative-R5.pdf}{Corrected text} (2005).
\bibitem{Ga}
D. Gale. Neighborly and cyclic polytopes.
\emph{Proc. Sympos. Pure Math.} \textbf{7} (1963), 225--232.

\bibitem{GIT}
D. V. Gorbachev, V. I. Ivanov and S. Yu. Tikhonov.
Uncertainty principles for eventually constant sign bandlimited functions.
\emph{SIAM J. Math. Anal.} \textbf{52} (2020), 4751--4782.
\doi{10.1137/20M131566X}. \arxiv{1904.11328v1}.

\bibitem{Kim}
C. Kim. Half-Lattice Rigidity and a Stability Criterion for the Zeros
of the Riemann Zeta Function. Version 1.0.1 (2026).
\doi{10.5281/zenodo.25139613}.
\href{https://hexagonmath.org/2612.02620v1}{Hexagon 2612.02620v1}.

\bibitem{LR20}
J. C. Lagarias and B. Rodgers.
Higher correlations and the alternative hypothesis.
\emph{Q. J. Math.} \textbf{71} (2020), 257--280.
\doi{10.1093/qmathj/haz043}. \arxiv{1905.12123v3}.

\bibitem{LR21}
J. C. Lagarias and B. Rodgers.
Band-limited mimicry of point processes by point processes supported on a lattice.
\emph{Ann. Appl. Probab.} \textbf{31} (2021), 351--376.
\doi{10.1214/20-AAP1592}. \arxiv{1907.03391v3}.

\bibitem{Lo}
B. F. Logan. Extremal problems for positive-definite bandlimited functions.
II. Eventually negative functions.
\emph{SIAM J. Math. Anal.} \textbf{14} (1983), 253--257.
\doi{10.1137/0514023}.

\bibitem{Ly}
R. Lyons. Determinantal probability measures.
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{98} (2003), 167--212.
\doi{10.1007/s10240-003-0016-0}.
\arxiv{math/0204325v4}.

\bibitem{MP}
M. Mitkovski and A. Poltoratski. Determinacy for measures.
\href{https://people.math.wisc.edu/~poltoratski/Determinacy.pdf}{Authors' version},
Theorem 1.6.
Published as \emph{On the determinacy problem for measures},
Invent. Math. \textbf{202} (2015), 1241--1267.
\doi{10.1007/s00222-015-0588-6}.

\bibitem{Pe}
F. Peherstorfer.
Positive trigonometric quadrature formulas and quadrature on the unit circle.
\emph{Math. Comp.} \textbf{80} (2011), 1685--1701.
\doi{10.1090/S0025-5718-2011-02414-2}. \arxiv{1001.2451v1}.

\bibitem{PP}
R. Pemantle and Y. Peres.
Concentration of Lipschitz functionals of determinantal and other strong
Rayleigh measures.
\emph{Combin. Probab. Comput.} \textbf{23} (2014), 140--160.
\doi{10.1017/S0963548313000345}. \arxiv{1108.0687v3}.

\bibitem{Saff}
E. B. Saff. Logarithmic potential theory with applications to approximation theory.
\emph{Surveys in Approximation Theory} \textbf{5} (2010), 165--200.
\href{https://pages.cs.wisc.edu/~deboor/sat/papers/14/14.pdf}{Journal text}.
\bibitem{ST}
T. Shirai and Y. Takahashi.
Random point fields associated with certain Fredholm determinants I.
Fermion, Poisson and boson point processes.
\emph{J. Funct. Anal.} \textbf{205} (2003), 414--463.
\doi{10.1016/S0022-1236(03)00171-X}.
\href{https://www.kurims.kyoto-u.ac.jp/preprint/file/RIMS1368.pdf}{RIMS-1368} (2002).
\end{thebibliography}
\end{document}